\documentclass[11pt]{article}
\usepackage[a4paper,margin=2.6cm]{geometry}
\usepackage[T1]{fontenc}\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,longtable,booktabs,array,microtype}
\usepackage{tikz}
\usepackage[hidelinks]{hyperref}
\providecommand{\tightlist}{\setlength{\itemsep}{2pt}\setlength{\parskip}{0pt}}
\allowdisplaybreaks\emergencystretch=2em
\newtheorem*{thmA}{Theorem A}\newtheorem*{thmB}{Theorem B}\newtheorem*{corA}{Corollary}
\title{Finiteness of planar central configurations\\ of six bodies with comparable masses}
\author{Vamshi Jandhyala}
\date{Preprint v2, 1 January 2027 (v1: 27 December 2026); not peer reviewed.}
\begin{document}
\maketitle
\begin{abstract}
We prove that six positive masses admit only finitely many planar Newtonian central configurations, up to
similarity, whenever the largest mass is at most four times the smallest. More generally, this holds if
$a^{-1/2}+b^{-1/2}\ge c^{-1/2}$, where $a\ge b$ are the two largest masses and $c$ is the smallest. We also give a proof by hand of
finiteness when five of the masses are equal and the sixth is arbitrary, a case proved earlier with computer assistance by Dr.Jo. No mass lists in these families are
excepted. The proof is by hand, apart from exact polynomial checks. It follows a curve of complex solutions to the points
where a single body's squared distance from the centre of mass becomes infinite, and shows that the potential energy
which survives there is smaller than its known positive value. After version 1 of this paper appeared, Tomar posted a proof, formalised in Lean, of finiteness for all six positive masses, which contains both theorems.
\end{abstract}

\section*{Introduction}
Place $n$ point masses in the plane. They form a \emph{central configuration} if the gravitational pull on each body
points to the centre of mass and is proportional to the distance from it. Released with the right velocities, such a
shape turns rigidly forever. For example, put unit masses at the corners of a regular pentagon of radius $1$ and any
mass $m$ at its centre (Figure~\ref{fig:pentagon}, with unit gravitational constant). By symmetry the pull on the central body is zero, and each corner is pulled
to the centre with strength
\[ m+\sum_{k=1}^{4}\frac1{4\sin(\pi k/5)}=m+1.376\ldots, \]
so this is a central configuration for every $m$. The question is how many other shapes the same six masses allow.

\begin{figure}[ht]\centering
\begin{tikzpicture}[scale=1.45,>=stealth]
\draw[dotted] (0,0) circle (1);
\foreach \k in {0,...,4}{\draw[->,thick] ({90+72*\k}:.93)--({90+72*\k}:.5);
 \fill ({90+72*\k}:1) circle (.055);\node at ({90+72*\k}:1.2) {$1$};}
\fill (0,0) circle (.09);\node at (.2,-.14) {$m$};
\end{tikzpicture}
\caption{A central configuration of six bodies, five of them equal. The arrows show the total pull on each corner.}\label{fig:pentagon}
\end{figure}

Smale's sixth problem \cite{Smale} asks whether the number of these shapes, up
to translation, rotation and scaling, is finite for every choice of positive masses.

Hampton and Moeckel \cite{HM} proved this for four bodies, and Albouy and Kaloshin \cite{AK} for five bodies outside an explicit
exceptional set of masses. Two preprints of 2026 treat all five-body masses \cite{ChenTong5,Tomar}. For six bodies the known general
results leave out some masses: Chang and Chen \cite{ChangChen} reduced the problem to 117 diagrams and left 24 of them unsolved, and Chen and Tong \cite{ChenTong6} and Liu and Liu \cite{LiuLiu}
prove finiteness for generic masses or with exceptional masses deferred to later work. At particular masses,
Moczurad and Zgliczy\'nski \cite{MZ} listed all configurations of up to seven equal masses with computer assistance. Xia \cite{Xia} counts the configurations exactly for some open sets of masses, for any number of bodies: two or three masses are large and the rest are successively, and sufficiently, small. The method is continuation from zero masses and gives no explicit range. Five equal masses never fit that pattern. Dias and Pan \cite{DiasPan} treat a class of symmetric shapes for generic masses. We
know of no earlier theorem covering an explicit range of six-body mass ratios without exceptions.

\begin{thmA}
Let $a\ge b$ be the two largest and $c$ the smallest of six positive masses. If
\[ \frac1{\sqrt a}+\frac1{\sqrt b}\ \ge\ \frac1{\sqrt c}, \]
then there are finitely many planar central configurations up to similarity.
\end{thmA}
\begin{corA}
This holds whenever the largest of the six masses is at most four times the smallest.
\end{corA}
The hypothesis allows larger ratios too. With smallest mass $1$ it covers largest mass $9$ if the second largest is
at most $9/4$. Figure~\ref{fig:region} shows the range. When the second largest mass equals the smallest, every largest mass is allowed.

\begin{figure}[ht]\centering
\begin{tikzpicture}[x=1.55cm,y=.42cm,>=stealth]
\fill[black!12] (1,1)--(1,12)--(1.98,12)--plot[domain=1.98:4,samples=60] (\x,{1/((1-1/sqrt(\x))*(1-1/sqrt(\x)))})--cycle;
\fill[black!28] (1,1)--(1,4)--(4,4)--cycle;
\draw[->] (1,1)--(5.2,1) node[right] {$b$};\draw[->] (1,1)--(1,12.8) node[above] {$a$};
\draw[thick] plot[domain=1.98:4,samples=60] (\x,{1/((1-1/sqrt(\x))*(1-1/sqrt(\x)))});
\draw[dashed] (1,1)--(5,5) node[right] {$a=b$};
\fill (4,4) circle (1.6pt) node[below right] {$(4,4)$};\fill (2.25,9) circle (1.6pt) node[right] {$(9/4,\,9)$};
\foreach \x in {2,3,4} \draw (\x,1)--(\x,.75) node[below] {$\x$};
\foreach \y in {4,8,12} \draw (1,\y)--(.93,\y) node[left] {$\y$};
\node[below left] at (1,1) {$1$};
\node at (2,3.2) {ratio $\le4$};
\end{tikzpicture}
\caption{The masses covered by Theorem~A, scaled so that the smallest mass is $c=1$. Here $a\ge b$ are the two largest masses. The shaded region
continues upwards without bound. The thick curve is the case of equality, and the dark triangle is the corollary. The other three masses may be anything between $1$ and $b$.}\label{fig:region}
\end{figure}
\begin{thmB}
Six positive masses of which five are equal have finitely many planar central configurations up to similarity.
\end{thmB}
In both theorems each real configuration is also isolated among the complex solutions, and finiteness persists on
an open set of masses around the stated family.

Theorem~B is not new as a statement. Dr.Jo \cite{DrJo} proved it earlier, on 13 December 2026, for every value of the sixth mass, with computer assistance (exact and ball arithmetic), citing Moczurad and Zgliczy\'nski for six equal masses. Version 1 of this paper missed that preprint. What is new here for Theorem~B is a proof by hand. An independent computer-algebra project \cite{Peng}, released on 25 December 2026, also studies this family. It eliminates 114 of
117 diagrams and states that it is not a complete proof.

\paragraph{Later work.} On 28 December 2026, one day after version 1 of this paper, Tomar \cite{Tomar6} posted a proof that six bodies have finitely many planar central configurations for every choice of positive masses, with the computations formalised in Lean. If that proof stands, it contains Theorems~A and~B. The present paper remains a proof by hand of the two families, with an explicit range of mass ratios in Theorem~A.

\paragraph{Where the hypothesis comes from.} Three bodies close together exert huge forces on one another. These can
cancel to leading order at all three bodies even when the bodies lie on a line. For end masses $a,b$ and middle mass $c$, cancellation needs exactly
$a^{-1/2}+b^{-1/2}\le c^{-1/2}$, with one position of the middle body in the case of equality. The strict inequality of Theorem~A rules this out for every triple. Equality
is treated separately, in Part VII for $a=b$ and Part IX for $a>b$. Outside this range such triples do occur, and our method does not yet control them.

\paragraph{Idea of the proof.} Infinitely many shapes would give an algebraic curve of complex solutions through a
real one. Fix the scale by the multiplier. Then the potential $V$ equals the moment of inertia, and it is constant on the curve.
At the real point all distances are positive, so convexity gives an explicit lower bound $V\ge P/M^{1/3}$, where $M$ is the total mass and $P$ the sum of
the products of pairs of masses. This bound holds everywhere on the curve, even where the complex distances have
arbitrary signs. Now consider the squared distances $z_iw_i$ from the centre of mass.
\begin{itemize}\tightlist
\item If one of them has a pole, the bodies separate into groups near that pole. Most links then contribute nothing to $V$ in the limit. The
surviving links are estimated from the force equations, and the total falls below $P/M^{1/3}$.
\item If none has a pole, all six are constant. Then one counts how fast pairs of bodies separate from the rest
over all points of the curve at once, and compares radii with the same lower bound.
\end{itemize}

\paragraph{How to read the paper.} Part I proves the case of ratio two and contains the whole structure. Parts II to IV prove
Theorem~B. Parts V to VII extend Part I to ratio four, Part VIII to the strict inequality of Theorem~A, and Part IX to
equality. A reader who wants only the ratio-four corollary can skip Parts VIII and IX. Equation numbers run through the whole paper, with some numbers unused.

\paragraph{Status.} The proof has not been formalised in a proof assistant and has not been peer reviewed. The
polynomial inequalities it uses are checked by the short exact programs listed at the end, which accompany the paper. They
and the source are in the repository \url{https://github.com/jvvk/mathematics}, folder \texttt{six-body-finiteness}, tag \texttt{six-body-finiteness-v2}, archived on Zenodo under \href{https://doi.org/10.5281/zenodo.25688388}{doi:10.5281/zenodo.25688388} (all versions). Version 2 adds the references to Dr.Jo and Tomar and corrects the claims of novelty for Theorem~B and of openness for all six-body masses; the mathematics is unchanged.
Prepared with AI assistance: the arguments were developed and checked with AI systems. The author takes responsibility for the content.

\bigskip
\section*{Part I. The factor-two theorem}

\subsection*{1. A curve, its energy and the choice of poles}

Normalize the smallest mass to one. Put \(q=2\), so \(1\le m_i\le q\).
Center at the mass center, and set the multiplier to one by multiplying
lengths by \(\lambda^{1/3}\) after the mass normalization. Write
\(z=X+\mathrm iY,w=X-\mathrm iY\) and \(f_{ij}=f_i-f_j\). Complexify to
independent columns z,w. For all distinct labels take nonzero symmetric
distances r with \[
 r_{ij}^2=z_{ij}w_{ij},\qquad
 f_i=\sum_{j\ne i}m_j f_{ij}/r_{ij}^3\quad(f=z,w).                 \tag{1}
\] These imply centering by mass summation. The slice
\(z_{12}=w_{12}=r_{12}\) fixes reciprocal scaling of the columns, which
on real configurations with positive r is rotation. More generally
reciprocal scaling will be used locally without preserving the slice. It
preserves (1), products and distances.

Suppose there are infinitely many physical shapes. We may take an
infinite set with the same label fixed at the center or with no label
there. In the former case impose both zero coordinates on that label.
Adjoin inverse distances. A positive-dimensional irreducible component
of the complex algebraic system contains a physical point of the chosen
set, since there are finitely many components. Take an integral curve
through that point by successively cutting with hyperplanes through the
point avoiding containment of the current component and retaining a
component through the point. Dimension drops by one by the principal
ideal theorem. Use its smooth projective model. Nonconstant rational
functions have poles. At the physical point all signs are positive, but
elsewhere no positivity of complex distances is assumed.

Put \(M=\sum m_i,\ P=\sum_{i<j}m_i m_j\). On this curve \[
 V=\sum_{i<j}m_i m_j/r_{ij}=I=\sum_i m_i z_iw_i,\qquad
 V\text{ is constant},\qquad V\ge P/M^{1/3}\ge 15/6^{1/3}>8.25.
                                                                    \tag{2}
\] The equality follows from multiplying the z rows by \(m_iw_i\) and
adding. At each solution \(dV=-dI/2\) on arbitrary position variations,
by differentiating the distances and using (1). Hence along the curve
\(dV=0\), proving constancy in characteristic zero. At the physical
point the weighted sum of squared distances is \(MI\). Jensen's
inequality for \(u^{-1/2}\) gives \(V\ge P^{3/2}/\sqrt{MI}\). Finally
\(P/M^{1/3}\) increases in each mass, since \(P\le M(M-m_i)\).

We will exclude poles of the \textbf{individual products} \(z_iw_i\),
then exclude a curve with all these products constant. This separates
two difficulties. A family degenerating into groups far apart in the two
complex columns may have bounded individual products. With the products
fixed we can use the real point to control these groups without a
classification of complex four-body central configurations.

All comparisons are local Laurent comparisons in a uniformizer at a
place, allowing finite ramification to take roots. For positive sizes
\(a\asymp b\) means the ratio stays bounded above and below by positive
constants, \(a\gtrsim b\) allows just the lower bound, and \(a\gg b\)
means the ratio tends to infinity. The words leading value refer to a
limit after division by the indicated complex scale. Ratios of nonzero
meromorphic functions always have limits in the extended plane.

\subsection*{2. Three preliminary estimates}

\textbf{Triangle cancellation.} Suppose on a triple the three cyclic w
gaps have nonzero leading values \(p_i\) on a common scale (index i
denotes the opposite edge), and the leading internal w forces cancel at
all three vertices. In applications the three forces are comparable and
dominate the right scale of the equations. With \(B_i=m_jm_k\) the edge
mass product, the quantities \(B_i w_{jk}/r_{jk}^3\) agree to leading
order in cyclic orientation. Squaring shows that the z gaps on their
common scale have nonzero leading values \(d_i\) satisfying
\[                  d_i^3\ \text{proportional to}\ B_i^2/p_i.      \tag{3} \]
Both sets of gaps sum to zero. Their following properties will also be
used with the columns interchanged.

\begin{itemize}
\tightlist
\item
  The ratio of largest to smallest \(|p_i|\) is at most
  \(q^2(1+2^{1/3})^3<47\). Indeed the second largest is at least half
  the largest. Apply the triangle inequality to the d corresponding to
  the smallest \(|p_i|\) using (3).
\item
  Two cyclic p's cannot have ratio with absolute principal argument at
  most \(\pi/6\). Otherwise \(-p_3=p_1+p_2\) is at least as long as
  either summand, and \(d_1/(-d_3),d_2/(-d_3)\) have moduli at least
  \(q^{-2/3}\) and arguments within \(\pi/18\) of \(0\) or
  \(\pm2\pi/3\). Two near the positive ray have real sum greater than 1.
  Two on the other rays have negative real sum. With just one on the
  other rays, of modulus r, the vector from it to 1 has absolute
  argument with tangent at least \(r\sin(2\pi/9)/(1+r)>\tan(\pi/18)\).
  Thus the sum cannot be 1. In particular the p's cannot be collinear,
  since then two would have positive ratio.
\item
  At no vertex do the two leading internal z forces cancel. Indeed
  division of the two balances would give proportional z and w gaps on
  two edges, hence on the third. Then (3) would give \(p_i^4\)
  proportional to \(B_i^2\). Three vectors on four perpendicular rays
  summing to zero must be collinear, which was excluded.
\item
  The leading vector of the three net internal z forces, with each
  vertex multiplied by its mass, is proportional to the vector of
  opposite cyclic p's. It sums to zero and is orthogonal for the
  bilinear product to the three leading w positions. To see the second
  fact, pairing with w gives the leading potential, zero since it is
  also obtained by pairing the cancelling w forces with translated z
  coordinates. These two linear equations give the assertion. In
  particular no two entries have real ratio.
\end{itemize}

\textbf{A triple with one zero entry.} Suppose three w positions have
leading values \(x,y,0\) on scale D, \(mx+ny=0\) for endpoint masses
m,n, \(x\ne0\). Let the third mass be e. Assume the external w forces at
the two endpoints are \(o(|D|)\). If any distance vanishes the largest
internal w forces must cancel at the endpoints, requiring all three
edges at that order. Cancellation at two vertices implies it at the
third by antisymmetry after mass multiplication. This contradicts (3)
and collinearity. For limiting signed distances u between the endpoints
and v,l to the third, use inverse zero at infinity. The two w equations
give \[ 1=(m+n)/u^3+e/v^3=(m+n)/u^3+e/l^3. \] If the attachments are
finite then \(u^2=(m+n)(v^2/n+l^2/m)\) by adding z gaps, so u is finite.
If both diverge u is finite directly. The potential of the triple tends
to \(mn\,u^2/(m+n)\) by substitution. In modulus this is at most \[
 \frac {mn}{m+n}\big(m+n+e(2+m/n+n/m)^{3/2}\big)^{2/3}
 \le\frac{m+n}{4}(m+n+8e)^{2/3}.                                \tag{4}
\] Indeed \(|u/v|^2\le2+m/n+n/m\) for finite attachments, and the middle
expression increases with \(mn\) at fixed sum, by taking its \(3/2\)
power. A binary link whose cube tends to the two masses summed
contributes at most \(mn/(m+n)^{1/3}\). With total mass normalized to
one this is at most \(.158(m+n)\le.079\) since \(m+n\le1/2\). Call two
labels possible partners if their physical radii are
\[ \frac{b}{(a+b)^{2/3}},\qquad \frac{a}{(a+b)^{2/3}}            \tag{5} \]
for their respective masses a,b.

\textbf{A sharper physical inequality.} For mass ratio at most two we
will use
\[            V\ge1.02 P/M^{1/3},\qquad P/M^2\ge13/32.           \tag{6} \]
Indeed for positive numbers of mean 1 and ratio at most two the mean
square is at most \(9/8\) by averaging \((x-l)(x-2l)\le0\) with l the
minimum, then maximizing \(3l-2l^2\). This gives the second bound. Let
\(p_i=m_i/M\) and rescale the physical positions for this paragraph to
\(\sum p_i |X_i|^2=1\). Put \(v=\sum p_i (|X_i|^2-1)^2\) and
\(B=P/M^2\le5/12\). The random variable \(X=B|X_i-X_j|^2\) with pair
probabilities \(p_i p_j/B\) for \(i<j\) has mean one. It satisfies \[
 {\rm Var}(X)\ge B(3+v)-1,\qquad
 X\le(5/12)(4+2\sqrt{18v})=:L.
\] For the first, expansion gives
\(\sum_{i<j}p_i p_j|X_i-X_j|^4=2+v+2\,{\rm tr}(Q^2)\) where
\(Q=\sum p_i X_i X_i^t\) has trace one and
\(\operatorname{tr}(Q^2)\ge1/2\). For the second use
\(|X_i-X_j|^2\le2(|X_i|^2+|X_j|^2)\) and weighted Cauchy-Schwarz on the
centered squares with coefficients
\(\mathbf1_{k=i}/p_i+\mathbf1_{k=j}/p_j-2\), whose weighted squared norm
is \(1/p_i+1/p_j-4\le18\). For \(0<x\le L\),
\[ x^{-1/2}\ge 1-(x-1)/2+(x-1)^2/(2(L+1)) \] by factoring with
\(\sqrt x\). Thus \(\mathbb E X^{-1/2}\) is at least
\(1+(7+13v)/(64(L+1))>1.031\), by completing the square in \(\sqrt v\).
The Jensen bound in (2) improves by the factor \(1.031^{2/3}>1.02\). We
use the homogeneity that multiplying masses by c and lengths by
\(c^{1/3}\) preserves (1) and multiplies V and I by \(c^{5/3}\).

\subsection*{3. If all squared radii are constant}

We first dispose of the final step needed after excluding their poles.
Set \(s_i^2=z_iw_i\), with \(s_i\) the physical radius. If a body is
fixed at the origin put e equal to its mass, otherwise \(e=0\). For the
other labels \(w_i=s_i^2/z_i\) and \(s_i>0\). When \(e>0\) the center
equations are \(\sum m_i f_i/s_i^3=0\) for both columns since these
distances are constant with physical signs.

Some ratio of noncentral z's must vary, since otherwise all positions
are fixed up to reciprocal scaling and the slice and distance signs give
only finitely many choices. At \textbf{any} pole of such a ratio group
the noncentral labels by order of z. Extreme groups have at least two
members by centering in the two columns. In each group rescale
reciprocally so z,w have finite nonzero limits there. Interactions from
other groups are \(o(1)\) in both columns: if the ratio of z coordinates
has magnitude H or \(1/H\), \(H\to\infty\), the distance has magnitude
comparable to \(\sqrt H\) and neither gap exceeds order H. At regular
internal distances the limiting equations are \[
 (1-e/s_i^3) f_i=\sum_{j\text{ in group},\,j\ne i}
                          m_j f_{ij}/r_{ij}^3.                   \tag{7}
\] A single vanishing distance incident at a vertex is impossible, since
one of its two forces has modulus at least \(1/|r_{ij}|^2\) before mass
factors.

First take \(e=0\). Every group is centered in both scaled columns by
summing its exact rows with masses, so there are no singleton groups. A
binary has limiting distance cubed equal to its mass sum and gives (5).
In a triple, vanishing distances would require all three to vanish.
Every pair would agree in z or w, forcing agreement in one column
throughout, contrary to centering. With independent limiting columns the
force operator is the identity on the centered plane and kills
constants, so its off-diagonal entries give all inverse cubes equal to
the reciprocal group mass. The group inertia modulus is then at most
\(N^{5/3}/3\) with N the group mass. With dependent columns
\(w_i=kz_i\), and \(kz_i^2=s_i^2>0\), so reciprocal scaling by
\(\sqrt k\) makes both columns real and equal. Write the masses as a,b,c
in order with real gaps g and \(hg\), \(0<h\le1\). The force at the
extreme across g gives \(g^3\le N(b+c/(1+h)^2)/(b+c(1+h))\). The
weighted variance formula therefore bounds the inertia divided by
\(N^{5/3}\) by \[
 \frac{ab+ac(1+h)^2+bc h^2}{N^2}
 \left(\frac{b+c/(1+h)^2}{b+c(1+h)}\right)^{2/3}.
\] This increases in h. For example the logarithmic derivative of the
numerator in the first factor is at least \(2c(1+h)/(b+c(1+h)^2)\) by
dropping the faster-growing \(bc h^2\) term. This is at least
\(2c/(b+c(1+h))\), which bounds the absolute logarithmic derivative of
the power since \(b(1+h)^3+c(1+h)\ge b+c(1+h)\). At 1 the whole bound is
at most \(.8(9/16)^{2/3}<.55\), using \(b/N\ge1/5\) and \(b/c\le2\).
Thus two triples give at most
\(.55((1/3)^{5/3}+(2/3)^{5/3})M^{5/3}< (13/32)M^{5/3}\) by convexity.
Three binaries are impossible by the binary bound after (4).

At every ratio pole we therefore have a binary and a quadruple. If at
most three labels occur in binaries at all such poles, at least three
labels belong to the quadruple at every such pole. All z ratios among
those three are constant since they have no poles. At one pole orient
the columns with the quadruple large in z, fix the z of one of those
three by reciprocal scaling and put \(t^2\) equal to the ratio of a
binary z to that fixed z. The three labels are fixed in both columns,
the binary has z of order \(t^2\) and w of order \(t^{-2}\). By weighted
centering the fourth quadruple member differs from its limit by
\(O(t^2)\) in both columns. Its distances to the three fixed labels stay
nonzero, since each of those three could not have just one vanishing
distance. Thus the internal equations (7) have residual \(O(t^2)\) by
analyticity. But at any quadruple member the external w force has a
nonzero term of order t. Indeed the two leading w gaps have negative
real ratio by binary centering, and the two leading z gaps coincide and
are nonzero. The two leading force coefficients thus have purely
imaginary ratio. Moreover every correction to this external force is a
power series in \(t^2\) times its leading term, so the force equals
\(c\,t(1+O(t^2))\) with \(c\ne0\), while the internal residual is
\(O(t^2)\). This excludes the case of at most three participating
labels.

\textbf{Five or more participants.} Select five participants, including
both members of one occurring binary. Write S for the sum of the five
masses and m for the remaining mass. Each of the five squared radii is
at most \(d=.925\) since \(4/3^{4/3}<d\) by (5). Their inertia is at
most \(dS-1\). Indeed if the binary total is u, the saving on it is at
least \(du-u^{5/3}/4>1\) by concavity on \([2,4]\). Thus the remaining
radius R satisfies \[
 R^2/S\ge \frac{1.02(.3875 S+m)/(S+m)^{1/3}-d+1/S}{m}
       > X=.90-.12m .
\] Here use (6) and the mean-square bound for the five. The middle
expression increases in S for \(5\le S\le10\) by differentiation: the
derivative of the first quotient inside the numerator exceeds
\(.20/12^{1/3}\). At \(S=5\) use \((5+m)^{1/3}\le1.73+.1m\). The
difference is convex in m, and its derivative \(.1-(5+m)^{-2/3}/3\)
vanishes at \(5+m=(10/3)^{3/2}\), where it exceeds \(.0128\). After
clearing denominators the difference has numerator
\(.0694-.0049y+.1896y^2-.012y^3\) with \(y=2-m\), positive for
\(0\le y\le1\).

In particular \(R>\sqrt d\). At inner projection x in the radial
direction of this last label, the inverse squared distance is at most
\((R-x)^{-2}\). Bound it by the chord on \([-\sqrt d,\sqrt d]\) and use
that the mass sum of projections is \(-mR\). The radial equation yields
\[          R(R^2-d)^2\le(S-2m)R^2+Sd. \] This fails already at
\(R=\sqrt{SX}\), hence above that value by dividing by \(R^2\). For
details put \(v=m-1\), \(t=S-5\). Then \(\sqrt{SX}\ge1.96-.16v+.14t\) by
separate concavity and the four corners. Substitution on the left at
\(\sqrt{SX}\) of this lower bound for the initial R gives a difference
\[
 (1.96-.16v+.14t)(SX-d)^2-(S-2m)SX-Sd.
\] The coefficients of \(1,t,t^2,t^3\) are greater than
\(.96,1,.48,.05\) respectively, by expansion retaining the constant and
all negative terms in v at \(v=1\). This excludes five participants.

\textbf{Four participants.} Use the graph and order count (24) proved in
Section 15, which uses only the binary-quadruple partition at every pole
and (5). With any nonisolated edges take one of maximal weight in such a
component. By (24) at least three other edges touch it, so four vertices
are in that component. The partners of any label have the same mass by
strict monotonicity in (5). If the component has two different masses it
is therefore bipartite with one mass on each side, and any edge has at
most two other incident edges. Hence all four masses agree.

Normalize these four to one. Their common radius is \(\sigma=2^{-2/3}\)
by (5), and the two outer masses b,c are at most two. Let U be the
modulus of the four-label moment, R,H the two remaining radii, with
\(bR\ge cH\). Let T be the nearest-point projection onto the disk of
radius \(\sigma\). Take the scalar product of the physical equation of
label i with \(m_iT(x_i)\) and sum. Pairing the two ends of each edge
gives \[
 \sum_i m_i\,x_i\cdot T(x_i)=\sum_{i<j}m_im_j
 \frac{(x_i-x_j)\cdot(T(x_i)-T(x_j))}{r_{ij}^3}.
\] Every term on the right is nonnegative, since
\((T(x)-T(y))\cdot(x-y)\ge0\) by the two nearest-point inequalities. On
the left \(x_i\cdot T(x_i)\) is \(|x_i|\min(|x_i|,\sigma)\). Thus \[
 bR+cH\ge \frac{6^{3/2}}{\sigma\sqrt{16\sigma^2-U^2}}-4\sigma
       \ge6.73+.72U^2
\] by retaining the four-label potential and using Jensen and the
tangent at \(U^2=0\). Since \(|bR-cH|\le U\), both moments are greater
than 3.19, so both labels are outside. We have \(R>1.68\), \(H>1.59\)
and the angle between them has cosine at most \(-1+U^2/(2 bR cH)<-.68\)
since \(U\le4\sigma\). If \(R\ge1.9\), the same chord bound as before
and the nonpositive inner total projection give \[
 R\le2((R-\sigma)^{-2}+(R+\sigma)^{-2})
          +2/(R+.68H)^2<1.9 .
\] Thus \(R<1.9\), \(b>1.77\). In the disk inequality retain also the
interactions of this label with the four. After division by \(\sigma\)
an angle \(\theta\) contributes at least
\(b(1-\cos\theta)/(R+\sigma)^2\) by bounding the distance by
\(R+\sigma\). The four cosines sum to at most zero, giving
\(bR+cH\ge6.73+4(1.77)/(1.9+.63)^2>7.6\), contrary to \(bR+cH\le2bR\).

It remains that the four participants form two isolated edges. Their two
pairs are separately centered throughout the curve by (24) and (5), so
the complementary pair is as well. Each pair is rigid with fixed radii
and the two positions in a constant negative ratio. Section 12 excludes
this. This finishes \(e=0\). The two forward references in this
argument, to the order count in Section 15 and to Section 12, are to
independent proofs.

\textbf{A center label.} When \(e>0\) the only partitions are \(2+1+2\)
and \(2+3\). An extreme binary has equal radii by the two weighted sums
with coefficients \(m_i\) and \(m_i/s_i^3\) in its large column. The
coefficient in (7) cannot vanish by the binary difference equation. Thus
both columns center with those weights, and equal radii imply equal
masses a in the binary. The common radius cubed is \(e\pm a/4\) by (7).
A singleton has radius cubed e. Thus the first partition or five equal
radii give \(I\le N(e+1/2)^{2/3}\) where N is the sum of noncentral
masses. But applying Jensen separately to pairs among them and links to
the center gives \(I^{3/2}\ge P_0^{3/2}/\sqrt N+N^{3/2}e\) where \(P_0\)
is their pair sum. This is impossible since \(P_0/N^2\ge.3875\) by the
mean-square estimate and \(N\ge5\).

For the triple in the second partition orient and scale just as for the
quadruple. If its three radii are not all equal, the two weighted sums
on the triple have right sides \(O(t^2)\) and independent coefficient
rows. Their limiting kernel vector has all coordinates nonzero, because
\(z_iw_i=s_i^2\ne0\) with both limits finite, so fixing one z pins the
other two to \(O(t^2)\) as well. If the three radii agree and differ
from the binary radius, the triple is exactly centered in both columns
by the two identities. Its z ratios have finitely many choices by
\(\sum m_i z_i=\sum m_i/z_i=0\): set one z to 1 and eliminate the third
by the first equation. The second has a genuine pole at zero of the
remaining z. In both cases a vanishing internal distance would force all
three to vanish. Agreement in z contradicts the limiting z sum, and
agreement in w would make the three limiting z's positive multiples of
one number. Thus the same w force contradiction applies. This proves the
fixed-radii assertion.

\subsection*{4. Leading positions and force scales}

Suppose now some \(z_iw_i\) has a pole. By reciprocal scaling, balance
the columns so their largest pole orders agree. Take a complex scale D
of that order, \(R=|D|\to\infty\) and \(Z=\lim z/D,\ W=\lim w/D\). Both
are nonconstant across the labels by centering, and \[
 \sum m_iZ_i=\sum m_iW_i=\sum m_iZ_iW_i=0.                         \tag{8}
\] A cell consists of the labels with a given pair \((Z_i,W_i)\). Let H
be the maximum of 1 and the inverse distance moduli \textbf{between
different cells}. Use \[
 |w_{ij}/r_{ij}^3|=|w_{ij}|^{-1/2}|z_{ij}|^{-3/2}
                 =1/(|z_{ij}||r_{ij}|)                             \tag{9}
\] and its transpose. In particular if \(H=o(R^2)\) then \[
 \sum_{W_i=d}m_iZ_i=0,\qquad \sum_{Z_i=c}m_iW_i=0.                \tag{10}
\] Indeed sum z rows with mass weights over the first class and w rows
over the second. All crossing terms are \(O(H/R)\).

We first rule out the case \textbf{some \(Z_iW_i\ne0\)}. We give the
grid argument separately because it applies on both sides of the
threshold \(H\asymp R^2\). Then we treat large H by cancellation,
smaller H by (10), and finally positions on the two leading axes by a
second scaling.

\subsection*{5. Two proportional triples in a grid}

We exclude six cells, one label each, in two columns \(Z=Z_1,Z_2\) and
three rows \(W=W_1,W_2,W_3\) with distinct values on each side and
proportional mass triples in the two columns. Here use the index j for a
row. Normalize the masses anew inside this proof to \[
 m_{1j}=c_1 a_j,\qquad m_{2j}=c_2 a_j,\qquad \sum a_j=3,
 \qquad c_1+c_2=2 .
\] A common change of masses scales lengths by its cube root and
preserves (1) after this adjustment. We have \[
 |c_i-1|\le1/3,\quad .6\le a_j\le1.5,\quad
 \sum a_j^2\le3.375,\qquad \sum a_j^{5/3}\le3.25 .
\] Use the mean-square bound of Section 2 and the tangent
\(x^{2/3}\le(1+2x)/3\). Here \(M=6\) and \(V>8.209\) by (6). Let
\(\rho=\max a_j/\min a_j\le2\). For a cancelling column with W gaps
\(p_j\), (3) implies \[
 \min(|p_i|,|p_j|)/|p_r|\le a_r^2(a_i^{-2/3}+a_j^{-2/3})^3
\] for distinct indices, by \(|d_r|\le|d_i|+|d_j|\). Thus each such
ratio with max replacing min is at most one plus that bound, in
particular at most \(1+8\rho^2\).

Normalize \(Z_1=c_2,Z_2=-c_1\) by choice of D and a constant reciprocal
scaling, so \(\sum a_j W_j=0\).

\textbf{Which edges can collapse?} Write \(d_j\) for row distances, K
for the largest row inverse modulus or 1, whichever is larger. The z
rows give \(K^3=O(1+H/R^2)\) since column z forces are \(O(H/R)\) and
diagonal forces are \(O(R^{-2})\). For a column with largest inverse
modulus L tending to infinity, if \(RL^3\gg R+K/R\) then all three
distances collapse comparably by w cancellation. Its internal potential
is \(O((R+K/R)/(RL^2))\): multiply the internal w rows with mass weights
by z coordinates translated by one member, using their span
\(O(1/(RL^2))\). Moreover at every vertex its net internal z force has
magnitude comparable to \(L/R\) by (3) and the noncancellation in
Section 2.

If K diverges, an edge attaining K forces both column maxima
\(\gtrsim R^2K^3\) by the z equations at its ends. Both columns
therefore collapse as described, with maxima of order \(R^2K^3\) by the
noncancellation. Their potentials tend to zero. Whenever both columns
collapse with maxima at least of order \(R^2\), we have
\[                 I=\frac{c_1c_2}{2}\sum a_j d_j^2+o(1).          \tag{11} \]
Indeed replace the two z columns by their respective weighted means at
cost \(O(R^{-4})\) in I and in the squares, and use centering of the two
means. Since V is constant at least two row distances would have to
vanish if K diverged. Thus one row would have a finite nonzero distance
by (11), leaving its large internal column z forces uncancelled. This
proves K bounded.

With K bounded each collapsing column has maximum \(O(R^2)\). If one has
maximum comparable to \(R^2\), both must, by mass-weighted addition of
the two z equations in each row: the row forces cancel and the left
sides sum to \(o(R)\). Let \(U_j\) be the limiting internal z force in
the first column multiplied by its vertex mass and divided by D. The U's
are proportional to the opposite cyclic W gaps by Section 2, so no two
have real ratio by noncollinearity. The limiting row equations give
\(c_1 c_2 a_j-U_j=2c_1 c_2 a_j^2/d_j^3\). At most one right side can
vanish, hence all d are bounded by (11). Using limiting values
\(y_j=(2a_j)^{1/3}/d_j\), we get \[
 y_j^3-1=-U_j/(c_1c_2a_j),\qquad
 V=\frac{c_1c_2}{2^{1/3}}\sum a_j^{5/3}y_j
  =\frac{c_1c_2}{2^{1/3}}\sum a_j^{5/3}y_j^{-2}.                 \tag{12}
\] If all \(|y_j|\ge.57\) then \(|V|\le3.25/(.57^2\,2^{1/3})<8.209\).
Otherwise choose \(|y_r|<.57\). By the gap bound above \[
 |y_i|^3\le 1+1.19\frac{a_r}{a_i}
 \left(1+(a_r/a_i)^2(1+2^{2/3})^3\right)
 \le27\max(1,a_r/a_i)^3.
\] The sum of \(a_i^{2/3}\max(a_i,a_r)\) over the two other indices is
below 2.83. If at least one is at least \(a_r\) use the sum of the
largest two \(5/3\) powers bounded by \(3.25-.6^{5/3}\). Otherwise use
\(2a_r((3-a_r)/2)^{2/3}\le3(.75)^{2/3}\) by concavity and monotonicity
up to \(a_r=1.5\). Thus
\(|V|\le(.57\cdot1.5^{5/3}+3(2.83))/2^{1/3}<8.209\).

\textbf{Regular columns.} In all remaining cases column z forces are
\(o(R)\), hence \(d_j^3\to 2a_j\). The three row contributions are
bounded in limiting modulus by \(3.25/2^{1/3}<2.58\). A column either
collapses with vanishing potential, has three regular finite nonzero
distances, or has two divergent distances and a binary. Indeed if one
distance diverges then at least two diverge by adding z gaps, since all
w gaps have order R. The w equations then require one W zero and the
others opposite in mass ratio, with binary cube equal in the limit to
the endpoint mass sum.

For column i divide its internal distances by \(c_i^{1/3}\) to use
masses \(a_j\), and multiply the resulting potential by \(c_i^{5/3}\)
when converting back. In these units the binary potential has modulus at
most \(2.4^{5/3}/4<1.08\) since the endpoint masses sum to at most 2.4.
In a regular column let \(p_j\) be cyclic W gaps, \(B_j\) the
corresponding products of two a's and \(y_j=3^{1/3}/r_j\) with the
rescaled limiting distances. The w equations and z closure give
\[ B_j p_j(y_j^3-1)=k,\qquad \sum r_j^2/p_j=0. \] Indeed constant
inverse cube \(1/3\) gives the w equations by weighted centering, so
subtract and multiply by vertex masses. Multiplying the first equation
by \(r_j^2/p_j\) and adding gives the following two expressions for the
potential in these units:
\[             3^{-1/3}\sum B_j y_j=3^{-1/3}\sum B_j y_j^{-2}.    \tag{13} \]
We have \(\sum B_j\le3\). Here is a useful short bound when one column
is not regular. If \(|y_i|\ge.8\) throughout, the second sum before its
factor is at most \(3/.8^2\). Otherwise take the index of a smallest
modulus, with weight A. Of the two other W gaps at least one is at least
half the corresponding W gap in modulus. Write B for its weight and C
for the last. If the maximum gap ratio is at most t, then the first sum
before its factor is bounded by
\[ .8 A+B(1+2L A/B)^{1/3}+C(1+t L A/C)^{1/3},\quad L=1.512. \] This
follows from the common k. Using cube-root tangents at \(d^3,e^3\) gives
a bound \(uA+vB+wC\) where \[
 u=.8+L(2/d^2+t/e^2)/3,\quad v=(2d+d^{-2})/3,\quad
 w=(2e+e^{-2})/3 .
\] For later use, an upper bound on \(uA+vB+wC\) is \(9D\) whenever \[
 0<w<4D,\quad D(2uv+2uw+2vw-u^2-v^2-w^2)>uvw.                 \tag{14}
\] Indeed for \(A=yz,B=xz,C=xy\), the matrix of \(D(x+y+z)^2-uA-vB-wC\)
has positive leading principal minors by these inequalities. When u, v
or w is replaced by an upper bound, the target \(uA+vB+wC\) increases,
since A, B, C are positive. So it is enough to check (14) at the upper
bounds.

If one column collapses take \(t=1+8\rho^2\), \(d=1.6\), \(e=2.55\) on
\([1,1.4]\) and \(3.4\) on \([1.4,2]\). At the endpoints (14) holds with
\(9D=4.95(1+5(\rho-1)/9)\) by substitution. The bound holds throughout
each interval by convexity of u and linearity of D. Since
\(\max c_i\le4/(2+\rho)\) and \(1+5(\rho-1)/9\le((2+\rho)/3)^{5/3}\),
the total including rows is at most
\(2.58+4.95(4/3)^{5/3}/3^{1/3}<8.209\). For a binary column the maximum
gap ratio is at most 3 by its W values, so for a regular other column
take \(t=3,d=1.6,e=1.8\). For the small-modulus bound (14) holds with
\(9D=4.35\). To handle the larger moduli too, use the second sum when
all are at least \(.84\), and in the first estimate replace .8 by .84
and L by 1.593. Substitution still gives \(9D=4.35\) as a valid bound.
Thus even with the binary contribution the total is at most
\[ 2.58+(4/3)^{5/3}4.35/3^{1/3}+(2/3)^{5/3}1.08<8.209 \] by convexity in
\(c_1\). Two binary columns are easier.

\textbf{Two regular columns.} To get a relation on the gaps in these
columns put \(1/t\) equal to half the difference of the weighted z
means. In cell notation use the coordinates \[
 z_{ij}=Z_i/t+t\,\xi_{ij},\qquad w_{ij}=Y_j/t+t\,\eta_{ij}
\] where the \(\xi\)'s have weighted column means zero and the
\(\eta\)'s weighted row means zero, \(\sum a_j Y_j=0\). The new
variables are bounded by regularity of row and column distances, and
\(Y_j\to W_j\). The critical function \(V+I/2\) has zero partial
derivative in t holding the other variables fixed by (1). The leading
inertia term cancels exactly. The row and column squares and the
remaining inertia depend analytically on \(t^2\), with regular nonzero
distance limits. Only diagonal edges contribute a limiting first
derivative. For each pair of rows the two diagonal mass products are
equal, and their leading squared distances are opposite. Thus for some
\(\sigma_j\in\{\pm1\pm\mathrm i\}\) we have
\(\sum \sigma_j B_j/\sqrt{p_j}=0\). We now bound each of the two sums in
(13) before the factor by 3.96. The details below involve just a small
one-variable polynomial check.

Let \(r=\min |y_j|\) and relabel with weights A for r, B,C for the other
two. If \(r\ge.88\) use \(3/r^2<3.96\). Put \(b=r^3/2\),
\(\lambda=|y_r^3-1|\), using the subscript r for the minimizing index.
Take the combination of the two sums with weights \(1,b\) and divide by
\(1+b\). The r term has modulus before division
\[ A\sqrt{(1+b)(r^2+b/r^4)-b\lambda^2/r^4}. \] For each other term of
weight B with W gap ratio \(s=|p_B/p_r|\) the bound is
\(B h(1+A\lambda/(Bs))\) where \(h(X)=X^{1/3}+bX^{-2/3}\), since this
function increases from \(X=r^3\) onward. Use the analogous bound for C
with gap ratio t. These are decreasing convex functions of their gap
ratios by differentiation (for \(X\ge1\), \(2h'(X)+(X-1)h''(X)>0\)).

We have \(s+t\ge1\) and each of \(A,B/\sqrt s,C/\sqrt t\) is at most the
sum of the other two by the diagonal cancellation above. In particular t
is at least the root in \((0,1)\) of \(C/\sqrt t=A+B/\sqrt{1-t}\), by
using \(s\ge1-t\) for \(t<1\). Similarly s has a lower bound with B,C
exchanged. The two lower bounds sum to at most one, since at either
equality on \(s+t=1\) the other inequality holds. Thus decrease the
variables to sum one subject to the two lower bounds, and maximize the
convex upper function at an endpoint. Exchanging B,C if necessary, it
suffices to use \[
 T=1/\sqrt s=(1+z^2)/(1-z^2),\quad
 U=1/\sqrt t=(1+z^2)/(2z),\qquad CU=A+BT .
\] Here \(.12\le z\le.5\) since \((1+T)/U\) increases and lies between
\(1/2\) and 2 by the weight ratios.

For \(d=1.4,1.41,2,3\) use \(h(X)\le a_d+D_d(X-1)\) for \(X\ge1\), with
\(D_d=h'(d^3),\ a_d=h(d^3)+(1-d^3)D_d\). Indeed \(h''\) has sign
\(5b-X\), \(d^3>5b\), and \(a_d\ge h(1)\) by substitution at
\(b=0,.88^3/2\). Choose \(d,e,k\) from the table. Adding
\(k(A+BT-CU)=0\) gives the following bound on the combined sum before
division by \(1+b\): \[
 \begin{gathered}
 A(g+k)+B(a_d+kT)+C(a_e-kU),\\
 g=\sqrt{(1+b)(r^2+b/r^4)-b\lambda^2/r^4}+\lambda L,\quad
 L=D_d T^2+D_e U^2 .\end{gathered}\tag{15}
\] For fixed masses and \(\lambda\) this is convex in U, since
\(T=U/\sqrt{U^2-1}\) is convex and \(k>0\). A supremum of convex
functions is convex, so the supremum over \(\lambda\) is convex in U
too. It is therefore enough to check the two endpoints of each z
interval. The relation on A,B,C was used before this maximization and is
no longer needed. \textsubscript{}\textasciitilde{} z interval d e k cut
at left cut at right .12 to .20 1.41 3 .34 .55 .62 .20 to .50 1.40 2 .09
.55 .55 \textsubscript{}\textasciitilde{} From zero up to the cut,
\(3Lr^2+r^3\le1\) so the maximum in \(\lambda\ge1-r^3\) occurs at
\(1-r^3\) by differentiation. Use \(g_0=3r/2+L(1-r^3)\) there. From the
cut to .88 Cauchy-Schwarz gives \(g\le\sqrt{S/r}\) where
\(S=(1+b)(r^3+1/2)(1+2r L^2)\).

Here are details to reproduce the check of (14) with
\(u=g+k,\ v=a_d+kT,\ w=a_e-kU,\ D=3.96(1+b)/9\), using the indicated
upper bounds for g. Put \(E=2D(v+w)-vw-2kD\) and
\(F=k(2D(v+w)-vw)-D((v-w)^2+k^2)\). At each of the four endpoint entries
check positivity of the following six polynomials on the specified
intervals. \textsubscript{}\textasciitilde{} 0 to .88 w, 4D-w, E 0 to
cut 1-r\textsuperscript{3-3Lr}2, E g\_0 + F - D g\_0\^{}2 cut to .88 r S
E\^{}2 - (D S - r F)\^{}2 \textsubscript{}\textasciitilde{} These imply
(14) by expanding, with the last line using \(E>0\). All 24 tests have
strictly positive Bernstein coefficients. Explicitly, substitute
\(r=l+(h-l)X\) for interval \([l,h]\), and for resulting coefficients
\(c_j\) and degree n check \(\sum_{j=0}^i c_j\binom ij/\binom nj\) for
\(0\le i\le n\). These multiply the nonnegative basis
\(\binom ni X^i(1-X)^{n-i}\) by binomial expansion. The program sharp.py
performs these exact checks.

Finally write \(c_1=1+a,c_2=1-a\). By the same tangent as at the start,
\(\sum c_i^{5/3}\le 2+4a^2/3\). Thus \[
 |V|\le 3.25(1-a^2)/2^{1/3}+(2+4a^2/3)\,3.96/3^{1/3}
        <8.192
\] by the endpoints \(a^2=0,1/9\), contradicting (6).

\subsection*{6. Large crossing inverse distances}

Assume \(H\gtrsim R^2\). Only edges with inverse modulus comparable to H
can contribute on the scale \(H/R\) to sums of z rows over W classes and
vice versa by (9). Call these crossing edges maximal. Put
\(\delta=1/(RH^2)\). Group at z gap \(O(\delta)\), an equivalence
relation. Call such a group U active if it has at least two different W
values. All edges between different W's in U are maximal, with z gap
comparable to \(\delta\). Interchange the two columns for the other
orientation. Every maximal edge occurs in one of these ways.

\textbf{No duplicate in an active group.} Suppose two members of U in
one cell have z gap \(O(\delta)\). Their w force is strictly larger in
order than \(RH^3\), which bounds all crossing forces. The largest w
force inside the cell requires at least three labels there by
cancellation. Four or more leave just one other W in the same Z class
and a singleton in another Z class. This singleton has W zero by (8).
The two W values in the first Z class must then both be nonzero by
centering. Thus the singleton has no match and cannot satisfy its z
equation.

With exactly three in the cell all three internal w forces are
comparable to the maximum. All w gaps are comparable to some \(l=o(R)\)
and all z gaps to some \(j=O(\delta)\). Indeed by (9) a unique smallest
w gap would give a unique largest z gap, and unequal orders in a
triangle force a unique smallest gap. Their internal z forces have order
\(l^{-3/2}j^{-1/2}\gg H/R\gtrsim R\). At none of the three vertices can
their leading terms cancel by Section 2. For cancellation each vertex
needs an outside neighbor with the same W by (9), hence a different Z,
with w gap \(o(l)\) by the force size. These must be three distinct
neighbors whereas at least one outside label has different W. This
proves distinctness.

\textbf{Balance in U.} Sum w rows with masses over each whole cell. At
scale \(RH^3\) this leaves only internal contributions in active groups
of the given orientation. If there is only one such group at this Z this
proves its leading w balance, even if there are cell duplicates outside
U. Otherwise there are two groups of sizes 2 and 2 or 2 and 3 since at
most five labels have one Z. Both W's of the binary group must occur in
the other by the cell sums. At least one of those cells has exactly two
members. Write s for their z gap size, \(s\gg\delta\), and l for their w
gap size. The w row at the binary endpoint gives
\(ls^3\asymp R\delta^3\) by (9). Thus their mutual z force is larger
than \(H/R\) by a factor comparable to \((s/\delta)^4\). For
cancellation both members need outside neighbors of the same W with w
gaps \(o(l)\), since those neighbors have different Z. This already uses
two outside labels, so there can be only four labels at this Z. But then
the other cell also has exactly two members requiring two more outside
neighbors. This is impossible. Consequently there is a single active
group per active Z, of size at least three, with the stated leading w
balance.

\textbf{If all active groups are triples.} In one orientation an active
triple has the three W gaps of Section 2. Its mass-weighted
contributions to the three W-class z sums at scale \(H/R\) are nonzero
with no two in real ratio.

If there are two such triples with the same orientation they use all six
labels. Their Z values have negative real ratio by centering, and each W
triple has weighted mean zero by (8). If \(H\gg R^2\) the two W sets
must be identical for cancellation. If \(H\asymp R^2\), any W unique to
one triple gives a z sum proportional over the reals to its common Z.
Thus at most one W per triple is unique. If the W sets agree, affine
independence of the three W values gives proportional mass triples,
excluded in Section 5. With just two common W values, the two internal
potentials tend to zero: multiply the w rows internal to each triple by
mass times translated z coordinates of size \(O(\delta)\), using the
bound \(O(R+H/R)\) on the internal net forces by (9) and the equations.
Only the two matching links can contribute to V. In one column let the
masses be \(a,b,c\) with a unmatched, total L, and in the other
\(d,e,f\) in corresponding order, total N. The unmatched mass-weighted
internal z force divided by D has limiting modulus \(a|Z|\). By Section
5's gap bound the other two have moduli at most \(a|Z|T\) with
\(T=1+8a^2/\min(b,c)^2\le33\). The two z positions have negative ratio
and the gap has modulus \(M|Z|/N\). Therefore on the be link the
limiting \(be/r^3\) has modulus at most \((b+aT)N/M\), and similarly for
cf.~Hölder gives \[
 M^{1/3}|V|\le (be+cf)^{2/3}((b+c+2aT)N)^{1/3}
 \le .32^{2/3}(33.5)^{1/3}LN\le.378\,M^2 < (13/32) M^2.
\] The third inequality uses \(LN\le M^2/4\). Here \(a\le L/2\), and
\(be+cf\le.32 LN\) by Cauchy-Schwarz since \((b^2+c^2)/L^2\le.32\). For
the latter put \(a=1\) after first scaling the minimum of the three
masses to one and then decreasing a if necessary. The maximum over
\(b,c\in[1,2]\) occurs at endpoints by differentiating in each variable.

With just one active triple in the z grouping necessarily
\(H\asymp R^2\) by the W-class sums. If there is no active triple of the
other orientation then \(\sum_{Z_i=c}m_i W_i=0\) for all c by summing
and using (9). Write \(A_d=\sum_{W_i=d}m_i Z_i\). This vector is
supported on the three W values of the triple and has no two nonzero
entries in real ratio. At most two Z values occur repeatedly, since one
occurs at least three times. Singleton Z classes have W zero. For each
repeated Z value c form the real vector of masses at each W in that
class, subtracting the class total at W zero (allow a formal zero
entry). Each has zero sum and zero W moment. Their combination with
coefficients c gives A by centering. If the coefficients lie on one real
line through zero this is impossible. If independent over the reals,
both vectors are supported on the triple, so vanish by affine
independence. Again impossible.

There must then be just one active triple of each orientation. Let their
fixed coordinates be \(Z=C\) and \(W=E\). The triples must intersect,
since otherwise two of the three z sums at the W's of the first would be
real multiples of C. They intersect at a single label \((C,E)\). The
extra label F at \((X,Y)\) must have Y equal to one of the other two W
values of the first triple, and likewise X equal to one of the other two
Z values of the second, by the same reasoning. Thus for suitable i,j the
first two weighted z sums are \(m_i C,m_j C+m_F X\), both nonzero. Hence
\((m_j+m_F X/C)/m_i\) is a ratio of cyclic W gaps. Section 2 implies
\(|X/C-1|\ge1/2\): otherwise that numerator has argument with absolute
tangent at most \(m_F/(2m_j+m_F)\le1/2\) and positive real part.
Similarly \(|Y/E-1|\ge1/2\). Both links of F are bounded in inverse
modulus. Let \(K_1,K_2\) be the inverse moduli of the links whose large
gap is in z and in w. In the z row of F the first link has a force of
order \(RK_1^3\), the second one of order \(K_2/R\) by (9), and the rest
is \(O(R)\). If \(K_1\to\infty\) then \(K_2\gtrsim R^2K_1^3\), so
\(K_2\to\infty\), and the w row gives \(K_1\gtrsim R^2K_2^3\). These two
are incompatible. The two links of F have independent leading gap
directions, so their limiting inverse cube moduli are at most \(3/m\)
where m is the mass linked to F, by its rows (\(|X/(X-C)|\le3\) and
likewise in Y). Each internal triangle potential vanishes. Translate to
the intersection when multiplying by short gaps so opposite triangle
forces at that vertex drop out. For any two masses a,b in the original
system \[                     ab^{2/3}\le(M/4)^{5/3}<.10M^{5/3}. \]
Indeed \(3a+b,a+3b\le M\) since each remaining mass is at least half
either one, and the maximum on this region occurs at \(a=b=M/4\) by
differentiation. Thus the two links give
\(|V|\le2\cdot3^{1/3}(.10) M^{5/3}\), impossible.

\subsection*{7. A group of four or five}

Take an active U with at least four members. Orient with \(Z=A\) on U,
distinct W's and z gaps \(O(\delta)\). Its internal potential is
\(o(1)\) whenever its external w forces are \(O(R+H/R)\). Indeed
multiply the internal w rows by mass times z coordinates translated by
one member, using \(\delta(R+H/R)=o(1)\). This exterior bound holds
automatically for labels with Z different from A. A link below means an
edge potentially contributing because of a match of leading coordinates.
In this section when a regular inverse cube has modulus at most \(1/m\)
for one endpoint mass m, the contribution is at most \(.10M^{5/3}\) by
Section 6. In particular three such links are insufficient.

\textbf{One label F outside the Z class.} Here \(A\ne0\),
\(Z_F=-(M-m_F)A/m_F\), \(W_F=0\) by (8). A link to another W zero is
necessary. If U has five members there is just one link, with limiting
inverse cube of modulus at most the reciprocal of the opposite endpoint
mass by F's z equation since the Z gap is at least \(|Z_F|\) in modulus.
This contradicts (2) and (6).

Otherwise let B be the fifth label in the leading Z class, with z
separation of size s from U, \(\delta\ll s=o(R)\). If \(W_B\) differs
from all W's of U, then just one link to F is possible with the same
bound. For \(s=o(1/R)\) the whole class potential vanishes by the
translated w argument using span \(O(s)\) and external forces
\(O(1/R)\). For \(s\gtrsim1/R\) the potential of U alone vanishes, since
w forces from B are \(O(R)\). The z equation at B needs the link to F
because z forces from U are \(O(1/R)\), so \(W_B=0\). The potential
between B and U tends to zero: it does so termwise if \(sR\to\infty\),
and otherwise multiply B's w row by mass times its z gap from a fixed U
member. This gives \(o(1)\) since \(w_B=o(R)\), with errors
\(O(\delta R)\) from the other z gaps. Thus the sole link again gives
too little potential.

If B has the same W as a member E of U put \(l=|w_B-w_E|=o(R)\). The BE
w force dominates those from the other members of U by (9), and likewise
for z. If \(W_B\ne0\) the single link from F is regular as above. The BE
w force is thus \(O(R)\), so \(s\gg1/R\) by (9). Thus all the other
links from B to U diverge in distance, and the potential of U tends to
zero. By (2) the BE inverse distance is bounded. Both BE forces are
therefore \(o(R)\), impossible in the z equation at B.

For \(W_B=W_E=0\) the only possible links of F are to B and E. Neither
distance can vanish. Otherwise both vanish comparably by the z equation
of F, say at size d.~Then \(l=O(d^2/R)\), so the BE z force dominates
even the BF z force by a factor at least of order \(\sqrt{R/s}\),
impossible. Hence \(w_F=O(1/R)\), and the BE w force is \(O(R)\), again
giving \(s\gg1/R\). The potential of U tends to zero as before and BE
inverse distance is bounded by (2). The z equation at B now gives
\(r_{BF}^{-3}\to1/M\), forcing \(m_Er_{EF}^{-3}\to
(M-m_F-m_B)/M\) by F's row. Now \(l=O(1/R)\) makes BE distance vanish, a
contradiction.

\textbf{Two labels B,C outside the Z class.} Here U has size four.
Suppose \(W_B\ne W_C\). Each outsider has at most one link to U, plus a
possible mutual link when \(Z_B=Z_C\). All inverse distances on these
links are bounded: at an outsider the gap vectors divided by D have
nonzero limit in just one coordinate, different for the two links.
Suppose an outsider has two links, and let \(K_1,K_2\) be the inverse
moduli of the ones whose large gap is in z and in w. By (9) its z row
has forces of order \(RK_1^3\) and \(K_2/R\) with remainder \(O(R)\),
and its w row has forces of order \(K_1/R\) and \(RK_2^3\) with
remainder \(O(R)\). If \(K_1\to\infty\) then \(K_2\gtrsim R^2K_1^3\), so
\(K_2\to\infty\) and \(K_1\gtrsim R^2K_2^3\), which is incompatible. The
case \(K_2\to\infty\) is the same with columns exchanged. A single
unbounded link would leave its large force uncancelled. A nonzero W at
either requires \(Z_B=Z_C\) and \(m_BW_B+m_CW_C=0\) by summing their w
rows. The BC cube tends to \(m_B+m_C\). The common Z is opposite to A in
real ratio by centering (\(A=0\) would make all Z zero). Both outsiders
need a link to U, with limiting inverse cube modulus at most the
reciprocal of the U endpoint mass by their z rows. Three such
contributions are insufficient.

Suppose \(W_B=W_C=d\). Then \(Ad=0\) by (8). If no W in U equals d,
summing the two outside rows gives \(d=A=0\), so all leading products
vanish. Thus there is an E in U with W equal to d.~Only the triangle BCE
can contribute to the limiting potential. Put \(X=Z_B-A,\ Y=Z_C-A\),
both nonzero.

If \(X=Y\), then \(Z_B=Z_C\) is in negative real ratio to A, and
\(d=0\). A force larger in order than R in the triangle is impossible.
Indeed a largest such force in either column requires all three edges in
that column for cancellation at B,C. It must be z by the leading gaps to
E. But then the w gaps to E are comparable and the BC w gap at most that
order, making the BC z force strictly larger by (9). Thus all forces are
\(O(R)\), distances to E bounded away from zero and BC likewise by (2).
Since the BC forces are now \(o(R)\) both links to E must be bounded in
distance by the z equations, making the BC w gap \(O(1/R)\), a
contradiction.

Take \(X\ne Y\). If any triangle distance vanishes the leading z forces
require all three to collapse comparably. The triangle potential then
tends to zero by multiplying the z rows of B,C by mass times their w
gaps to E of size \(o(1/R)\). Otherwise the inverse distances are
bounded, so \(d=0\) by the w equations and \(A\ne0\). A sole bounded
link BE would give \(Z_C=0\), so \(Z_B\) and A have negative real ratio
and the BE inverse cube has limiting modulus at most \(1/m_E\).
Similarly for CE. A sole BC would require \(A=0\). Thus at least two
distances are bounded and then all three by w gap addition, with
\(w_B,w_C,w_E=O(1/R)\) by (1) at B,C and the links.

Denote the masses at B,C,E by \(a,b,e\) respectively and the mass sum of
U by L. Using limiting signed distances put \[
 T=\begin{pmatrix}
 e/r_{BE}^3+b/r_{BC}^3&-b/r_{BC}^3\\
 -a/r_{BC}^3&e/r_{CE}^3+a/r_{BC}^3
 \end{pmatrix}.
\] Write \(y=(X,Y)^t\) and \(v=\lim D(w_B-w_E,w_C-w_E)^t\). The z rows
give \((T-1)y=-(aX+bY)(1,1)^t/M\), and the w rows give \((T-1)v\)
proportional to \((1,1)^t\) too (other w forces are \(O(R^{-2})\)). If
independent, the range of \(T-1\) consists of constants, so the two
attachment inverse cubes are equal by applying T to the constant vector.
Since \(aX+bY=-MA\ne0\), the z equations give
\(e/r_{BE}^3=e/r_{CE}^3=L/M\) and \((a+b)/r_{BC}^3=1-L/M\). Thus each of
the three contributions is at most \(.10 M^{5/3}\) in modulus.

Otherwise \(v=k y\), \(k\ne0\). Put three coordinates at \(\sqrt k\)
times \(Z_B,Z_C,A\) with weights \(a,b,L\). Their weighted mean is zero.
Each distance is a signed coordinate difference. The z equations at B,C
after scaling and mass multiplication say weight times coordinate equals
the sum of two signed inverse squared differences, with antisymmetric
forces and edge coefficients \(ab,ae,be\). The E equation follows by
summation. Thus the limiting potential is the weighted sum of coordinate
squares. Rotate the coordinates by a common phase to make this sum real
nonnegative, retaining the force moduli in estimates. Let \(g,hg\) be
the two gaps of sorted real parts with g largest. We may take \(g>0\),
\(0\le h\le1\). Write \(i,j,k\) for the labels in this order, \(w_i\)
for the weights and \(d_i\) for the corresponding members of \((a,b,e)\)
used in the pair coefficients. The equation at i bounds \(g^3/M\) by \[
 F=\frac{d_i(d_j+d_k/(1+h)^2)}{w_i(w_j+w_k(1+h))}.
\] Use the midpoint of the projected extremes as trial center, giving
variance at most \(M(1+h)^2g^2/4\). We need \((1+h)^2 F^{2/3}/4<13/32\).
If \(w_j=L\) then \(F\le(e+2)/(e+5)\le4/7\) and the variance is also at
most \((a+b)g^2\le M g^2/2\) using the middle position as trial center.
This suffices directly. For \(w_i=L\) and \(w_k=L\) respectively upper
bounds for F, with \(u=1+h\), are \[
 \frac25\,\frac{2+1/u^2}{2+u},\qquad
 \max_{v=1,2}\frac{2+v/u^2}{2+(v+3)u}.
\] These follow by the mass ratios, \(L\ge e+3\) and taking endpoints of
a linear fractional expression. On the four intervals of h split at
\(.35,.6,.8\), use right endpoints in \((1+h)^2\) and left in F. Each
resulting bound is less than .405 by substitution. This completes the
large H proof.

\subsection*{8. The balanced cells}

Now \(H=o(R^2)\), so (10) holds. Consider the bipartite graph of
distinct nonzero Z and W values, with an edge per cell having both
entries nonzero. Each incident vertex has at least two distinct
neighbors by (10). With at most six edges this gives a rectangle, a
complete two-by-three grid up to exchange, or a six-cycle: each side has
size at most three, and with three on both sides all degrees are two. A
six-cycle would give three successive negative real ratios of Z's around
the cycle, impossible. A complete two-by-three array has one label per
cell and proportional mass triples by (10), excluded by Section 5.

On a rectangle the matrix of cell masses has rank one by (10). Two
adjacent doubled corners are treated in Section 9. The other repeated
possibilities are one double or triple (with a possible singleton at the
leading origin) or opposite doubles. Use the repeated-corner calculation
in Section 14. To make explicit why that local calculation applies here,
each neighbor along a side is a singleton, and Section 2 supplies
precisely the noncancellation and nonreal ratios for any triple. In the
leading internal net force patterns use mass weights throughout. Thus
the entries except the linked one are positive multiples of one leading
value, and the linked entry is minus their sum. In the derivative
identity multiply each translated entry by its mass in the sums A and B.
Those are the only changes before estimating the surviving links. Each
has inverse cube of limiting modulus at most the reciprocal mass of the
endpoint opposite the singleton by the negative ratio of the leading
values. Their total contribution is at most \(4(.10)M^{5/3}\) by Section
6, impossible. (The bound of Section 6 is in fact \(.0993M^{5/3}\), so
the total is below \(.398M^{5/3}\), against \(13/32=.40625\).) This use
of Section 14 requires only its local argument from the subheading on
repeated corners through vanishing of G, not its numerical application.

With single labels the two extra points are both at the leading origin
or form an opposite pair up to positive factors on one axis, by (10) at
the zero values. At the origin their only bounded link has cube tending
to their mass sum m: external forces are \(O(R^{-2})\), and their larger
coordinate gap is at least their distance in modulus, so
\(|1-m/r^3||r|=O(R^{-2})\) by subtraction. On an axis, if both extra
points match corners in the nonzero coordinate, once again there is a
complete grid, including the zero row, with mass ratios fixed by (10).
With neither matching, their mutual link again has cube tending to their
mass sum by subtraction. In both separate binary cases the two side
vectors at each corner are independent in leading order and the
corresponding inverse cubes give the respective two-label balances
(subtract the two leading equations along each side). The five binary
contributions contradict (2) and (6).

If just one matches, there is one three-label column, say with W entries
\(x,y,0\) and weighted zero W mean. No inverse distance can diverge.
Otherwise a force at scale \(RH^3\) must cancel. Each cell is single,
and only that triple supplies enough neighbors in one direction. Its
leading gaps are collinear, impossible by (3). Thus the triple obeys
(4), and all other links with a coordinate match give the two-label
balances by (1) in the large coordinate of the link. Normalize total
mass to one. Put \(s=m+n\) for the endpoint mass sum of the triple and e
for its third mass, so \(s+e\le2/3\). The four binary links have sum of
endpoint masses at most \(2-s-1.5e\), counting the two vertices of the
other column twice and the others once. By (4) the total is at most \[
 .158(2-s-1.5e)+s(s+8e)^{2/3}/4 <13/32.
\] For verification use \(x^{2/3}\le .54x+.53\) (differentiate). The
resulting bound is linear in e. Substitute \(e=0\) and \(e=2/3-s\) and
maximize the quadratics on \(0\le s\le1/2\).

\subsection*{9. A repeated row}

It remains to handle a rectangle with a pair at each cell of one row,
and a single label at each cell of the other. Normalize W to 1 in the
repeated row and the Z gap to 2. Use horizontal for edges between
columns in the same row, vertical for edges between rows in the same
column. We keep \(H=o(R^2)\), which ignores distances inside a cell.

At the two singletons the horizontal distance has cube tending to their
mass sum by the z equations (vertical z forces are \(O(H/R)=o(R)\)). In
either column the two vertical inverse distances are bounded. Otherwise
both have to be comparable by the singleton w row. For their maximal
inverse modulus N the duplicate z gap would be \(O(1/(RN^2))\), giving
internal w force much larger than \(RN^3\) by (9), impossible since
horizontal w forces are \(O(H/R)=o(R)\). Thus internal w forces are
\(O(R)\), forcing the duplicate z gaps much larger than \(1/R\). There
is therefore just one bounded vertical link per column: at most one by
the gap, and at least one by the singleton w equation. The mass of the
linked duplicate times its inverse cube has limiting modulus at most 1,
since the two W's have negative real ratio. Each vertical inverse cube
has modulus at most the reciprocal mass of its linked duplicate.
Together with the singleton binary these give at most \(.279 M^{5/3}\)
by Sections 2 and 6. Write \(N\) for the mass of the repeated row in the
rest of this section, so \(N\le .8M\).

Call the linked duplicate L and its partner F in each column. Let their
masses be \(y_i,x_i\) respectively in column \(i=1,2\), \(n_i=x_i+y_i\),
and \(a=x_1y_2,\ b=y_1x_2\). The singleton masses are proportional to
\(n_i\) by (10). Hence the two Z's are \(\xi_1=2n_2/(n_1+n_2)\) and
\(\xi_2=-2n_1/(n_1+n_2)\). Use the actual w coordinate of \(F_1\) as D.
Put \[
 u_i=z_{F_i}-z_{L_i},\quad v_i=w_{F_i}-w_{L_i},\quad
 r_i^2=u_i v_i,\qquad
 g_i=\frac{x_i y_i u_i}{D r_i^3},\quad b_i=\frac{y_i v_i}{D r_i^3}
\] where \(r_i\) is the signed duplicate distance. The F rows give
\(b_i\to1\), since the vertical distance at F diverges, and
\(|g_i|=O(H^3)\). In particular \(r_i\to0\) since \(v_i=o(R)\). We have
the exact identities \[            D^2 g_i b_i=x_i y_i^2/r_i^4,\qquad
               g_i D v_i=x_i y_i/r_i.                             \tag{16} \]

If H diverges, horizontal edges of inverse modulus comparable to H in
the repeated row form a matching covering all four labels. Indeed a
duplicate w gap of order \(O(1/(RH^2))\) would give z force much larger
than \(RH^3\) by (9) since the z gap is \(o(R)\). Thus the edges form a
matching and at each endpoint the internal z force must cancel the large
horizontal force. Its partner then needs such a link too. Consequently
\(|g_i|\asymp H^3\) and \(|r_i|^{-1}\asymp
R^{1/2}H^{3/4}\gg H\) by (16). Thus for bounded or divergent H both
duplicate potentials dominate each other term of V individually, and so
must cancel at leading order. We get \[
 \frac{r_2}{r_1}\to-\lambda,\quad\lambda=\frac{x_2y_2}{x_1y_1},
 \quad \frac{v_2}{v_1}\to-\gamma,\quad\gamma=\lambda^3 y_1/y_2,
 \quad \frac{g_2}{g_1}\to1/\gamma .                               \tag{17}
\] The last two follow from the b equations and (16).

Put \(s=|v_1|,\ j=|u_1|,\ \rho=|r_1|\). These also give the orders of
the corresponding quantities in column 2. We have \[
 \rho\asymp(s/R)^{1/3},\qquad j\asymp R^{-2/3}s^{-1/3}\gg1/R,
 \qquad |g_1|\asymp j/s .
\] For bounded H, \(s\gtrsim R^{-1/2}\). For divergent H, \[
 s\asymp R^{-1/2}H^{-9/4},\qquad j\asymp R^{-1/2}H^{3/4}.
                                                                    \tag{18}
\] In either case \(s\gg1/(RH^2)\).

Write A,B for the signed inverse distances on \(F_1L_2,L_1F_2\) and P,Q
for those on \(F_1F_2,L_1L_2\) (local notation). When H diverges the
matching must use A,B by the negative ratio of the v's. When H is
bounded at least one horizontal distance in this row stays bounded by
the mass-summed z equations of the two duplicates in column 1. If FF
were bounded all three others would diverge since \(Rs\to\infty\) and
\(v_2/v_1\to-\gamma<0\). Then the two L equations in z would give
opposite signs for the limiting g's, impossible. Similarly for LL. Thus
at least one mixed edge A or B has w gap \(o(s)\). Consequently \[
 |P|,|Q|\asymp K=(Rs)^{-1/2}=o(H).
\] If both mixed edges have bounded distances then \(\gamma=1\) by
adding their oriented w gaps with opposite signs. Whenever \(\gamma=1\)
the FF and LL gaps are asymptotic to \(v_1,-v_1\) respectively in the
orientation from column 1 to 2, so \(P^2/Q^2\to-1\).

Let \(D'\) be half the actual singleton z gap. Every z in column i is
\(\xi_iD'+O(j+1/R)\) by centering since vertical linked z gaps are
\(O(1/R)\). All four repeated-row w's are \(D+O(s)\). We have
\(D'/D\to1\). Write \[
 E=s/R+H/R^2+(Rj)^{-3/2},\qquad
 J=(j/R+R^{-2})(1+K^3)+R^{-2}.
\] The F w equations, and z equations summed after mass multiplication
on \(F_1,L_2\) and on \(F_1,L_1\) respectively, give \[
 \begin{aligned}
 b_i&=1+O(E),\\
 g_1-g_2&=(D'/D)\bigl(x_1\xi_1+y_2\xi_2
          -2(x_1x_2 P^3-y_1y_2 Q^3)\bigr)+O(J),\\
 aA^3+bB^3&=n_1\xi_1/2+O(K^3+(1+H^3)(j/R+R^{-2})).
 \end{aligned}                                                    \tag{19}
\] Indeed the distant vertical w force at F divided by R is
\(O((Rj)^{-3/2})\) by (9), and vertical z forces divided by R are
\(O(R^{-2})\). In the second line the mixed force cancels exactly. Only
on surviving horizontal edges do we replace the z gaps by \(2D'\).

\textbf{Bounded H.} If \(\gamma\ne1\), only one mixed distance stays
bounded and the other mixed w gap has size comparable to s. The
horizontally unlinked label in each column fixes its g to a nonzero
constant times \(D'/D\) up to \(O(K^3+j/R+R^{-2})\) by its z row. Thus
\(s,j\asymp R^{-1/2}\) and these errors and E are \(o(\rho)\). The
fourth powers in (16) then give \(r_2/r_1=-\lambda+o(\rho)\), so the
duplicate contribution vanishes. A single mixed link gives the same
bound as for two mixed links below by the last line of (19).

If \(\gamma=1\), then \(g_1-g_2\to0\), so \(x_1\xi_1+y_2\xi_2=0\) by
(19). If \(|g_1|\) has nonzero limit the same \(o(\rho)\) argument
applies, now via the second line of (19). If \(g_i\to0\), both mixed
distances stay bounded by the z rows and \(v_1+v_2=O(1/R)\). Thus
\(r_2/r_1=-\lambda+O(E+1/(Rs))\) by the b equations. Here \(E=o(\rho)\)
since \((Rj)^{-3/2}\asymp(s/R)^{1/2}\), and
\(1/(Rs\rho)\asymp j/s\to0\). Again the duplicate contribution vanishes.
For two mixed links with \(g_i\to0\) the z rows give the usual binary
balances on each link since the internal z forces are negligible. Thus
the two links give at most \(.158 N M^{2/3}\) by (4)'s binary estimate.
For two bounded mixed distances with nonzero g limits,
\(v_1+v_2=o(s\rho)=o(1/R)\) gives \(A^{-2}-B^{-2}\to0\). Thus
\(B/A\to\pm1\), and (19) bounds their combined contribution by
\(|a\pm b|^{2/3}(n_1\xi_1/2)^{1/3}\) (the corresponding \(a\pm b\)
cannot vanish). The single-link case has just its own mass product in
place of \(|a\pm b|\). Since \(a+b\le(5/9)n_1n_2\) by taking endpoints
of \(x_i/n_i\in[1/3,2/3]\), the bound is at most
\((5/9)^{2/3}N^{5/3}/4\). In both alternatives the total is below
\((13/32)M^{5/3}\).

\textbf{Divergent H.} We have \(\gamma=1\) and \(|A|,|B|\asymp H\).
Using (18) gives \(H^3j/R=o(K^3)\), \(H^3 E=o(1+K^3)\) and
\(J=o(1+K^3)\). For example \(K^3\asymp R^{-3/4}H^{27/8}\), and the
ratios of \(H^3j/R,H^4/R^2,H^3(Rj)^{-3/2}\) to \(K^3\) have orders
\((H/R^2)^{3/8},(H/R^2)^{5/8},H^{-3/2}\), respectively. Thus
(16),(17),(19) give \[
 aA^3+bB^3=O(1+K^3),\qquad
 |1+r_2/(\lambda r_1)|+|1+v_2/v_1|=O((1+K^3)/H^3).              \tag{20}
\] Here and below taking a fixed nonzero power near 1 preserves the
order of a difference from 1.

If K stays bounded below, use the exact difference of the mixed w gaps
to get \[
 A^{-2}-B^{-2}=2D'(v_1+v_2)+O((j/R)H^{-2}).                      \tag{21}
\] By (20) this is \(O(K/H^3)+o(H^{-2})=o(H^{-2})\). Thus \(B/A\to-1\)
and \(a=b\) by the cube sum. Together with \(\gamma=1\) this gives
\(x_1=x_2=x,y_1=y_2=y\) and \(\xi_1=-\xi_2=1\). In fact
\(|A^{-2}-B^{-2}|=O(K^3/H^5)\) by the cube sum. Hence \[
 |1+v_2/v_1|=O(K^5/H^5+jK^2/(RH^2))=o(K^3/H^3),
\] since \(jH/(RK)\asymp(H/R^2)^{5/8}\to0\). By the b equations and (16)
this gives \(g_1-g_2=o(K^3)\), so (19) yields
\[                 x-y-2(x^2P^3-y^2Q^3)=o(K^3).                 \tag{22} \]
As \(P^2/Q^2\to-1\), the two cubes have asymptotically perpendicular
arguments. Thus K cannot diverge. With K bounded above and below,
\(A+B=O(H^{-2})\) and \(1+r_2/(\lambda r_1)=o(K^3/H^3)=o(\rho)\) since
\(K^3/(H^3\rho)\asymp K\). Hence the mixed and duplicate potentials
vanish. Equation (22) gives \(x^2|P|^3,y^2|Q|^3\le |x-y|/2\) in the
limit. The two contributions are at most
\((x^{4/3}+y^{4/3})(|x-y|/2)^{1/3}
\le (N/2)^{5/3}/6^{1/3}\) since \(|x-y|\le(x+y)/3\). This again gives
too little potential.

Finally let \(K\to0\). Write \(T=x_1y_1/r_1+x_2y_2/r_2\) and
\(U=aA+bB\). Constancy of V gives \(T+U=O(1)\) and hence \(T=O(H)\). We
claim \(T=U/3+o(H)\). Put \(r_2/r_1=-\lambda(1+\eta)\). Then
\(\eta=O(\rho H)=o(1)\) and \(v_1+v_2=v_1(-3\eta+O(\eta^2+E))\) since
\(\gamma=1\). We have \(E=o(\rho)\): here (18) and \(K\to0\) imply
\(H=o(R^{2/9})\). Using (16) gives
\[                 T=-g_1D(v_1+v_2)/3+o(H). \] On the other hand
\(g_1=-2(D'/D)aA^3+O(1)\) by the z row at \(F_1\). Substituting (21)
gives \(T=(aA^3/3)(A^{-2}-B^{-2})+o(H)\) and (19) proves the claim. Thus
\(U=o(H)\), so \(B/A\to-a/b\), which combined with (20) forces \(a=b\),
\(B/A\to-1\). Then \(U=O(H^{-2})\) by the cube sum. We may now replace
the \(o(H)\) errors by \(o(1)\): \(T=O(1)\) gives \(\eta=O(\rho)\),
\(Hj/R=o(1)\), and \(E=o(\rho)\). Hence T vanishes too. Only the three
regular singleton links remain, contradicting (2). This finishes the
repeated-row analysis.

\subsection*{10. The leading axes and different scales}

The only remaining possibility at a pole of an individual product is
that every \(Z_i W_i=0\). Let A be the labels with nonzero Z, B those
with nonzero W and O those with both zero. By centering \(|A|,|B|\ge2\).
We prove all individual products are bounded or obtain a contradiction
to (2) and (6).

First let \(|O|\le1\). Suppose \(L=\max_{i\in A}|w_i|\gg1/R\). Include
the possible single O label with A only if its w coordinate is \(O(L)\).
In the resulting group of at most four labels rescale reciprocally by
factors of size \(\sqrt{L/R}\) on z and \(\sqrt{R/L}\) on w, using
powers of a local parameter. The new scale is \(S=\sqrt{RL}\to\infty\).
Call the leading coordinates X,Y. X is nonzero exactly on A,
\(\sum_A m_i X_i=0\), and some Y is nonzero on A. In the equations on A,
external forces are \(o(S)\): distances to B have order R originally,
and an omitted O label has w gap much larger than L and z gap comparable
to R. In scaled coordinates an omitted O label thus has z gap comparable
to S, w gap much larger than S, and (9) gives the estimate. No equation
at an included O label is assumed.

If there is no included O, summing gives \(\sum_A m_iY_i=0\). Crossing
inverse distances inside the group have maximum \(o(S^2)\). Indeed
otherwise form active groups as in Section 6 with S replacing R. Each
uses at most three labels in one projection class since both columns are
nonconstant. In an active group the opposite values are distinct because
a cell of two would have an excessive internal force. The sums over
whole cells require a triangle. Two active triples cannot coexist, since
different orientations intersect in at most one label. For a single
active triangle the three opposite-class sums must have nonreal ratios
by Section 2 if the inverse maximum is comparable to \(S^2\); if larger,
its nonzero net forces on that scale are already impossible. Yet at
least two sums are real multiples of a common coordinate since only one
label remains. This proves the small inverse bound. Thus (10) applies in
this group and only a rectangle on four labels is possible. Each side
cube tends to the sum of its endpoint masses. The remaining two B labels
form a binary with cube tending to their mass sum by the original w
difference equation. Cross distances diverge, contradicting (2) and (6).

With one included O we have \(|A|\le3\). No X class of A has size three,
and X zero occurs just once. Suppose crossing inverse distances have
maximum \(H'\gtrsim S^2\) within the group. At scale \(S(H')^3\) the
internal forces have zero leading net sums at every label, including O
by antisymmetry after mass weighting, since they do at each A label. An
active group at fixed X is impossible by the two-label bound. One at
fixed Y has at most four labels and cannot contain a duplicate by the
excessive internal force argument. No active group at fixed Y is a
binary. Indeed let a, b be the two members of one, and add the
mass-weighted leading net z forces over the cell of a, the labels with
the same X and Y as a. Each of these is zero, at O by the antisymmetry
just noted. Forces inside the cell cancel in the sum, and the ab force
has exact order \(S(H')^3\). So another member of this cell has a force
of that order from a label with the same Y and a different X, and hence
lies in a second active group at this Y. The same holds for the cell of
b. Both cells then have at least two members, so two different X values
are duplicated. This is impossible, since the group has at most four
labels and X zero occurs once: the two duplicated values would both be
nonzero and use four labels of A, while \(|A|\le3\). Thus there is a
triangle with distinct X or a four-label group with all X distinct.

For a triangle its X values are noncollinear by Section 2. Therefore no
X can be duplicated on A (a duplication makes all A values collinear
through zero by centering). At two A vertices of the triangle the
mass-multiplied w rows on the left have leading values at scale S that
are real multiples of one number. On the right at scale \(H'/S\), they
have nonzero limits in nonreal ratio. All other contributions vanish on
that scale. This is impossible whether \(H'/S^2\) tends to infinity or
not.

In the four-label case all internal w gaps are \(O(1/(S(H')^2))\). Thus
the entire internal potential tends to zero, by taking the z equations
at the three A members and multiplying by mass times w gaps to O. The
only remaining potential comes from the two B members and O. Their
original leading w coordinates satisfy the assumptions of (4),
contradicting (2) and (6).

If crossing inverse distances in the included group are \(o(S^2)\),
summing w equations over each nonzero X forces weighted Y sum zero
there. Hence two A labels have common X and opposite nonzero Y up to
positive factors. Every other A label has Y zero. One of the two nonzero
Y's is unmatched even by O, so its z equation gives zero X, impossible.

This proves \(w_i=O(1/R)\) on A and likewise \(z_i=O(1/R)\) on B in the
case \(|O|\le1\).

\textbf{Two labels in O.} Write them as F,G. Take H the maximum inverse
modulus, at least 1, excluding FG. If H diverges an edge of maximal
inverse must occur in the group A,F,G or in B,F,G. Take the former by
exchange. On that edge the z gap is comparable to R, the w gap
\(O(1/(RH^2))\). Group at this latter w scale among A,F,G. If both F and
G belong to a group containing an A member their mutual z force is
larger than \(RH^3\) by (9) since their z gap is \(o(R)\). No other
force can cancel it. Otherwise each A vertex incident to such an edge
needs at least two maximal edges by its z equation. That requires both A
labels and one of F,G, with collinear z limits. Cancellation at both A
vertices is impossible by Section 2. Thus H is bounded. It follows at
once that \(w_i=O(1/R)\) on A since every incident z gap is comparable
to R. Likewise \(z_i=O(1/R)\) on B.

\textbf{Intermediate positions.} If \(|z_Fw_F|\to\infty\) for any F of O
then both its coordinate moduli are much larger than \(1/R\) and much
smaller than R. All its distances to A and B diverge. Their forces on it
are \(o(|z_F|),o(|w_F|)\) in their respective columns. For example z
forces from A are \(O(R/(R|w_F|)^{3/2})\), whose ratio to \(|z_F|\)
tends to zero since \(|z_F w_F|\to\infty\) and \(R|w_F|\to\infty\). The
other comparisons follow by exchange or immediately. Therefore another
label G of O is necessary, with \[ z_F\sim m_G z_{FG}/r_{FG}^3,\qquad
   w_F\sim m_G w_{FG}/r_{FG}^3 . \] Multiplication forces
\(r_{FG}\to0\), so G has the same leading coordinates as F in each
column. It has the same negligible external forces, contradicting the
mass-weighted sum of the two equations.

This excludes every pole of an individual squared radius. All those
functions are constant, and Section 3 excludes the curve. This proves
the main theorem.

\subsection*{11. Complex isolation and openness}

The argument in fact yields isolation of each physical point in the
complex system (1) on the slice, even without imposing a center label. A
nonisolated point gives a curve through it. The radius-pole proof still
applies unchanged. In Section 3 one possibility needs to be added: if
label 0 is at the origin at the physical point, \(z_0w_0=0\) identically
on the curve might mean just one column vanishes identically there.

Suppose \(z_0=0\) identically and \(w_0\) is not identically zero,
interchanging columns if necessary. For each of the five other labels,
\(p_i=z_i w_0\) vanishes at the physical point but is not identically
zero. Thus \textbf{each has a pole somewhere}. At a pole of any of them
at least one is bounded because \(\sum_{i\ne0}m_i s_i^2/p_i=-m_0\) by
centering. In fact at least two are bounded. With just one, say j, we
would have \(p_j\to-m_j s_j^2/m_0\), whereas the z row at 0 gives
\[ 0=\sum_{i\ne0}m_i p_i/r_{i0}^3,\qquad r_{i0}^2=s_i^2-p_i, \] in which
all terms except j vanish.

Thus each group of common positive pole order of p has at most three
labels. After reciprocal scaling for such a group all external forces
tend to zero as in Section 3, including from 0 whose scaled w diverges
with z zero. The group centers by summing the two columns and is not a
singleton.

In fact no group of three is possible, for \textbf{any positive masses}.
Write \(e=m_0\) and consider the remaining two noncentral labels, of
masses a,b. Use \(w_0=1\) so their z's are their bounded p's. The other
three w's tend to zero. By w centering either both p's vanish or neither
does.

If neither vanishes the two labels together with 0 satisfy limiting
three-body equations. Indeed all exterior forces tend to zero since the
three bounded labels have w limits different from zero. No single
vanishing distance at a vertex is possible, and three vanishing
distances would require one common coordinate throughout, impossible by
centering. The columns are independent since \(z_0=0,w_0=1\). Thus the
three squared distances are the group mass N to the \(2/3\) power times
cube roots of unity by (7) with no external center. All are real. A
single nonreal one violates reality of the group inertia by the pair
formula. Two or more give a vertex where both incident squared distances
have negative real parts, contrary to
\(\sum_{j\ne i}m_j r_{ij}^2=N s_i^2+I_{\rm group}>0\) within the group.
But three equal squares force each radius square positive: for example
at 0 the value is \((a^2+ab+b^2)/N^{4/3}\) by the same pair formula.

If both p's vanish the two w's diverge in negative mass ratio. In the w
equation at 0 their two divergent terms must cancel at leading order.
Thus the two limiting inverse cubes to 0 agree, giving the same radius s
and the same sign \(\eta=\pm1\). At each of the two labels divide the w
equation by its own w. The other noncentral partner has opposite
limiting w ratio, and opposite z ratio by equal radii. Under reciprocal
scaling to finite coordinates the binary distance thus has nonzero
finite limit, say r. The three exterior labels contribute negligibly. We
get \[
 1=\eta e/s^3+(a+b)/r^3.
\] Summing the two scaled z rows with masses therefore forces the two
limiting z's to center as well, since \(1-\eta e/s^3\) is nonzero. The
center contribution in these scaled rows is exactly the limiting inverse
cube times e times the scaled z, and the three exterior interactions
vanish by the order separation. Thus \(a=b\), \(r=\pm2s\) and
\(s^3=\eta e\pm a/4\).

On the other hand the w equation at 0 has a finite next term. Each of
these two contributions before its mass is \[
 (1-w_i)\eta(s^2-p_i)^{-3/2}
 =\eta s^{-3}(-w_i-1/2+o(1))
\] since \(p_i w_i=s^2\), using the analytic power positive at
\(p_i=0\). The other three terms vanish and the mass-weighted sum of the
two w's tends to \(-e\). Thus \(s^3=\eta(e-a)\), impossible. This proves
the exclusion of triple pole groups.

Every noncentral label must therefore have a possible partner among the
noncentral labels by the binary equations at a pole and (5). This is
impossible by a useful general estimate. Normalize the largest
noncentral mass to 1 with the corresponding length change. Write y for
the second largest. Since \(b/(a+b)^{2/3}\) increases in b, the two
largest masses contribute at most \(y/(1+y)^{1/3}\) in total to I, and
each remaining mass x contributes at most x. Yet \(P/M^{1/3}\) starts at
\(y/(1+y)^{1/3}\) for the two and increases by at least x on adding any
further noncentral mass x in decreasing order. Indeed with current total
S and pair sum B the increase is at least \[
 \frac{x(S-B/(3S))}{(S+x)^{1/3}}\ge x,                                                     \tag{23}
\] by the tangent to the cube root, \(B\le S(S-1)\) and
\((2S+1)/3\ge(2S-1)^{1/3}\ge(S+x)^{1/3}\) since \(x\le S-1\). Adding the
mass at the center strictly increases the bound and adds nothing to I, a
contradiction. This proves complex isolation.

Consequently the result holds in some open neighborhood of the entire
closed factor \(2\) region after normalizing the least mass to 1. Here
are the compactness details. For a convergent sequence of positive
masses with positive limits, real physical solutions at multiplier one
stay away from collisions. Otherwise pass to a subsequence with least
distance d tending to zero and all distance ratios to d converging in
the extended sense. Take a group at distance \(O(d)\) realizing this
minimum, subtract the group's mass-averaged equation from each row,
multiply by \(d^2\), and rescale the translated group positions by
\(1/d\). External terms vanish and the left sides tend to zero. The
limiting distinct real positions would have zero internal forces,
impossible by the positive potential from the pair sum. The forces and
hence all positions are then bounded.

Failure of the neighborhood assertion gives normalized masses tending to
the closed region with complex-nonisolated physical points. Indeed
infinitely many physical points give such a point. Take a convergent
subsequence. About its physical limit, in the space of positions and
distances, choose a closed ball with no other solution at the limit
masses, on which every distance stays away from zero. On this ball
system (1) is continuous in positions, distances and masses, so limits
of solutions there are solutions at the limit masses. A
positive-dimensional complex component through the perturbed point must
reach the sphere. Take a curve through that point and use the smooth
projective model, on which some affine coordinate has a pole. A path
toward it avoiding the finitely many excluded points crosses the sphere.
Taking limits on the sphere contradicts isolation. This continuity
argument alone gives no numerical factor beyond \(2\).

\subsection*{12. Three rigid pairs}

This section is independent of the others except for the setup in
Section 1.

\textbf{Lemma.} Suppose that on the curve the six labels split into
three pairs, pair i having masses \(a_i,b_i\) and positions
\(p_i,-\kappa_ip_i\) in both columns with \(\kappa_i=a_i/b_i\), and that
all squared radii are positive constants. Then all ratios of the z
coordinates are constant.

\emph{Proof.} Write \(z_i\) for the z coordinate of \(p_i\) and
\(s_i^2=z_iw_i\). Vary the three \(z_i\) freely with \(w_i=s_i^2/z_i\).
The inertia does not change, and \(dV=-dI/2\) at a solution for
arbitrary variations of positions. So the logarithmic derivatives of V
in the three \(z_i\) vanish. The distance within a pair is constant. Let
\(H_{ij}\) be the sum of the four terms of V between pairs i and j. For
multiples \(\lambda p_i\) and \(\mu p_j\) the squared distance is \[
 \lambda^2s_i^2+\mu^2s_j^2-\lambda\mu\left(s_j^2\frac{z_i}{z_j}+s_i^2\frac{z_j}{z_i}\right).
\] \emph{Expansion.} As \(|z_i/z_j|\to\infty\) we claim
\[ H_{ij}=K_{ij}(z_j/z_i)^{1/2}(1+O(z_j/z_i)),\qquad K_{ij}\ne0. \] Up
to a common factor and signs, the two terms with \(\lambda\mu>0\)
contribute \(a_ia_j\) and \(b_ib_j\sqrt{b_ib_j/(a_ia_j)}\) to
\(K_{ij}\). The two with \(\lambda\mu<0\) contribute
\(a_ib_j\sqrt{b_j/a_j}\) and \(b_ia_j\sqrt{b_i/a_i}\), times
\(\pm\mathrm i\). So \(K_{ij}=0\) needs equality of moduli within each
of the two couples, that is \(a_ia_j=b_ib_j\) and \(b_i/a_i=b_j/a_j\).
Then \(a_i=b_i\) and \(a_j=b_j\). In that case \(p_i-p_j\) and
\(-p_i+p_j\) have the same square, and their distances have the same
sign at the physical point, so they are equal on the whole curve. The
same holds for the other couple. The two terms of each couple then add,
and \(K_{ij}\ne0\) after all.

Suppose some ratio varies, and take a pole of it. \emph{If the three
orders of the \(z_i\) are distinct}, say \(|z_1|\gg|z_2|\gg|z_3|\), the
logarithmic derivative in \(z_1\) has the single leading term from
\(H_{12}\), which is impossible.

\emph{Otherwise} one pair is separated from the other two. Exchanging
columns if necessary, let \(|z_1/z_2|\to\infty\) and
\(z_3/z_2=y\to y_0\ne0,\infty\). Put \(t^2=z_2/z_1\). Apart from
constants \[ V=H_{23}(y)+t(K_{12}+K_{13}\sqrt y)+O(t^3), \] where the
remainder is analytic near \((0,y_0)\) and keeps this order after
differentiation in y. The four squared distances in \(H_{23}\) depend
only on y. None vanishes at \(y_0\). Indeed one vertex cannot have two
vanishing links to the other pair: it would agree in z with one member
and in w with the other, and the product of the two relations would make
a squared radius negative. A single vanishing link at a vertex is
impossible, since one of its two forces is unbounded while the partner
is at constant distance and the forces from pair 1 tend to zero. So
\(H_{23}\) is analytic at \(y_0\).

The derivative in t gives \(K_{12}+K_{13}\sqrt y=O(t^2)\), hence
\(y-y_0=O(t^2)\). The derivative in y gives first \(H_{23}'(y_0)=0\), so
\(H_{23}'(y)=O(t^2)\), and then \(0=tK_{13}/(2\sqrt{y_0})+O(t^2)\). This
contradicts \(K_{13}\ne0\). \(\square\)

\section*{Part II. Five equal masses and one at least as heavy}

\textbf{Theorem.} With masses \(1,1,1,1,1,t\) for any real \(t\ge1\)
there are finitely many planar central configurations up to similarity.
Here and below any common mass factor is immaterial. For
\(1\le t\le6/5\) this is contained in the theorem of Part I.

We give the changes to Part I, using its lemmas only where their proofs
apply to the new masses. Assume \(t>6/5\), call its label heavy and all
others light. Use the curve in Section 1, imposing the two center
equations on a center label if there is one (that is, fixing both its
coordinates at zero). Put \[
 M=t+5,\qquad J=5(t+2)/M^{1/3},\qquad V=I\ge J>5t^{2/3}.
\] The last inequality follows by cubing. The binary contribution bound
is now \(2^{-1/3}\) for light endpoints or \(t/(t+1)^{1/3}<t^{2/3}\)
otherwise.

\subsection*{13. Replacement estimates}

In (3) collinearity is still impossible. With \(p_1,p_2\) on one ray and
\(p_3\) opposite, the two ratios \(d_i/(-d_3)\) for \(i=1,2\) would have
positive real cubes and sum 1. They must both be positive real. But at
least one \(B_i\ge B_3\) because the highest edge weight occurs at least
twice, and \(|p_i|<|p_3|\), impossible. Thus the noncancellation and
nonreal-ratio conclusions in Section 2 persist. The exclusion of
arguments of modulus at most \(\pi/6\) holds for \(p_1/p_2\) when
\(B_1=B_2\ge B_3\), by the same proof with lower bound 1 for the moduli
of the two d ratios.

For three light labels, any cyclic ratio \(v=p_1/p_2\) has \(|v|\le6\).
Indeed cubing the sum of the three cubes of d, which equals three times
their product before cubing, gives \((1+v+v^2)^3+27v^2(1+v)^2=0\). If
\(x=|v(1+v)|>30\) then \((x-1)^3>27x^2\), impossible. Also \(|v-2|\ge1\)
by the argument exclusion.

For the triple with one zero entry of Section 2 we retain all formulas
up to the numerical bound (4). In particular when the endpoints are
light the upper bound is \((2+8e)^{2/3}/2\), where \(e\le t\) is the
third mass. This is less than \(5t^{2/3}\).

Here are the projection inequalities used twice below. Take the three
coordinates of the last paragraph of Section 7 with inertia weights
\(w_i\) and pair force coefficients \(d_i d_j\). For convenience we list
the three needed sets of data, with \(N=\sum w_i\). The bound on
absolute potential is \(P_*/N^{1/3}\). \textsubscript{}\textasciitilde{}
w d P\_* t,1,4 t,1,1 5(t+2) 1,1,t+3 1,1,t 5(t+2) 1,1,t 1,1,t 3(t+2)
\textsubscript{}\textasciitilde{} Decreasing the force coefficients also
works. Indeed in order \(i,j,k\) of real parts after rotating the
inertia to be real nonnegative, put \(a,b,c=w_i,w_j,w_k\), gaps
\(g,hg\), \(0\le h\le1\) (reversing if necessary). If \(g=0\) the bound
is immediate. Otherwise the first force and projected variance give \[
 g^3\le\frac{N d_i(d_j+d_k/(1+h)^2)}{a(b+c(1+h))},
 \qquad
 |V_{\rm triple}|\le \frac{ab+ac(1+h)^2+bc h^2}{N}g^2 .
\] For an exact check write \(t=1+s\), \(h=v/(1+v)\),
\(u=1+v,\ l=1+2v\). Define \[
 B=ab u^2+ac l^2+bc v^2,\quad A=d_i(d_j l^2+d_k u^2),
 \quad D=a(bu+cl)l^2.
\] The desired strict bound follows from positivity of
\(P_*^3 u^4 D^2-B^3 A^2\). Expansion in \(s,v\) has positive constant
and nonnegative coefficients, with degree ten in v, so covers also
\(h=1\) by the top coefficient at \(s>0\). In lexicographic permutation
order of the three indices the minima among nonzero coefficients are as
follows, reproducible by check5.py. \textsubscript{}\textasciitilde{}
2625 2625 124 124 1936 1936 124 124 124 124 468 468 26 26 26 26 76 76
\textsubscript{}\textasciitilde{}

\subsection*{14. Excluding poles of individual products}

Use Section 4, first assuming some \(Z_iW_i\ne0\). A proportional
two-by-three grid is impossible because five masses are 1 and one
differs. The entire large H argument of Section 6 through balance in U
uses just the qualitative triple properties and positivity. The same
holds for the exclusions by affine independence and by the number of
unmatched vertices there. Here are the quantitative replacements.

\begin{itemize}
\tightlist
\item
  For two parallel triples sharing two values, take the all-light
  triple. Its unmatched vertex bounds all its limiting internal z forces
  divided by D by \(6|Z|\), by the cyclic ratio bound. The two matching
  inverse cubes have modulus at most \(7/m_j\) with j the opposite
  endpoint. Thus the potential is at most \(7^{1/3}(1+t^{2/3})<J\).
\item
  For transverse triples use the notation \(C,E,F,X,Y,i,j\) of Section 6
  and put \(\delta_x=X/C-1,\delta_y=Y/E-1\). Summing \(m(Z-C)(W-E)\)
  gives \(\delta_x\delta_y=M/m_F\) by (8). Here C and E are nonzero,
  because \(m_iC\) is the limit of a nonzero internal force by the
  noncancellation in Section 2. The cyclic ratio associated to the first
  triple is \(v=(m_j+m_F(1+\delta_x))/m_i\), and similarly for the
  second. The F link in the z direction contributes in limiting modulus
  \(m_F m_j^{2/3}|1+1/\delta_x|^{1/3}\) by F's row. If the intersection
  is heavy, \(v=2+\delta_x\) and the argument exclusion applies since
  the ratio uses the gaps opposite the two light vertices. Thus
  \(|\delta_x|,|\delta_y|
  \ge1\) and the two contributions give at most \(2\cdot2^{1/3}\). If F
  is heavy, both triples are light, so \(|v|\le6\) and
  \(|v-1-t|\ge(1+t)/2\). Thus
  \(|1+1/\delta_x|=|(v-1)/(v-1-t)|\le14/(1+t)\), and similarly in y. The
  total is at most \(2\cdot14^{1/3}t^{2/3}<J\). Otherwise one triple is
  light, giving \(1\le|\delta|\le8\) on that side. On the other
  \(|1/\delta|\le8/M\). The two contributions are at most
  \(2(1+8/6)^{1/3}t^{2/3}<J\).
\end{itemize}

For Section 7 the proofs through the indicated link or triangle formulas
use no size restrictions on the masses. To detail the bounds, an
isolated link supplied by F has inverse cube in modulus
\((M-m_F)/(M m_j)\) by F's row with j the endpoint in the large class.
Thus its potential is at most \(5^{1/3}t^{2/3}\). In the two-outsider
case \(W_B\ne W_C\), each link from an outsider to U has limiting
inverse cube in modulus \(L/(M m_j)\) with \(L\) the mass of U and j the
endpoint in U. The mutual binary and those links give at most
\((2+4^{1/3})t^{2/3}\) since \(L=4\) if an outsider is heavy. For
\(W_B=W_C\) the sole BE link, if alone, has inverse cube of modulus
\(L/((L+m_B)m_E)\) by \(Z_C=0\), giving the same sufficient bound. For
the three links with independent vectors, the two attachments have
\(e/r^3=L/M\) and \(1/r_{BC}^3=1/M\), giving again at most
\((2+4^{1/3})t^{2/3}\). For dependent vectors use the first two lines of
the projection table in Section 13, according as the heavy label lies
outside or inside U.

For Section 8 a simple rectangle must use four light labels. At most one
match to the extra axis pair is possible. With no match or two extra
origin labels there are four light binaries and one heavy-light binary.
With one match there are three light binaries, one heavy-light binary
and a triple with light endpoints. Both totals are bounded by \[
 3/2^{1/3}+t/(t+1)^{1/3}+(2+8t)^{2/3}/2<J.
\] Indeed multiply by \(M^{1/3}\) and apply AM-GM to bound the three
terms by \(M/2+2,\ t+4/3,\ (4+16t+M)/6\) respectively.

A repeated corner in the rank-one matrix gives just these possibilities
by multiplying the opposite cell masses. A double with one origin label
requires \(t=2\) at an adjacent corner, a triple requires \(t=3\)
adjacent, and opposite doubles require \(t=4\) at a singleton. Adjacent
doubles would require \(t=1\). We treat these three exceptions next.

\subsubsection{Repeated corners for the three exceptional ratios}

Each repeated cell consists of two or three light labels. Its two
neighbors on the sides are singletons. Use the orientation of Section 9,
calling a neighbor vertical if it has the same Z. The origin label, if
present, has both coordinates \(O(R^{-2})\) by its equations.

Consider one repeated cell. Let N be the maximum of 1 and the inverse
moduli of its links to the vertical singleton, and K the corresponding
horizontal maximum. We claim all internal w forces are \(O(RN^3)\), and
all internal z forces \(O(RK^3)\). Indeed these bounds hold externally
by (9) and \(H=o(R^2)\). If an internal w force exceeds the stated
order, all three internal w forces in a triple have to cancel at leading
order, the double case being impossible. As in Section 6 their w gaps
are of a single order l, their z gaps of a single order j, both
\(o(R)\). At all three vertices the internal z net forces have common
order \(j^{-1/2}l^{-3/2}\) and leading coefficients in pairwise nonreal
ratios.

If K diverges, at least two horizontal distances have inverse modulus
comparable to K by the horizontal singleton's z row (vertical z forces
there are \(o(R)\)). Then \(l=O(1/(RK^2))\), making those internal z net
forces strictly larger in order than \(RK^3\), impossible. With K
bounded the same reasoning excludes two bounded horizontal distances. At
least two vertices thus have external z forces \(o(R)\) and internal z
net forces asymptotic to the same nonzero leading position. This
contradicts the nonreal ratios, proving the claim also with the columns
interchanged.

If N diverges there must similarly be two vertical distances of inverse
modulus comparable to N, giving internal z gap \(O(1/(RN^2))\) and w
force larger than order \(RN^3\), impossible. Likewise K is bounded. Now
every internal coordinate gap is much larger than \(1/R\) by (9). Thus
there is exactly one bounded link on each side, by the singleton
equations, also on sides between singletons. Its limiting inverse cube
has modulus at most 1 because the two leading positions in the large
column of the link are in negative real ratio and the opposite endpoint
mass is at least 1.

All internal distances are bounded below in modulus by a positive
constant times \(R^{-1/2}\) by the two force bounds. In fact the
coordinate spans in each repeated cell are both \(O(R^{-1/2})\). To see
this, the internal net w forces divided by D tend to W at each label
except the vertically linked one, where they tend to minus the sum of
the others. No proper nonempty subset sums to zero. If the z span were
larger in order than \(R^{-1/2}\), partition at that span by equality of
leading translated z values. Across classes the w forces are \(o(R)\).
Indeed such a force has modulus \(1/(|z_{ij}||r_{ij}|)\), where
\(|r_{ij}|\gtrsim R^{-1/2}\) and \(|z_{ij}|\gg R^{-1/2}\). This
contradicts those subset sums. Interchange columns for the other span.
In particular each separate internal potential may have a pole of order
\(R^{1/2}\), which is why only their sum is estimated next.

Here we must bound the \textbf{sum} G of potentials internal to all
repeated cells. It is bounded by constancy of V. The following
derivative argument shows \(G\to0\) even if separate terms have poles.
Choose actual representative coordinates \(Z_*,W_*\) of order R in a
fixed column and row, respectively. All coordinates in the rectangle
have the form
\[ z_i=c_i Z_*+O(R^{-1/2}),\qquad w_i=d_i W_*+O(R^{-1/2}) \] with fixed
nonzero coefficients constant per column and row. Indeed the links give
within-column z and within-row w agreement to this precision, and
centering fixes the ratios between columns or rows to this precision in
the coordinates.

Within each repeated cell translate z by the vertically linked member's
z, and w by the horizontally linked member's w. Call the resulting
entries \(u_i,v_i\). Put \(A=\sum d_i u_i,\ B=\sum c_i v_i\) over these
cells. Using the internal w equations and then the internal z equations,
\[ G=W_* A+o(1)=Z_* B+o(1). \] For instance the vertical linked w force
multiplies zero, and on an unlinked vertical edge of distance r one has
\(|u_i|=O((1+|r|^2)/R)\), so the product with that w force is \(o(1)\).
Horizontal w forces are \(O(1/R)\) and the errors in the positions give
\(O(1/R)\) after multiplication. With dots denoting the uniformizer
times differentiation, the same estimates hold for \(\dot u_i,\dot v_i\)
in place of \(u_i,v_i\). Each estimate used is a statement about Laurent
orders, and the uniformizer times differentiation does not decrease an
order. Differentiating the internal potentials exactly therefore gives
\[ \dot G=-\tfrac12(W_*\dot A+Z_*\dot B)+o(1). \] If G has nonzero limit
and the common pole order is d then A and B have order d, so the right
side tends to \(-d\lim G\) while the left tends to zero. This proves the
assertion. Only four links remain, contributing at most \(2t+2<J\) for
\(t=2,3,4\). This finishes the nonzero leading product case.

\subsubsection{The leading axes}

The proof in Section 10 uses positivity, the qualitative triangle
conclusions and two potential comparisons. For a rectangle and a binary
there are at most two heavy-light links, so even \(2t^{2/3}+3/2^{1/3}\)
suffices. In the four-label collapse the only remaining potential is
that of the two B labels and the zero label O. For light endpoints use
Section 13. For heavy and light endpoints and light O write u for the
endpoint distance and v for the heavy-to-O distance in the limit. Then
Section 2 gives \[
 V=t u^2/(t+1),\qquad u^3=t+1+(u/v)^3,\qquad
 |u/v|^2\le (t+1)^2/t .
\] If v is infinite the binary bound suffices. For \(1<t\le10\) we have
\[ V/t^{2/3}\le
 (1+(t+1)^2/t^{3/2})^{2/3}\le(1+\sqrt{10}+2+1)^{2/3}<5. \] For \(t>10\)
we use a global consequence of the pole analysis.

Indeed this last collapse is now the \textbf{only} possible type at any
pole of any individual product. At each such pole the heavy label H is a
B endpoint (allowing column exchange). If it were the middle of the
collapsing triple, or not in it, the potential would be at most
\((2+8t)^{2/3}/2\) or \(10^{2/3}/2\) by the bound for light endpoints,
too small. By its z equation, multiplying by its w coordinate gives \[
 h=\lim z_Hw_H=\frac1{(1+t)u}+\frac1v .
\] The three A contributions vanish since both gaps have order R. The
two displayed coefficients follow from the leading w ratios \(1,-t,0\)
and \(z_{ij}=r_{ij}^2/w_{ij}\) for the gaps. Every other type of pole,
at every place of the curve, has been excluded for all t, and v infinite
was excluded by the binary bound. Thus the heavy product is finite at
every place, hence is constant. At the physical point Cauchy-Schwarz and
centering imply \(V\ge t(1+t/5)h\). But for finite v the reverse
triangle inequality in the attachment formula of Section 2 gives
\(|u/v|^2\ge(t+1)(1-1/t)>t-1\), so \((t+1)|u/v|>1\), \(h\ne0\) and \[
 \frac{V}{t h}\le
 \frac{1+(t+1)^2/t^{3/2}}{\sqrt{t-1}-1/(t+1)}< 3 .
\] For example divide both parts of the fraction by \(\sqrt t\),
bounding the numerator by \(.32+1.21\) and denominator below by \(.91\).
This contradiction excludes the last pole. Hence all products are
constant.

\subsection*{15. Fixed squared radii for the five-equal family}

Use Section 3 up to (7). With a center label of mass e, extreme binaries
again have equal masses, necessarily light, with radius cubed
\(e\pm1/4\). The final three-label argument of that section applies
without change unless all five radii are identical or the partition is
\(2+1+2\). If \(e=t\) these remaining cases give
\(I\le5(t+1/4)^{2/3}<J\) by cubing. For \(e=1\) centering gives
\(t\le4\) for equal radii and \(t\le4(5/4)^{1/3}<4.4\) otherwise since
the heavy singleton has radius one. Thus \(I\le(t+4)(5/4)^{2/3}<J\)
using \((t+4)/(t+2)\le5/3\) and \(M<9.4\).

With no center, three binaries give too little potential. For two
triples the one containing t has inertia at most \(3(t+2)^{2/3}\) by the
third projection inequality or directly by the three equal inverse cubes
for independent columns. For the light triple the collinear case is
impossible. The two short signed distances must be positive by the
extreme force equations since the long edge is weaker. For positive gaps
\(u,v\) the middle equation says \((u-v)/3=u^{-2}-v^{-2}\), giving
\(u=v\) and zero middle coordinate. This is impossible, since a
noncentral label has a positive constant radius. The independent case
gives at most \(3^{2/3}\). This suffices since \[
 J-3(t+2)^{2/3}=(t+2)^{2/3}\big(5((t+2)/(t+5))^{1/3}-3\big)
 > 3^{2/3}
\] by monotonicity and substitution of \(t=6/5\).

At every pole of any angular ratio \(z_i/z_j\) we thus have a binary and
a quadruple. We use the orders at \textbf{all} such poles.

\subsubsection{A graph of binaries}

Join labels i,j if they form a binary somewhere. Weight their edge by
\(D_{ij}\), the sum at these places of the absolute order difference
between the two groups in z. Missing edges have weight zero. At a place
counted by \(D_{ij}\) with order difference d, the function
\[ z_i/z_j + m_j/m_i \] vanishes to order at least \(3d/2\). Indeed
orient by column exchange and reciprocal rescaling so the binary z's are
units and the quadruple z's have order d.~The external z forces on the
binary have order at least \(3d/2\), so sum its two rows with mass
weights. With the exchange the conclusion converts back by (5) and
\(w_i=s_i^2/z_i\).

If this function is not identically zero, counting poles and zeros gives
\[  3D_{ij}\le\sum_{k\ne i,j}(D_{ik}+D_{jk}).                    \tag{24} \]
Indeed the sum on the right counts the absolute orders of \(z_i/z_j\),
twice its total pole order. If identically zero, no other edge touches
either endpoint. In particular an isolated edge gives this identity.

Every light-light edge has both radii \(\sigma=2^{-2/3}\). Every
heavy-light edge has light radius \(s=t/(t+1)^{2/3}>\sigma\) and heavy
radius \(s/t\). Thus the two kinds cannot touch.

\subsubsection{\texorpdfstring{Four light radii cannot equal
\(\sigma\)}{Four light radii cannot equal \textbackslash sigma}}

Suppose four do, let U be the modulus of their vector sum at the
physical point, and write R,H for the fifth light and heavy radii.
Internal potential of the four is at least
\(6^{3/2}/\sqrt{16\sigma^2-U^2}\) by Jensen. Project onto the disk of
radius \(\sigma\) as in Section 3. The four internal terms require \[
 R+tH\ \ge\ C+kU^2,\qquad
 C=6^{3/2}/(4\sigma^2)-4\sigma>6.73,\quad
 k=6^{3/2}/(128\sigma^4)>.72
\] by the tangent at \(U^2=0\). If \(R\le\sigma\) this contradicts
\(tH\le5\sigma\) by centering. If \(H\le\sigma\), retain also the four
heavy interactions inside the disk and use the actual heavy inertia.
This gives \(R\ge C+t(2/\sigma^2-\sigma)>6+4t\), impossible by
\(R\le(t+4)/(R-\sigma)^2\) from the extreme light equation. Otherwise
\(|R-tH|\le U\) yields \(R\ge(C-1/(4k))/2>3.1\). Then
\(t\le(R+4\sigma)/\sigma\) and the heavy projection on the direction of
the last light is negative by centering. The light equation gives
\[ R\le4/(R-\sigma)^2+(R+4\sigma)/(\sigma R^2)<1.6, \] a contradiction.

\subsubsection{Which graphs remain?}

At most three light vertices can occur in light-light edges. In any
component with more than one edge take its largest weight. By (24) at
least three other edges must touch it. Thus the only possible such
component is a star with heavy center and at least four light leaves.
There is then no room for any other edge.

If all edges are isolated there must be at least two, since with only
one all four complementary z ratios are constant, giving the final
quadruple contradiction in Section 3. The preceding physical estimate
permits just one light-light edge, so there are precisely two edges, one
of each kind. Each pair is separately centered by the identity following
(24) and (5). The two remaining lights are also separately centered,
giving two antipodal light pairs and one unequal pair.

To see the impossibility, take the light pair \(p,-p\) of the
light-light edge, with the heavy pair at \(h,-th\) in vector notation.
Add the equations at \(p,-p\). Contributions from the other antipodal
lights cancel exactly since opposite distances agree at the physical
point and therefore on the curve. The vectors p and h in the two columns
are independent over the function field since \(z_p/z_h\) varies and the
radii are fixed. The coefficient of h thus gives
\[ r_{p,h}^{-3}+r_{-p,h}^{-3}
     =r_{p,-th}^{-3}+r_{-p,-th}^{-3}. \] At a separation of these pairs,
the two squared distances on the left have opposite leading values on a
common scale, and those on the right are \(-t\) times the respective
values. The two inverse cubes in either sum have perpendicular leading
phases, so the limiting ratio of moduli of the sums is \(t^{3/2}\ne1\),
impossible.

\subsubsection{The star}

The fifth light must have radius \(L>s\). Otherwise
\(I\le(5+1/t)s^2<J\), as follows on cubing from \[
 125(t+2)^3(t+1)^4-(t+5)(5t^2+t)^3
 =550t^6+4860t^5+11924t^4+16120t^3+12750t^2+5500t+1000.
\] Take any binary pole, scaled with the quadruple z's units and binary
z's of order d positive. The quadruple consists of three lights of
radius s and the light of radius L, indexed 4. Normalize \(z_4=1\) and
denote the four limiting z's by \(Z_i\).

There are signs of \(y_i=1/\sqrt{Z_i}\) with \[
 y_4=1,\quad \sum y_i=0,\quad \sum y_i^{-2}=0,\quad
 \sum y_i^2=1-T,\qquad T=L^2/s^2>1.
\] The last two follow from centering of the limiting group. For the
first sum, the binary ratio differs from its centered value by order at
least \(3d/2\), so its inverse cube differs from \(1/(t+1)\) by that
order using the constant radii. Consequently in either binary z row the
internal residual has order at least \(5d/2\). The four external terms
of order \(3d/2\) have leading coefficients a common nonzero factor
times signed \(1/\sqrt{Z_i}\), proving the assertion.

Set \(a=(T-1)/2>0\). The monic polynomial with the four roots \(y_i\) is
\[
 u^4+a u^2+b u-1-a-b=(u-1)p(u),\quad
 p=u^3+u^2+(1+a)u+1+a+b .
\] The reciprocal square sum says \(g=b^2+2ab+2a+2a^2=0\), so b is
nonreal. No other root is real, and no roots are opposites. The roots
are distinct since \[
 {\rm Res}_b(g,{\rm disc}_u p)
 =4(a+1)^2(4a^4-40a^3+97a^2+176a+64)>0.
\] For the sign write the quartic as \(a^2((2a-10)^2-3)+176a+64\) and
split at 6. Thus all limiting distances are regular since the z's are
distinct and so are the w's (the three other squares \(y_i^2\) cannot
equal T).

Taking the determinant of the two-column position of 4 with its limiting
force in (7) gives a sum of three signed square roots equal to zero. Up
to a common nonzero factor their squares are \[
 \frac{N(X)}{D(X)}=\frac{X(X^2-T)^2}{(X-T)^3(1-X)^3},
 \qquad X=y_i^2,\quad i=1,2,3.
\] Indeed the determinant numerator before squaring is proportional to
\(T/X-X\), and the squared distance to \((1-1/X)(T-X)\). Thus if \(d_j\)
is the coefficient of \(l^j\) in \(\prod_{i=1}^3(D(y_i^2)+lN(y_i^2))\),
then \(d_1^2-4d_0d_2=0\) by squaring twice.

For clarity the small exact polynomial check in star.py uses the matrix
of multiplication by u modulo p, \[
 U=\begin{pmatrix}0&0&-1-a-b\\1&0&-1-a\\0&1&-1\end{pmatrix}.
\] Compute the product as \(\det(D(U^2)+lN(U^2))\). Reduce the last
identity modulo g as a polynomial in b. The coefficient of b has degree
26 in a, and its gcd with the constant term in \(\mathbb Z[a]\) is
\(16a^2\). Both would have to vanish since a is real and b nonreal. This
is impossible. The star is excluded and the theorem follows.

\section*{Part III. Five equal masses with a smaller sixth mass}

\textbf{Theorem.} Finiteness also holds for masses \(1,1,1,1,1,t\) with
\(0<t<1,\ t\ne1/4\).

Call the mass t special and the others ordinary. We give the
modifications to Parts I and II, keeping \(J\) from Part II, now at
least \(10/5^{1/3}>5.84\).

\subsection*{16. Estimates and the regular cases}

A collinear cancellation in (3) can now occur. The two p's on the same
ray must correspond to the two smaller edge weights, both t, by the real
cube argument of Section 13. Thus the special label lies between the
ordinary ones. At fractional position x on their segment it requires \[
 t^{2/3}(x^{-1/3}+(1-x)^{-1/3})=1.                              \tag{25}
\] In particular this needs \(t\le1/4\) by convexity. There are at most
two solutions, interchanged by reflection. For \(t\ne1/4\) they are
asymmetric. The d gaps cannot be proportional to the p gaps, since the
two smaller edge weights agree and the corresponding gaps have different
lengths. Consequently the opposite internal net forces still do not
cancel, and after mass weighting are proportional to the cyclic p's as
in Section 2. In this case these are proportional to
\[             (1-x,x,-1)                                      \tag{26} \]
in endpoint, endpoint, special order. In particular the three entries
divided by their respective masses are distinct. This also holds in the
noncollinear case.

Section 2's triple with one zero entry cannot collapse, because if
collinear cancellation occurred the zero entry would have to be special
with two ordinary endpoints and \(x=1/2\). With ordinary endpoints its
contribution is bounded by \(10^{2/3}/2\), with one special endpoint by
\((t^{3/2}/\sqrt{1+t}+(1+t)^{3/2})^{2/3}<2.5\) by (4)'s derivation.
Every binary contributes at most \(2^{-1/3}\).

The first two lines of Section 13's projection table hold as written.
Add the line \(w=(1,1,t+3),d=(1,1,1),P_*=5(t+2)\). For its last original
line replace \(3(t+2)\) by \(2(t+2)\). Use the same polynomial in
\(v,t\) for the first three checks. For the last use \(t=1/(1+s)\) and
clear the positive denominator. All nonzero coefficients are positive
with terms of v degrees zero and ten. The minima as before are given by
check5.py. \textsubscript{}\textasciitilde{} 2625 2625 124 124 1936 1936
124 124 124 124 468 468 125 125 125 125 500 500 63 63 63 63 256 256
\textsubscript{}\textasciitilde{}

The fixed-radii proof of Section 15 now applies throughout, reading
heavy as special and light as ordinary, with these changes. For \(e=1\)
use \((t+4)/(t+2)\le2\), \(M\le6\). For two triples,
\(J-2(t+2)^{2/3}>3^{2/3}\) by the same monotonicity starting at zero
(the independent triple also satisfies the smaller bound since
\((1+2t)/(t+2)^{1/3}\le2(t+2)^{2/3}\)). The star now has \(s<\sigma\),
so the edge types are still disjoint. All disk estimates hold for
positive t, the comparison of inverse-cube sums uses only \(t\ne1\), and
the star polynomial is positive for any positive t.

Consider the leading cases from Section 4 with some nonzero leading
product. The proportional grid is again impossible. For \(H=o(R^2)\) the
simple rectangle contributes at most four binaries and a triple with
ordinary endpoints, hence less than \(4/2^{1/3}+10^{2/3}/2<5.84\). The
only repeated corners possible are a double or triple opposite a special
singleton of mass \(1/2\) or \(1/3\) respectively. Section 14's repeated
corner proof applies since all repeated labels are ordinary. For a link
to a repeated cell its opposite endpoint in that cell has mass 1 when
using the singleton equation. On links between singletons use the
equation at the special label if present. Thus inverse cubes are still
bounded by 1 and the total by 4.

For \(H\gtrsim R^2\) all arguments in Section 6 up to balance in U
apply, since the opposite internal forces do not cancel. Section 7
applies with all single-link contributions bounded by 1 using Section
14's formulas and \(m_i\le1\), and with the projection bounds above. For
two parallel active triples at least one is ordinary, so they must share
at least two values by the nonreal ratios on that side. They cannot
share all three by affine independence of the ordinary triple. The
argument in Section 14 gives at most \(2\cdot7^{1/3}\). For a single
active triangle that is noncollinear the original affine independence
proof applies.

\subsection*{17. Transverse active triangles}

Both triples must intersect. Otherwise one must be noncollinear since
both cannot contain the special label, and two W-class sums for that
triple would be real multiples of one number as in Section 6.
Necessarily \(H\asymp R^2\) by the nonzero class sums on the force side.
F must match one of the nonintersection W's. Otherwise two weighted z
sums divided by the respective vertex masses would be equal, impossible
by Section 16. Likewise in Z. If one triangle is collinear and the other
noncollinear, orient the noncollinear side first. Then \(X/C\) must be
nonreal. Yet all Z values are the three collinear values of the other
triangle, so by centering lie on a line through zero, impossible.

The estimates of Section 14 suffice when F is special or when the
special label lies among the four nonintersection vertices. In the
latter estimate replace \(8/6\) by \(8/5\), giving a total at most
\(2(1+8/5)^{1/3}\). When F is special the bound is
\(2\cdot14^{1/3}t^{2/3}\).

When the intersection is special we show
\(|\delta_x|,|\delta_y|\ge1/20\). For example otherwise \(v=2+\delta_x\)
satisfies \(|v-2|<1/20\). The two cube roots in the triangle proof,
adding to 1, are cube roots of \(t^2(1+1/v)\) and \(t^2(1+v)\). Each has
argument within .02 of zero or \(\pm2\pi/3\), and the moduli have ratio
between \(.7\) and \(1.4\). Both must be on the branches near the
positive ray by imaginary parts and positive real sum. On this disk
\[ f(v)=(1+1/v)^{1/3}+(1+v)^{1/3} \] has derivative
\((1-v^{-4/3})/(3(1+v)^{2/3})\) of positive real part since
\(|v^{-4/3}|<.42\) and \(|\arg(1+v)|<.02\). Hence \(f(v)\) real implies
v real by integration vertically. This forces collinearity on both
sides, so \(2+\delta_y\) must be v or \(1/v\) by (25), contradicting
\(\delta_x\delta_y=M\). Thus the two links contribute at most
\(2\cdot21^{1/3}<5.84\).

\subsection*{18. A single collinear active triangle}

This section is needed only for \(t<1/4\). Orient the triangle U at
fixed \(Z=C\), with three distinct W values. Now \(H\asymp R^2\) by the
nonzero contributions at scale \(H/R\) to the W-class z sums. Every Z
class has W mass moment zero, since there is no other active group. The
sums \[                    A_d=\sum_{W_i=d}m_i Z_i \] vanish outside the
three values of U, and on U are proportional to (26). Call the Z class
containing U the main class, and its size k. Each extra label is
ordinary. We have \(C\ne0\). Indeed if \(C=0\) then three outsiders are
needed, one at each of the three values. A singleton Z class would have
W zero. The triple U centered by itself cannot contain W zero since the
special midpoint would be required. Thus the outsiders would have one
common Z, impossible by centering.

For \(k=3\) no W in U is zero and no two are opposite. Indeed opposite
endpoints would center the special one and force a midpoint. If an
endpoint were opposite the special one, the other endpoint would be
\(1-t\) times the special one, contrary to its being interior. At least
two different W's must be matched by outsiders since the three entries
of (26) divided by the masses are distinct. Thus the outsiders have one
common Z, since with a pair and singleton only zero and an opposite pair
would be available. Their W's are all in U since their common Z is
nonzero. They cannot have all three distinct since the two centerings
would imply that the special W was zero. Thus they have a double and a
single.

The double has one vertical neighbor and one horizontal neighbor, both
single in their cells. Exactly one bounded link in each direction exists
there. Here are details to account for the active triangle at the
horizontal neighbor. If the horizontal inverse maximum K diverges, both
horizontal links to that neighbor attain its order by the neighbor's z
equation since internal U z forces are \(O(R)\) by (9). The duplicate w
gap then gives internal z force much larger than \(RK^3\), impossible
since all vertical z forces are \(O(R)\). Likewise the vertical inverse
maximum is bounded. The same reasoning prevents two bounded distances in
either direction. The vertical link is required at the singleton by its
w row, where the links to U are not of maximal order, since every link
of maximal order lies in an active group and U is the only one, and the
horizontal link is required by summing the duplicate z rows (vertical
forces now negligible in z). The duplicate potential is bounded by V
since U has vanishing potential by the translated w proof and all other
inverse distances are bounded. Its internal forces are therefore
\(o(R)\), impossible at the vertically unlinked member with nonzero W.

For \(k=4,5\) all extra members of the main class duplicate W values of
U. Indeed for \(k=5\) the outsider has W zero, \(Z=-(4+t)C\), so its W
must occur in U and no other W can be introduced. For \(k=4\) the
outsiders either both have W zero with Z sum \(-(3+t)C\), or they have
opposite nonzero W and common Z equal to \(-(3+t)C/2\). Either way a new
W cannot have \(A_d=0\). All outsider W's must occur in U as well.

\subsubsection{Four in the main class}

Let B duplicate E of U. If both outsiders have W zero, the zero of U is
necessarily the interior special value. Then B duplicates an endpoint,
since otherwise the two ordinary entries in (26) would be equal. If the
outsiders have opposite nonzero W, their matches subtract \((3+t)/2\) in
\(A_d/C\) at each of two values. If B duplicates the special value,
matching that value gives opposite signs on the endpoints, and leaving
it unmatched forces the endpoints opposite with special value zero. Both
are impossible. Thus B duplicates an endpoint, necessarily with nonzero
W by centering. The duplicated endpoint has positive \(A_d/C\) and
therefore so does the other, which must be unmatched. Hence the special
and the duplicate are matched.

Put \(s=|z_B-z_E|\gg\delta\). The BE w force dominates all other w
forces from U at B, and exterior w forces at B are \(O(R)\) by (9). Thus
\(s\gg1/R\) and all distances from B to the other two in U diverge. U's
translated w proof gives vanishing potential, with w forces from B at
most \(O(R)\).

In the nonzero opposite case the mutual outsider inverse is bounded by
their w rows since horizontal w forces are \(O(R)\). No horizontal
inverse can diverge. Indeed at an outsider two such edges of the same
order would be needed, to E and B, making their w gap so small that the
BE z force dominates even the exterior z force at B, as in Section 7.
Thus V bounds the BE inverse, impossible in the B w row. In the zero
case there are no exterior links at B. The only other contribution to V
is a triangle on the two outsiders and the special member of U. Its
potential must cancel the BE pole, of order \(\sqrt R\) in modulus since
both BE forces have order R at B. If no distance in this triangle
vanishes, its potential is bounded and cannot cancel the pole. For
distinct outsider Z's, if any distance vanishes all three do comparably
by the z equations at the outsiders, giving vanishing potential by
multiplying those rows by mass times w gaps to the special member. For
equal Z's all forces of the triangle are \(O(R)\) by the \(X=Y\)
argument of Section 7. Thus distances to the special member are bounded
away from zero. If the mutual distance vanishes, both its forces are
\(O(R)\), hence the mutual inverse modulus is \(O(\sqrt R)\). To cancel
BE, this modulus must be comparable to \(\sqrt R\), so both mutual
forces have order R by their product. This is impossible in w since both
outsiders have W zero and the w forces from the special member are
\(O(1/R)\). \#\#\#\# Five in the main class

The outsider F has W zero, so the special member is at zero. Unequal
ordinary entries in (26) leave two possibilities. Both extras duplicate
one endpoint, or one duplicates an endpoint and the other the special
member.

In the former case consider the cell of three ordinary labels, one in U
and two extras. At each extra the internal z net force is asymptotic to
\(DC\), since the z gap to the member of U is much larger than
\(\delta\) and all different-W z forces are \(o(R)\). All internal w
forces are \(O(R)\). Otherwise at their largest order they must cancel
at both extras (and therefore throughout). Indeed the w force to the U
member of their own cell dominates the w forces from other members of U
by (9). But leading w cancellation gives internal z net forces in
nonreal ratios, impossible. Thus both extras have z gaps much larger
than \(1/R\) from U. Their w net forces are asymptotic to D times the
nonzero W of their cell. All internal z forces are also \(O(R)\), since
otherwise cancellation would give the same nonreal-ratio contradiction
in w. Both spans are \(O(R^{-1/2})\) by the subset argument of Section
14, and the internal potential tends to zero by its derivative argument,
translating both columns by the U member. To check its errors directly,
the different-W forces in w multiplied by the translated z of size s are
\(O((Rs)^{-1/2})=o(1)\) at each extra, and their z forces are
\(O(1/R)\). Use the actual z,w of the U member for \(Z_*,W_*\). The
internal potential is bounded since U itself has vanishing potential by
the translated w proof and the only remaining bounded link is from F to
the special member with inverse cube of modulus at most \(1/t\) by F's
row. That link contributes at most \(t^{2/3}\), impossible.

For the second possibility index the two extras by 1,2, the second at W
zero. Write \(s_i\) for their absolute z gaps to their own U members,
\(r_i\) for these two signed distances and \(a_1=1,a_2=t\) for the
masses of those U members. Again \(s_i\gg\delta\). All z forces to
different W are \(o(R)\) at the extras, since the only active group is
U. At F neither link to W zero can have vanishing distance by the
domination argument of Section 7 at extra 2. Nor can both distances stay
bounded, since then the duplicate w gap would be \(O(1/R)\) giving z
force of order larger than R. Thus one link is bounded. The z equations
imply \[
 a_i (z_{\rm extra\,i}-z_{\rm own\,i})/r_i^3
       \sim D C b_i,\quad b_1=1,\quad b_2=1\ \text{or}\ -(3+t),
\] where the second choice occurs when F links to extra 2, by
\(Z_F=-(4+t)C\). Thus \[
 |r_i|^{-1}\asymp K_i=(R/s_i)^{1/3}\to\infty,\qquad
 |\text{own w force}|\asymp K_i/s_i .
\] All links to the other U members have inverse modulus
\(O((Rs_i)^{-1/2})=o(K_i)\) by \(s_i\gg R^{-5}\), with w force
\(o(K_i/s_i)\) by (9). For \(K=\max K_i\) the U potential itself is
\(o(K)\) by translated w multiplication, since
\(\delta(R+\sum K_i/s_i)=o(K)\).

Let N be the inverse modulus between the extras. Their w rows imply \[
 RN^3=O(R+\max_i K_i/s_i),\qquad N^3=O(1+K^4/R^2),
\] so \(N=o(K)\) since \(K=o(R^2)\). Consequently V requires
\(r_2/r_1\to-t\), and \(s_1\asymp s_2\). The extras must have z
difference \(o(s_1)\). Otherwise their mutual w force is \(o(K_i/s_i)\)
by (9). The first w row would then require \(K_1/s_1\asymp R\) and the
second could not hold at W zero. The two oriented own z gaps therefore
have ratio tending to 1. Their z equations give \(b_2=-1/t^2\),
impossible for \(t<1/4\). This finishes the single collinear triangle
case.

\subsection*{19. The leading axes for the smaller mass}

In Section 10 the comparison for a rectangle and binary is immediate
from five binary bounds. In a four-label collapse use the triple
comparison of Section 16. With two labels in O, a maximal triangle of
the type in Section 10 cannot cancel since its zero projected label
would have to be special with equal endpoints, giving a midpoint. The
intermediate-position argument is unchanged.

At the secondary scale S with no included O, an active triangle would
still have two unmatched opposite-class sums divided by their masses
equal, contrary to Section 16. With one included O a collinear active
triangle is the only new possibility. If all X are distinct, at least
two A members of the triangle have the same leading Y and their w
equations again contradict the distinct ratios after division by masses.
If X is duplicated, the triangle necessarily includes O and has one
positive and one negative multiple of a common nonzero X besides zero by
centering on A. Hence O is special. Write B for the remaining A member
and E for the triangle member of equal X. The unique nonzero X vertex of
multiplicity one gives \(H'\asymp S^2\) by its w equation and
noncancellation. If \(Y_B\ne Y_E\), the BE z force is \(o(S)\) by (9)
since a maximal edge there would give an active group at fixed X. All
other z forces at B are also \(o(S)\), impossible.

Thus B duplicates E, with w gap much larger than \(1/(S(H')^2)\) since a
duplicate in an active group is impossible. Its z force from E dominates
the two others and is of order S. The w forces from those other two are
\(o(S)\) by their w gaps to B, so the BE w force is \(O(S)\) and the BE
w gap much larger than \(1/S\). Hence the two other distances from B to
the triangle diverge. The triangle potential tends to zero by translated
z-row multiplication as in Section 10, translating to O. But BE distance
tends to zero since its z gap is \(o(S)\) with z force of order S. This
contradicts V since the original two B-side endpoints (in the notation
of Section 10) with O give bounded potential as in Section 16. This
completes Part III.

\section*{Part IV. The midpoint mass}

\textbf{Theorem.} The conclusion of Part III holds for \(t=1/4\) as
well. Thus for six bodies the whole family with at least five equal
masses is covered.

The special feature of this mass is that a signed triple can cancel in
both columns at once. We first quantify the cancellation. The estimates,
fixed-radii proof, and projection bounds of Section 16 still apply
except for the collinear case of (3) and its uses. Indeed in the
fixed-radii proof no singular triangle can occur, by the centering
argument following (7).

\subsection*{20. The midpoint estimate}

If (3) holds with collinear p's, the special label must be exactly in
the middle by (25). The d ratios are then also those of a midpoint by
the real cube argument. Call this a midpoint triangle. Suppose its large
gaps in w have order R and inverse distances order H, so the z gaps have
order \(\delta=1/(RH^2)\). Here large means measured on the scale R. Let
G bound the absolute values of the two ordinary vertices' internal w net
forces, with \(G=o(RH^3)\). The internal z net forces at all vertices
satisfy \[
 \left|\text{internal z net force}\right|
    =O\left(\frac H R \sqrt{\frac G{RH^3}}\right)
    =O\left(\frac{\sqrt G}{R^{3/2}\sqrt H}\right).                \tag{27}
\] In fact take u the ordinary pair distance, v,l the attachments, p the
fraction in w from the first ordinary vertex to the special vertex, and
q the same in z. As in (H5) and (H7), \[
 \begin{gathered}
 (v/u)^2=pq,\quad (l/u)^2=(1-p)(1-q),\quad \epsilon=G/(RH^3),\\
 1+p(u/v)^3/4=O(\epsilon),\quad
 1+(1-p)(u/l)^3/4=O(\epsilon).\end{gathered}
\] Squaring and using the positive branches at the limit gives
\(q=4^{-2/3}p^{-1/3}+O(\epsilon)\) and its complement analogue. The sum
minus 1 has a double zero at \(p=1/2\), giving
\(p-1/2,q-1/2=O(\sqrt\epsilon)\). Replace p by q in the two force bounds
to obtain (27). In particular \(G=O(R+H/R)\) gives \(o(R)\) for
diverging H and R. This estimate only needs the equations at the two
endpoints.

In a triple with one zero coordinate as in Section 2, if any distance
vanishes, the endpoint balance requires all three to vanish comparably,
as before. Its potential now tends to zero by multiplying the endpoint
rows by mass times the opposite gaps to the third vertex, which are
\(o(1/R)\). This uses the external force assumption at the endpoints.
The regular bounds are unchanged. Thus the simple rectangle argument at
\(H=o(R^2)\) in Section 16 still works. In the one-match case, even if
the triangle collapses the other direction's forces from it are
\(O(H/R)=o(R)\), and the other binary balances follow as before.

\subsection*{21. The leading axes at the midpoint mass}

At the secondary scale of Section 10, with no included O, a midpoint
triangle has one remaining label at most, with other leading value in
the fixed projection. Thus in its large coordinate its external forces
are \(O(S+H'/S)\) or smaller, including the already negligible omitted
forces, with \(H'\) the maximal crossing inverse there. Estimate (27)
makes the net in the opposite coordinate \(o(S)\). At least two vertices
have no match in the large coordinate and the fixed opposite leading
value is nonzero by centering, impossible. The active triangle is at the
maximal inverse scale. With an included O, an active midpoint triangle
at fixed Y must include O, since otherwise its three X's center on A and
one is zero. If O were an endpoint, all X's on the triangle apart from O
would lie on one ray. With an extra A label, if its X is distinct, it
must lie on the opposite ray by centering. In that case the two A
vertices of the triangle have the same Y. We spell out the effect of the
fourth label below.

A maximal active triangle with an extra label in the same Y class has w
gaps \(O(1/(S(H')^2))\) internally, and the extra label has w separation
l much larger than this. If its X is distinct from all three X's, its z
equation requires \(l=O(1/S)\) (its X is nonzero). Its w equation then
gives \(Y=0\) since the forces from the three are \(O((Sl)^{-1/2}/S)\),
provided \((Sl)^{-1/2}=o(S^2)\). We give the argument also when this
inverse is larger. For \(l=o(1/S)\) the potential of all four tends to
zero by multiplying the three A z equations by w gaps to O, as in
Section 10. For \(l\asymp1/S\) indeed \(Y=0\), impossible as some A has
nonzero Y. An extra label in another Y class with distinct X has no
match and cannot satisfy its z equation. A duplicated X on A would force
O to be the middle by centering, hence the two other X's opposite with
equal weights, leaving no room in the sum for a third A. More generally,
whenever O is the middle the other two X's are opposite with equal
weights, so a third label in A would have X zero by centering,
impossible since X zero occurs only at O. With no extra label the
triangle has O in the middle and (27) in exchanged columns makes the
common leading Y zero, impossible. In the four-label potential argument
the remaining pair and O are covered by Section 20.

With \textbf{two} O labels F,G we supply additional details. If an
inverse distance at A diverges let H be the largest such modulus,
restricting to edges incident with A. The leading A z positions are
opposite up to positive factors. If both F,G are within w gap
\(O(1/(RH^2))\) of an A vertex, the FG z force dominates all z forces
from A at F,G. We must take care with B forces here, so first use the
larger of the two maxima at A,B, say at A. Then B z forces at F,G are at
most \(O(H/R)\) as in Section 10 and the double match is impossible.
Thus both A vertices and F form a collapsing midpoint triangle by the z
equations at A, with F special. Put \(L=|w_F-w_G|\gg1/(RH^2)\) and
\(K=(RL)^{-1/2}=o(H)\).

If the B maximum also diverges, applying the same grouping in z shows it
must involve both B vertices and F. Indeed if both F,G match a B vertex
on that scale the FG w force at G dominates the B w forces, and also its
A forces since \(|z_{FG}|=o(R)\) and the G to A w gaps have order L. An
active B triangle with G instead of F is impossible by (25). Hence when
the B maximum diverges the z gaps from G to B have order \(|z_{FG}|\).
In particular if K tends to infinity the FG z force at G dominates both
its A forces and its B forces, by (9) and \(L=o(R)\). In the bounded B
maximum case those B forces are only \(O(1/R)\), giving the same
contradiction. The FG z force here is larger in order than \(RK^3\) and
\(z_G=o(R)\). Thus \(K=O(1)\). The A triangle has internal z net forces
\(O(R)\) at its endpoints. By (27) transposed its internal w net forces
are \(O(1/(R\sqrt H))\), so \(w_i=O(1/R)\) on A.

When both triangles collapse the argument excluding unbounded K applies
on the B side as well, since both use F and both exclude G at their
respective maximal scales. With bounded inverse maximum at either side
the small coordinate bound is immediate as before. The
intermediate-position argument is unchanged. Thus there are no radius
poles on the leading axes.

\subsection*{22. Locating the new crossing cases}

Suppose some \(Z_iW_i\ne0\) and \(H\gtrsim R^2\). Follow Section 6. If
there is a duplicate in an active group, its cell has exactly three
labels and all three are in that group by the gap argument there. Their
internal leading w forces cancel. Unless this is a midpoint triangle the
z force contradiction of Section 6 applies. Thus the active group has at
least four labels including this entire cell. We handle it directly
below, without assuming separate leading balance at its vertices.

Otherwise the balance argument applies unchanged. A group of four or
more distinct cells is covered by Section 7 with the bounds of Section
16. If all active triangles are noncollinear, Sections 16 and 17 apply,
since the alternative real ratio at the end of Section 17 would already
contradict noncollinearity. In the remaining case choose an active
midpoint triangle U, orienting it vertically (common Z, distinct W).
Thus its W's are \(b-d,b,b+d\) for \(d\ne0\), with the special label at
b. We do not assume that the other inverse distances are bounded. In
particular (27) will be used even when H is much larger than \(R^2\).

We treat the new cases by the number k in the Z class of the chosen
active group, called the main class. Use C for its common Z. If it
contains a duplicate active cell as above, \(k\ge4\). The cases below
occasionally exchange columns, explicitly indicating the hypotheses
after exchange.

\subsection*{23. Five in the main class}

The outsider F has mass one, \(Z_F=-(4+t)C\), \(W_F=0\). In particular
\(C\ne0\). There are n members with W zero in the class, \(1\le n\le3\),
by F's z equation and centering. Use K for the largest inverse modulus
from F or 1, whichever is larger. We give a preliminary observation also
useful when exchanging columns.

\subsubsection{A singular link from F}

If \(K\asymp H\gtrsim R^2\), at least two links attain this order by F's
z row. They give an active duplicate cell in horizontal orientation.
Thus \(n=3\), its three members form a midpoint triangle with the
special one in the middle in both projections, and all three links are
at that order. In detail, the two close w's force a mutual z force
larger than \(RH^3\), so three internal z forces cancel. Their w gaps
are all of the same order by Section 6 and the opposite net cancellation
follows as in that section. The whole main potential is \(o(K)\), by
multiplying the w equations after removing F by mass times translated
z's of size \(o(R)\), since the internal net forces are \(O(R+K/R)\).

More generally the following contradiction applies whenever K diverges,
the main potential is \(o(K)\), and all three links attain that order
with the midpoint relations just stated. Write \(r_1,r_2,r_0\) for the
two ordinary and one special link and \(x,y\) for the limits of
\(r_0/r_1,r_0/r_2\). The F z row and V imply
\[ x^3+y^3=-1/4,\qquad x+y=-1/4. \] Also \(x^{-2}+y^{-2}=2\) by the w
midpoint relation and the common leading z gaps to F. But the first two
equations give \(xy=-5/16\), incompatible with the third. This excludes
in particular the case \(K\asymp H\) independently of the chosen
vertical group.

\subsubsection{Three at W zero}

Write T for the cell of three, and P,Q for the other two, with opposite
W up to mass factors. First suppose the active group contains a
duplicate. This must be T. If only one of P,Q is in that group, the
remaining one must have z separation \(o(1/R)\) from it, since otherwise
its z forces are \(O(1/R)\) and its z coordinate has order R.
Consequently the main z span is \(o(1/R)\).

Otherwise the chosen vertical midpoint triangle U contains P,Q and the
special member of T. Let s be the smaller z separation of the other two
T members from the special member, \(s\gg\delta\). Put
\(N=(Rs)^{-1/2}=o(H)\). At P,Q the external w forces are
\(O(RN^3+R^{-2})\). Thus the internal U z net forces are
\(O((1+N^{3/2})/(R\sqrt H))=o((1+N)/R)\) by (27). The z rows at P,Q need
\(N\gtrsim R^2\) by (9). Both extra T members have separation of order
s. If only one had that order, it would have to supply the two z forces
by itself to leading order. They have ratio purely imaginary to leading
order, since the two w gaps have opposite leading values and the z gaps
are asymptotically equal. Yet both z coordinates have the same nonzero
leading value. This proves again that the main z span is \(o(1/R)\).

In either case the main potential is \(o(1+K)\) by translated w
multiplication. If two F links have inverse moduli of order K, all three
do and the T gaps satisfy the midpoint relations. For the duplicate
active group the T gaps have already been shown to satisfy the midpoint
relations on common scales. Thus a w gap \(O(1/(RK^2))\) between two of
them forces the third F link to have inverse modulus of order K too. In
the second case a pair in T has w gap \(O(1/(RK^2))\) so the largest
internal z force exceeds order \(RK^3\) and also \(N/R\) since all T z
gaps are \(O(s)\) and w gaps \(o(R)\). At the two extra T members these
are upper bounds on the exterior z forces, up to constants. Thus leading
internal z forces cancel at both, hence at all three, with all z gaps of
order s and all w gaps of one order \(l=O(1/(RK^2))\). Their w forces,
of order \(l^{-1/2}s^{-3/2}\), dominate the forces from P,Q of order
\(R^{-1/2}s^{-3/2}\) and also \(O(R+K/R)\) since \(s=O(R^{-5})\). So the
w forces cancel too, forcing the midpoint by (3) and Section 16.

We have excluded divergent K. If there is only one bounded link its
potential modulus is at most 1 by F's row and the main potential
vanishes, impossible. Suppose two links from F are bounded. The argument
just given for links of order K applies with K bounded: two members of T
have w gap \(O(1/R)\) and z gap \(O(s)\) with \(s=O(R^{-5})\). Their
mutual z force is \(\gtrsim s^{-1/2}R^{3/2}\). It dominates the exterior
terms \(O(R+N/R)\), since \(N/R=R^{-3/2}s^{-1/2}\) is smaller by a
factor of order \(R^3\) and \(s^{-1/2}R^{3/2}\gtrsim R^4\). This bound
on the exterior terms is needed only at the two extra members of T:
cancellation at those two gives it at the third by mass-weighted
antisymmetry. The internal forces of T therefore cancel to leading order
in both columns, all three gaps are comparable in each column, and the
third link is bounded as well. In the duplicate case the midpoint
relations of T are already known. If the w gaps of T are \(o(1/R)\) the
three limiting squares agree. Thus all three distances have finite
nonzero limits, with \(r_1^2+r_2^2=2r_0^2\). This is the sole case
retained for a global argument in Section 26. In it \(z_0w_0\) for the
special label is bounded, since \(w_F=O(1/R)\) by F's own row and the
special link has w gap \(O(1/R)\).

\subsubsection{One or two at W zero}

If there is a duplicate active cell with three members it has nonzero W,
and the other two W's include exactly one zero by centering. Thus F has
a single regular link. If the active group has five members the main
potential vanishes by translation. With four members the fifth B cannot
duplicate a W by centering and the need for a zero. With z separation
\(o(1/R)\) again translate the whole class. Otherwise the z equation at
B requires it to supply F's link. Thus \(W_B=0\) and its potential with
the active group tends to zero by multiplying its w row by the z gap to
a fixed group member, exactly as in Section 7. The group potential also
vanishes.

It remains to consider U with two extra members, with z separations from
U much larger than \(\delta\). If \(n=2\) one of the zero W's must be in
U, since centering the three by themselves puts its special vertex at
zero. Similarly it cannot be the special vertex (then the fifth W would
be zero too). Thus in units of the special W the three U values are
\(0,1,2\) and the extras have values \(0,-(2+t)\). The last label has a
unique W, so needs a z gap \(O(R^{-5})\) by its z row. At the smallest
such gap its w forces are much larger than R, requiring a second one of
comparable order. Therefore its z separation s from U is \(O(R^{-5})\)
and its separation from the other extra is at least of order s. At the
zero extra, of separation j from U, the forces from this last label in z
are \(O(1/\sqrt{R^3 j})\) since the separation is also at least of order
j. If both F links are of inverse order K, its force from its own U
partner in z dominates all other terms by (9). Thus just one F distance
stays bounded and K is bounded. For \(n=1\) this is automatic.

In either case call an extra far if its z separation is at least of
order \(1/R\). With neither far the main potential vanishes. With one
far, call it B. The close group of four has vanishing internal potential
by translated w multiplication. Indeed B has at most one same-W neighbor
there, and we can translate to that neighbor to omit this term. For this
uniqueness, if both extras with equal W duplicated a U value, the need
for a zero and centering would force both extras to be at zero with the
special member, already treated. All other w forces from B are \(O(R)\).
If B duplicates a W its own z equation requires a force of order R to
this duplicate, since the different-W z forces are \(O(1/R)\) and the
sole F link, if at B, supplies \((4+t)DC\) to leading order by F's row.
But that duplicate distance then vanishes and its inverse is the only
pole in the potential, impossible. If there is no duplicate, B must
supply F's link, and again its interactions with the group have
vanishing potential by its w equation and \(W_B=0\).

With both far necessarily \(n=1\) by the preceding \(n=2\) calculation.
All w forces from the extras to U are \(O(R)\). To verify this, only a
duplicated W can cause an exception. The other extra must then supply a
balancing w force of the same larger order and must itself duplicate
another U value, by its own w equation. Indeed both cannot duplicate the
same U value, and in the absence of a duplication at the other extra its
only large w force would be unbalanced. Thus the two extras have
distinct W. If their mutual inverse is L the large w forces have order
\(RL^3\) with \(L\to\infty\). A duplicate gap of z size \(j\gtrsim1/R\)
and w size \(l\) would satisfy \(l j^3\asymp1/(R^2 L^6)\). Its z force
has order \(R^3 L^9 j^4\gtrsim L^9/R\), while the other z terms at that
extra are \(O(R+L/R)\). Thus \(L=O(R^{2/9})\). By (27) the U net z
forces are \(o(R)\). Since both extras duplicate different U values the
only zero is the third U member. Its z equation cannot hold since F
supplies \((4+t)DC/m_i\) there instead of \(DC\) and the extras
contribute \(O(1/R)\). This proves the claimed w bound.

Thus with both far the internal U z forces are \(o(R)\) by (27) in all
cases. Each of its three z equations needs a different matched neighbor
among the extras and F. Again the member linked to F cannot satisfy its
z equation. This finishes the five-member class analysis.

\subsection*{24. Four in the main class}

Denote the two outsiders by J,K (here letters for labels), and use (8).
If their W's agree, say at d, then \(Cd=0\). If both vanish with C zero
all leading products vanish. When \(C=0\) the outsiders have opposite
nonzero Z and the same nonzero W by (8).

\textbf{An active duplicate cell.} In this case three members T have one
W and a fourth P has another. If \(W_J\ne W_K\), at least one outsider
has no match to T. Its possible links are to P and to the other outsider
if their Z's agree. The two leading directions are independent, so both
inverse distances are bounded by its equations. With common outsider Z,
their W's are opposite by (8), and the two main W values are in negative
ratio with magnitudes in ratio \(2+t\), also by (8). Both outsiders need
a match in W by their z rows (the mutual link gives only \(O(1/R)\) in
z), impossible. With distinct outsider Z, the outsider without a match
to T must have W zero. Then (8) implies the other outsider also has W
zero, by subtracting C times W centering from the product sum. This is
impossible as well.

Thus they have common W equal to d.~For \(d=0\) neither main W is zero
by centering, impossible by summing the outsider z rows since \(C\ne0\).
For \(d\ne0\) the outsiders must match some main W by their w rows
summed. Matching T gives precisely the five-member class with F=P in
exchanged columns, and its F links have inverse maximum H in order,
excluded at the start of Section 23. Matching only P gives a horizontal
triangle with P between the two ordinary outsiders in Z. It cannot
collapse since P is ordinary. Bounded inverse distances then give zero
leading W at the outsiders, impossible.

\textbf{A vertical midpoint triangle U and an extra B.} Put \(s\) equal
to the z separation of B from U, \(s\gg\delta\). If B does not duplicate
a W and \(s=o(1/R)\), the whole main potential vanishes by translation.
For distinct outsider W's the external w forces are bounded in order by
R by independence of the link directions at the outsiders. For equal
outsider W's translate to the only possible matched main member to omit
both such forces. Thus the proof for two outsiders in Section 7 applies
to the entire main class, since it uses only the outsider equations,
centering and the vanishing main potential. In particular if \(C=0\) and
the outsider triangle collapses its potential vanishes as there. For
\(s\gtrsim1/R\) U has external w forces \(O(R+H/R)\), so its z net
forces are \(o(R)\) by (27). If \(C\ne0\) all three U members would
require exterior matches, impossible. If \(C=0\), the two outsider Z's
are opposite and the W's agree at \(d\ne0\). They have at most one
common main neighbor. To supply nonzero W the triangle must collapse,
with a special middle. At the ordinary endpoints its z net forces are
\(O(R)\), hence its w net forces are \(o(R)\) by (27) transposed with
its own inverse scale, a contradiction.

Now let B duplicate E in U. At B the BE w force dominates those from the
other two in U, so it is \(O(R+H/R)\) by B's equation. Therefore (27)
again gives U net z forces \(o(R)\). If \(C\ne0\) and the outsiders have
distinct W's, their mutual link is bounded in inverse modulus. Indeed if
they have the same Z use the equations of the outsider not matching B,
with independent link directions. No divergent inverse to B or E is
possible, since both links to that outsider would have to attain that
order and the BE z force at B would dominate all others by (9). Thus
\(s\gg1/R\) by B's w equation. The two unduplicated U members each
require a different W match by their z rows. This leaves B,E without
exterior z supply, impossible by adding their mass-weighted z rows,
since U net forces are \(o(R)\) in z and B's other interactions with U
have z forces \(O(1/R)\).

For \(C\ne0\) with equal outsider W's both are zero. If they do not
match B, again \(s\gg1/R\) and there are too few W matches. If they
match B, the duplicated value zero must be the midpoint by centering.
The two ordinary U vertices need their z forces from B alone to leading
order. The two forces have leading ratio purely imaginary as in Section
23, impossible.

Finally if \(C=0\), both outsiders have W equal to \(d\ne0\). If they do
not match B, use the same single-neighbor triangle argument as above. If
they match B, the duplicated E cannot be the midpoint by W centering
(otherwise all W's center at d). Thus B,E and the two outsiders are
ordinary. Let L be the maximal inverse modulus among links from the two
outsiders, including their mutual link. It must diverge to supply W. If
the BE w gap were \(O(1/(RL^2))\) its z force at B would dominate every
other term, impossible. Hence on the scale of the maximal links each
outsider can match at most one of B,E. Its z row needs at least two such
links whenever incident to one. This requires the mutual link and a
common match to one of B,E, since the outsiders' w gap is then
\(O(1/(RL^2))\). This is collinear cancellation with an ordinary middle,
impossible.

\subsection*{25. Three in the main class}

Here U itself is the whole class. Its internal z net forces are \(o(R)\)
by (27), using \(G=O(R+H/R)\). If \(C\ne0\) all three W's must be
matched, so the three outsiders have distinct W's. Each matching inverse
cube has a finite nonzero limit by its U row in z. No vertical distance
among outsiders can vanish. Otherwise cancellation in w requires all
three on that scale with the collinear W's, impossible for ordinary
labels. Thus vertical z forces there are \(O(1/R)\). Adding the two
matched z rows with masses shows each outsider Z equals minus its
matched mass times C. Consequently the two matched to endpoints have
common Z and the outsider matched to the special member has a different
Z. Its W must vanish by its w equation. Therefore \(b=0\) and the other
two outsiders form a binary by their w rows, with cube tending to 2.
Each matching inverse cube has modulus at most 1 by its U equation and
the opposite signs of the Z values. The U potential vanishes by
translated w multiplication, so these contributions are insufficient.

Suppose \(C=0\). The three outsiders have nonzero Z with sum zero. If
two W's coincide all three coincide, by (8). If all W's are distinct,
there is at most one vertical pair (equal Z), and each possible
horizontal link to U has bounded inverse by its U z row. The vertical
inverse is bounded by the w equation and all outsider z rows then give
zero leading Z, impossible.

Thus they have common W equal to \(d\ne0\). They must match one U member
E by their summed w equations, since all other links diverge on scale R.
Consider the four labels at d.~If all four Z's are distinct then all
four must be connected by w gaps \(o(1/R)\). Indeed each outsider needs
an incident inverse tending to infinity to supply W, and needs at least
two such neighbors by its z equation at the largest incident inverse
order. This puts at least three labels together at this gap scale, and
if E were separate, summing outsider w rows would again be impossible.
Consequently the entire four-label potential vanishes by multiplying the
three outsider z equations by w gaps to E. U's potential also vanishes
by translating to E, impossible.

If two outsider Z values coincide, take the largest inverse L between
\emph{distinct} Z's at d.~It diverges by the summed outsider w rows. The
two equal-Z labels cannot have w gap \(O(1/(RL^2))\), since their
internal z force would dominate all others at them. Thus a maximal group
at this w gap scale contains at most one of them. At scale \(RL^3\) sum
z rows over each Z value at d, using at E that U has net z force
\(o(R)\). Only one nonsingleton maximal group is possible: two disjoint
pairs would require each Z to occur twice for cancellation in the sums.
Hence a triangle with three distinct Z's must cancel. Its Z's are
proportional to \(1,-2,0\), since the double value is repeated among the
three outsiders. This is collinear without a midpoint, impossible by
(25).

\subsection*{26. Using the real point a second time}

We have now shown that \textbf{at every pole of an individual product}
the only remaining possibility is the three-link case of Section 23,
possibly with the columns exchanged. The special product is bounded at
each of them. It has no poles anywhere, so is constant, say \(h\ge0\) by
the real point. At such a pole the F w row gives \[
 \lim (z_F-z_0)w_F=V,
\] where 0 is the special label. Indeed \(w_F=O(1/R)\), the three
contributing z gaps are asymptotically equal, the remaining terms vanish
after multiplication, and the main potential tends to zero. Since
\(Z_F=-(4+t)C\), \[                      r_0^2=V+M h\ge V \] in limiting
notation. Also \(r_1^2+r_2^2=2r_0^2\). So \(|r_0|\) and one of
\(|r_1|,|r_2|\) are at least \(\sqrt V>2\). The F z equation reads
\[ r_1^{-3}+r_2^{-3}+t r_0^{-3}=(4+t)/M \] in the limit. It bounds the
remaining inverse modulus by \((1+(1+t)/8)^{1/3}<1.1\). The three links
cannot give \(V>5.84\). This excludes every radius pole. Section 16's
fixed-radii proof now finishes the midpoint case.

\textbf{Corollary.} Every physical solution for any six positive masses
with at least five equal is isolated as a complex solution on the slice.
Finiteness holds on an open neighborhood of that entire family in
positive mass space. Indeed all the radius-pole arguments of Parts
II--IV apply to a curve through a physical point without imposing a
center condition. Once the products are fixed, the only extra case of a
center with just one identically zero column is excluded by the general
argument of Section 11. The same compactness and sphere argument works
at each mass list. This gives no explicit size for the neighborhood.

\section*{Part V. Beyond the factor two}

\textbf{Theorem.} Let the six positive masses satisfy
\(\max m_i\le4\min m_i\). Assume the following two exceptions are
absent.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  There is no triple of masses proportional to \(1,4,4\).
\item
  The six masses cannot be paired with a common ratio, meaning that
  after permuting them they cannot be written \(a,b,c,ha,hb,hc\) with
  \(a,b,c,h>0\).
\end{enumerate}

Then there are finitely many planar central configurations. Again there
is complex isolation at physical points and hence finiteness in an open
neighborhood. The first exception only concerns the endpoint ratio 4.
The second exception has no effect for ratio at most 2 by Part I. We
give the modifications to Part I in detail. In particular this is also a
reduction for the exceptional paired masses without the exceptional
triple. Only the grid of Section 5 is then left to bound.

Normalize the minimum to one. We use (2) with \[
 P/M^2\ge 71/192>.369 .
\] Indeed the mean square bound in the proof of (6) becomes \(25/16\) by
maximizing \(5l-4l^2\). For (3) the qualitative noncollinearity holds.
With \(p_1,p_2\) on one ray and \(p_3\) opposite, the ratios
\(d_i/(-d_3)\) for \(i=1,2\) must be positive as in Section 13. Their
sum is at least \(4^{-2/3}(x^{-1/3}+(1-x)^{-1/3})\ge1\), with
\(x=|p_1/p_3|\). Equality needs \(B_1=B_2=B_3/4\) and the excluded
triple. Thus all the consequences about noncancellation and nonreal
ratios in Section 2 still hold. We will not need an angle bound.

\subsection*{27. Three positions and fixed radii}

The collinear projection estimate in Section 3 has an improved upper
bound of .39 for \textbf{arbitrary} masses. Take \(h=1\) by the same
monotonicity, and maximize \((ab+4ac+bc)/(a+b+c)^2\) over a by
completing the square. Writing \(u=c/b\) gives an upper bound for the
whole estimate of \[
 \frac{(1+4u)^2}{4(1+2u)^2}
 \left(\frac{1+u/4}{1+2u}\right)^{2/3}<.39 .
\] The maximum is at \(17/22\) by differentiation. Two triples thus
contribute at most \(.39(.8^{5/3}+.2^{5/3}) M^{5/3}\) by the possible
group mass fractions. This contradicts (2). Three binaries give at most
\(M^{5/3}/4\) by summing powers of their mass sums.

For a center label, in the two cases needing a numerical bound in
Section 3, take a the largest mass in a binary. Then
\(I\le N(e+a/4)^{2/3}\). But \(P_0/N^2\ge11/32\) for the five noncentral
masses by the mean square bound, and \(N\ge2a\), so
\(P_0^{3/2}/N^2>a/4\), impossible by the two Jensen bounds there.

Without a center we can therefore use (24). With six participants apply
the increment inequality (23) to all six, now without a center. It is
strict in the comparison with the remaining inertia since a mass x after
the first two contributes strictly less than x in those units by (5).
With at most three participants, or only isolated edges, the proofs of
Section 3 still apply. In the latter case one isolated edge alone is
excluded by the former argument. Two isolated edges force three rigid
centered pairs, and three do so directly.

\textbf{Five participants.} They form a connected component, since a
component with touching edges has size at least four by (24). Partners
have the same mass at each vertex. Consequently the five masses take at
most two values, alternating along edges. Normalize them to k copies of
1 and \(5-k\) copies of b, \(1\le b\le4\), allowing \(b=1\). Put
\(S=k+(5-k)b\) and denote the remaining mass by m, so \(1/4\le m\le4\).
By (5) a label of mass 1 has radius \(s=b/(1+b)^{2/3}\) and one of mass
b has radius \(h=1/(1+b)^{2/3}\). The inertia of the five is therefore
\[
 \frac{J}{(1+b)^{4/3}},\qquad J=kb^2+(5-k)b=b(kb+5-k).
\]

\emph{One label of mass b and four of mass 1, \(b>1\).} The label of
mass b is a partner of the four others. Take one of these at position
\(su\), \(|u|=1\), and project its equation on u: s is the sum of the
inward components of the five attractions. Let v be the cosine of the
angle to the label of mass b. That label contributes \[
 \frac{b(s-hv)}{(s^2+h^2-2shv)^{3/2}},\qquad\text{with derivative in v}\quad
 \frac{bh(2s^2-h^2-shv)}{(s^2+h^2-2shv)^{5/2}}\ge0
\] since \(h\le s\). At \(v=-1\) its value is
\(b/(s+h)^2=b/(1+b)^{2/3}=s\), because \(s+h=(1+b)^{1/3}\). So it
contributes at least s. Each of the other three labels of mass 1 has the
same radius s and contributes a positive amount. The remaining body, at
y, must contribute a negative amount, so \(y\cdot u>s\). This holds for
all four labels of mass 1. Put \(R=|y|\). The four have total moment
along \(y/R\) greater than \(4s^2/R\), and the remaining body has moment
\(mR\). By centering the moment of the label of mass b, of modulus
\(bh=s\), balances these, so \[ s>\frac{4s^2}R+mR\ge4s\sqrt m . \] Thus
\(m<1/16\), contrary to \(m\ge1/4\).

\emph{The other cases, \(k=1,2,3\) or \(b=1\).} For \(b=1\) the value of
k is immaterial, so it suffices to treat \(k=1,2,3\). All five radii are
at most \(b/(1+b)^{2/3}\). Write the remaining radius as
\(R/(1+b)^{2/3}\). Then \[
 R^2\ge W=\frac{(1+b)P\,3d^2/(2d^3+(S+m)/(1+b))-J}{m},
 \qquad d=4/3 .
\] This uses (2) and the upper tangent to the cube root at \(d^3\). We
have \[
 W>b^2,\qquad W(W-b^2)^4>(1+b)^4((S-2m)W+Sb^2)^2.            \tag{28}
\] Thus the chord inequality in Section 3, which here reads
\(R(R^2-b^2)^2\le(1+b)^2((S-2m)R^2+Sb^2)\), fails at \(R=\sqrt W\) and
hence for larger R after division by \(R^2\).

Here is a coefficient check of (28) with all details to reproduce it.
Set \(l=1+\alpha,\ u=1+t\), \(B=1+4\alpha\), \(b=B/l\), \(C=4t\),
\(m=C/u\), and put \(L=lS=kl+(5-k)B,\ E=l^2(P-mS)\). Use the polynomials
\[
 A=2d^3(l+B)u+Lu+lC,\quad F=ClA,
\] \[
 D=\bigl(3d^2(l+B)^2(Eu+ClL)-lB(kB+(5-k)l)A\bigr)u .
\] Then \(W=D/(l^2 F)\). With \(Y=D-B^2 F\) and
\(H=(l+B)^2((Lu-2Cl)D+Lu B^2 F)\), both inequalities in (28) follow from
positivity of \(Y\) and \(D Y^4 u^2-F^3 H^2\) for \(\alpha\ge0\),
\(t>0\). Their bidegrees are \((4,2)\) and \((20,12)\), and for each of
\(k=1,2,3\) every coefficient in these rectangles is positive. The upper
endpoints \(b=4\) and \(m=4\) are covered by the top coefficients. The
program \texttt{chord\_fixed.py} performs this exact check. For \(k=4\)
the second polynomial has negative coefficients, which is why that case
was done by hand.

\subsection*{28. Four participants}

If they are not two isolated pairs, their four masses agree as proved in
Section 3. Normalize them to 1. Their radii are \(\sigma=2^{-2/3}\). The
two nonparticipants have constant angular ratio since it has no poles.
Use reciprocal scaling to keep both fixed at their physical positions.
In this section divide all coordinates by \(\sigma\) so the four
participants have \(w=1/z\). This introduces just a common constant in
the equations for the forces. Their z sum S is constant, as is the w sum
\(\overline S\). If S is zero, the four z's are roots of an even
quartic, since the sum of reciprocals also vanishes. They split
identically into two antipodal pairs on the curve, which cannot have
touching edges in the graph. Thus take S real positive by rotation.

Consider any binary pole. After column exchange if necessary, the binary
z's have order \(t^2\) for a local small parameter t (allowing
ramification). The others have finite nonzero limits because the two
nonparticipants are in the quadruple. Write \(p,q\) for the limits of
the two other participants. The quadruple centers in the limit so
\(p+q=1/p+1/q=S\), hence \(pq=1\). Both have positive real part. The two
fixed labels have mass-weighted z sum \(-S\). Choose one with negative
real part and write \(x,y=\overline x\) for its two coordinates, meaning
\(z=x,w=y\). All its distances within the quadruple are regular since
\(p,q\) and their reciprocals have positive real part. The external w
force there has a nonzero term of order t by the binary phases in
Section 3. The external z force is \(O(t^3)\).

We cannot have \(p=q=1\). In that case the constant four-label moment is
\(S=p+q=2\), that is, \(U=2\sigma\) in the original units, and there
would be a vanishing distance between the two participants. At either
endpoint no other distance can vanish. Indeed a fixed label matching in
either column then has radius \(\sigma\) in the original units, whereas
the disk inequality of Section 3 gives both remaining moments at least
\((6.73+.72(2\sigma)^2-2\sigma)/2>3.3\), greater than \(4\sigma\). Thus
take \(p\ne q\).

Write the two variable z's near \(p,q\) as \(p+\epsilon\) and
\(q-\epsilon+O(t^5)\), since the binary z sum is \(O(t^5)\) by the order
argument of (24). At the chosen fixed label, analyticity and the w force
give \(|\epsilon|\gtrsim |t|\). The z equation at either binary member
has residual \(O(t^5)\) after removing the internal force, since the
binary ratio is within \(O(t^3)\) of its centered value and the radii
are fixed. As in Section 15 the external terms therefore require \[
 \sum_{i\text{ in quadruple}}\pm m_i/\sqrt{z_i}=O(t^2).
\] Indeed after factoring a common multiple of the inverse \(3/2\) power
of the binary member's w, each external term has this form with error
\(O(t^2)\). The first variation in \(\epsilon\) must vanish, so
\(p^3=q^3\). Thus \(p,q\) are the two roots of \(z^2-z+1=0\) by \(pq=1\)
and \(S>0\).

At the same fixed label the z force from a unit participant is a
determination of the square root of \[
 G(z)=\frac{z^3}{(x-z)(yz-1)^3}.
\] Write \(A=G'/(2G),\, B=A'+A^2\) where derivatives are in z. The
changes of the two such forces sum to \(O(t^3)\). Since
\(|\epsilon|\gtrsim |t|\), the first and second Taylor coefficients
along the opposite increments must both vanish. Thus \[
 (GA^2)(p)=(GA^2)(q),\qquad (B/A)(p)+(B/A)(q)=0 .
\] Here both A's cannot vanish, since the numerator of A is
\(yz^2+2z-3x\), which cannot vanish at both roots when
\(y=\overline x\). If just one vanished, the first equality would fail.

For reproducibility, form f from the first difference and g from the
second sum by cross multiplication. More precisely, for each rational
function reduce its numerator and denominator modulo \(z^2-z+1\) to n
and d, and use \(n(z)d(1-z)\mp n(1-z)d(z)\) reduced again. Divide the
difference by \(2z-1\). The resulting f,g are real polynomials in x,y.
Since \(g(y,x)=0\) by conjugation, x is a common root of the two
resultants in y of \((g,g(y,x))\) and \((f,g)\). Their monic gcd is
\(x(x^2-x+1)^5\), as checked by four.py. This contradicts the negative
real part of x. This finishes the fixed-radii proof.

\subsection*{29. Large crossing inverses}

Use Section 6 through the qualitative restrictions for a single active
triple, parallel triples or transverse triples. The proportional grid is
excluded by hypothesis. We give the replacement estimates.

\textbf{Parallel.} With that section's notation take
\(T=1+a^2(b^{-2/3}+c^{-2/3})^3\) by the gap calculation of Section 5.
Normalize here by fractions within each triple. Put \[
 X_1=(b^2+c^2)/L^2,\qquad Y_1=(b+c+2aT)/L
\] and define \(X_2,Y_2\) analogously. Cauchy-Schwarz in \(be+cf\) and
the Hölder estimate of Section 6 used from both sides give \[
 M^{1/3}|V|\le LN (X_1X_2\min(Y_1,Y_2))^{1/3}.
\] In fact \(X_i^2Y_i<3.11\). To see this, scale \(b=1,c=u\) with
\(1\le u\le4\) by exchange. Bound \(b+c+2a\le2L\) and maximize
\(a^3/L^5\) at \(a=3(1+u)/2\). This gives \[
 2\left(\frac{1+u^2}{(1+u)^2}\right)^2+
 \frac{2(3/2)^3}{(5/2)^5}
 \left(\frac{1+u^2}{1+u}\right)^2(1+u^{-2/3})^3.
\] Both terms increase. For the second, the sign of the logarithmic
derivative is that of \(2u^2/(1+u^2)-u/(1+u)-1/(1+u^{2/3})\ge0\). At 4
the bound is less than 3.11. Thus the geometric mean gives
\(M^{1/3}|V|<3.11^{1/3}M^2/4<P\).

\textbf{Transverse.} Use \(\delta_x,\delta_y\) from Section 14. Here
write i,j for the masses at the two nonintersection vertices of the
first triangle, k,l for those of the second, j,l at the matched
vertices. Write e for the intersection mass and f for the mass at F.
Then \[
 \delta_x\delta_y=M/f,\qquad
 |V|\le f(j^{2/3}|1+1/\delta_x|^{1/3}
               +l^{2/3}|1+1/\delta_y|^{1/3}).
\] Take \(|\delta_x|\le|\delta_y|\). If \(|\delta_x|\ge1/2\), divide the
upper bound by \(M^{5/3}\) and use concavity. This gives at most
\[ \frac{2\cdot3^{1/3} f u^{2/3}}{(f+3+2u)^{5/3}}<.34,
 \qquad u=(j+l)/2, \] by maximizing first in u at \((f+3)/3\), then at
\(f=4\).

Otherwise \(|1+1/\delta_y|\le1+f/(2M)\le11/9\). First, \(i,j>3\). In
fact the ratio \(v=p_j/p_i\) of cyclic gaps of the first triangle
opposite j and i is \((j+f+f\delta_x)/i\) by Section 14. Thus
\(|\arg v|\le\pi/6\) by the disk about \((j+f)/i\). The two ratios of d
gaps to the negative third d gap in (3) sum to 1 and have cubes
\((e/i)^2(1+v)\) and \((e/j)^2(1+1/v)\). Their moduli are at least
\(4^{-2/3}\) and their arguments within \(\pi/18\) of zero or
\(\pm2\pi/3\). Only the branches near zero are possible as in Section 2,
since even \(4^{-2/3}\sin(2\pi/9)/(1+4^{-2/3})>\tan(\pi/18)\). Using
\(|1+v|\ge(1+|v|)\cos(\pi/12)\) and similarly for its reciprocal
argument, the sum of real parts is at least \[
 \cos(\pi/18)\cos(\pi/12)^{1/3}(1/\sqrt i+1/\sqrt j)^{4/3}
\] by minimizing \(i^{-2/3}x^{-1/3}+j^{-2/3}(1-x)^{-1/3}\) over
\(0<x<1\). This exceeds 1 if either mass is at most 3.

By the cyclic ratio formula on the other side,
\(M(1+1/\delta_x)=M-l-f+k v'\) with \(v'=p_l/p_k\) in that triangle's
gap notation. Thus \[
 M|1+1/\delta_x|\le M-l-f+k+8k^3
\] since \(|v'|\le1+k^2(e^{-2/3}+l^{-2/3})^3\). By weighted AM-GM it
suffices to show, with \(d=4.5,\ h=1.7\), \[
 3P/f>2dj+(M-l-f+k+8k^3)/d^2+2hl+11M/(9h^2).
\] The difference decreases in f, and increases in i,e by
differentiation. Use \(f=4,i=3,e=1\). The difference is separately
concave in j,k,l and exceeds 10 at all eight corners of
\([3,4]\times[1,4]^2\). This proves the comparison.

\textbf{Larger active groups.} In Section 7 an isolated link from an
outsider B of mass b to a member of U of mass e has contribution after
multiplying by \(M^{1/3}\) at most
\(b e^{2/3} M^{1/3}\le b(2e+M)/3 < P\), since \(M-b-e\ge4\). For the
three-link cases with two outsiders of masses a,b and group mass L, use
the explicit formulas in Section 14. Each attachment contributes after
this multiplication at most \(a(2e+L)/3\le a(L-2)\) with e its attached
mass in U, and likewise for b. The mutual binary or mutual link with
cube M contributes at most \(ab+abL/(3(a+b))\le ab+(a+b)L/12\), which
suffices for \(L\le24\), since then \((a+b)(L/12-2)\le0\). Here
\(L\le16\).

For the dependent-vector projection in Section 7 use the actual
projected variance as in Section 13. If all force coefficients used the
inertia weights, this gives at most \(.39 M^{5/3}\) by Section 27.
Replacing L in the force products by e decreases the estimate by a
factor at most \((5/5.75)^{2/3}\). Indeed the numerator of F in Section
7 loses a factor at most \(4/7\) for \(w_i=L\), \(8/11\) for \(w_j=L\),
or \((4+4/4)/(4+7/4)\) for \(w_k=L\) by \(0\le h\le1\). This gives less
than \(.356 M^{5/3}\) as required.

\subsection*{30. Rectangles, repetitions and axes}

\textbf{Aggregate side bound.} On a rectangle of total mass N, write its
cell masses \(N x_i y_j\) with \(x_1+x_2=y_1+y_2=1\). Suppose every side
contributes at most \(ab/(a+b)^{1/3}\) in limiting modulus with a,b its
\textbf{cell totals}. Then the four contributions sum in modulus to less
than the pair sum between different cells divided by \(N^{1/3}\). Indeed
put \(u=x_1 x_2,v=y_1 y_2\). Divide by \(N^{5/3}\) and use
\(t^{2/3}\le(1+2t)/3\) to get \[
 u\sum y_j^{5/3}+v\sum x_i^{5/3}
 \le u+v-8uv/3 < u+v-2uv .
\] The comparison persists on adding a singleton or binary of mass D
with internal potential at most its pair sum divided by \(D^{1/3}\). In
fact if the two pair sums are A,B then \[
 (N+D)^{1/3}(A/N^{1/3}+B/D^{1/3})
 \le A+B+AD/(3N)+BN/(3D)<A+B+ND .
\] This uses \(A\le N^2/2,B\le D^2/2\).

This applies directly to the separate rectangles and binaries of
Sections 8 and 10. In the repeated corners of Section 8, use Section 14
as there. For a singleton of mass a linked to one member of mass c in a
cell of total b, the leading inverse cube is \(b/(c(a+b))\) from the
singleton equation and (10). Thus the contribution is the aggregate
bound times \((c/b)^{2/3}\).

The same comparison applies to the singleton side and two vertical sides
of Section 9. Use its argument through the formulas for surviving
contributions. In the bounded H case with nonzero g limits,
\(a+b\le n_1 n_2\) in that notation gives the aggregate bound on the
remaining side. With zero g limits the sum of the separate binary
contributions satisfies it too. Indeed each mixed binary has endpoint
ratio \(n_1/n_2\) by the leading z rows, so the contributions scale as
the \(5/3\) powers of the fractions of the combined masses. In the
divergent H case with K of constant order use \[
 (x^{4/3}+y^{4/3})(|x-y|/2)^{1/3}
 \le (x+y)^{5/3}/2^{1/3},
\] exactly the aggregate bound since \(n_1=n_2=x+y\). With K tending to
zero the contribution vanishes. Thus all repeated cases work without the
numerical restrictions of Section 9.

\textbf{One match.} In the last case of Section 8 normalize \(M=1\). Let
s be the sum of the two endpoint masses of the triple, t the sum for the
other column, \(x=s+t\), \(w=1-x\). Let e be the third mass of the
triple and \(f=w-e\). The endpoints split s in proportions
\(\alpha,1-\alpha\), and t in the same proportions by (10). Put
\(p=\alpha(1-\alpha)\in[.16,.25]\). Then \[ P=p(s^2+t^2)+st+wx+ef . \]
The potential contributions in limiting modulus are bounded above by \[
 s(p^{3/2}s+e)^{2/3},\quad
 p t^{5/3},\quad st(1-4p/3)x^{-1/3},\quad ef w^{-1/3}
\] respectively by the first inequality of (4), a binary, the two
parallel binaries using the tangent as above, and a binary. For the last
three use \(u^{-1/3}\le
1+(1-u)/(3u)\) and \(ef\le w^2/4\). Subtracting their bounds from P
leaves at least \[
 p s x+w(11x/12-pt/3-st/(3x))
 \ \ge\ s(px+127w/120).
\] Indeed \(y=s/x\le.8\) and \((11/12-(1-y)/12)/y-(1-y)/3\ge127/120\).
We have \(e\le.8w\) and \(e+s/8\le w\) since \(f\ge s/8\). Interpolation
gives \(p^{3/2}s+e\le(.8+1.6p^{3/2})w\). Finally \[
 4(.8+1.6p^{3/2})^2<27p(127/120-p)^2
\] by convexity of the left and concavity of the right and the two
endpoints. Maximizing \(((.8+1.6p^{3/2})w)^{2/3}-(127/120-p)w\) in w now
proves the desired strict comparison.

\textbf{Axes.} In Section 10 only the triple of (4) remains to estimate,
since the aggregate bound handles a rectangle and binary. Again with
total one, the endpoint mass sum \(s\le2/3\) and the third mass
\(e\le4(1-s)/7\). Thus the bound in (4) is at most
\(s(s+32(1-s)/7)^{2/3}/4<.29\), by differentiation. This finishes the
proof since Section 11 has no ratio restriction once the radius-pole and
fixed-radii exclusions are established.

\section*{Part VI. Removing the pairing exception}

\textbf{Theorem.} The result of Part V holds without its second
exception. In particular there is finiteness without any mass exception
when the ratio is strictly less than four.

It remains only to exclude the proportional grid of Section 5, now with
mass ratio at most four and no triple proportional to \(1,4,4\). The
estimates below replace those of Section 5, using both first derivatives
of the critical function in the regular case. Besides the cancellation
of diagonal terms, we will use a relation between the two columns. Its
purpose is to eliminate much of a potentially large potential term on
the shortest W gap. For transparency I give both the inequalities and
the exact small polynomial checks. The program is grid\_limits.py.

\subsection*{31. Bounds for the whole grid}

Use the normalization of Section 5, with \(\sum a_j=3\) and
\(c_1=1+h,\ c_2=1-h\) after exchange. Here \[
 \begin{gathered}1\le\rho=\max a_j/\min a_j\le4,\quad
 0\le h\le(4-\rho)/(4+\rho),\\
 3\le S=\sum a_j^2\le9(\rho^2+2)/(\rho+2)^2\le4.5 .\end{gathered}
\] Indeed scale the triple to minimum 1 and maximum \(\rho\), and
maximize its square sum divided by its squared mass sum in the remaining
variable. Its derivative changes sign only from negative to positive,
and comparing endpoints gives the displayed bound. Thus
\(\sum a_j^{5/3}\le1+2S/3\le4\) as in Section 5. Also
\(\sum c_i^{5/3}\le2+1.14 h^2\). The binomial series has positive
coefficients on the positive even powers, so it is enough to check at
\(.6\), where the sum is below 2.406.

We have \[
 P=18-(1+h^2)S,\qquad V\ge1.01P/6^{1/3}.                         \tag{29}
\] Use the proof of (6) with \(B\ge71/192\) and \(1/p_i+1/p_j-4\le32\)
since \(m_i,m_j\) before normalization are at least one and the other
four at most four. Thus \(L=(5/12)(4+2\sqrt{32v})\) suffices. The
resulting gain \([(71/192)(3+v)-1]/(2(L+1))\) exceeds .017 by completing
the square, giving (29).

Here is our target for two regular columns, where \(B_j\) again denotes
the product of the two a's opposite j and \(B_*= \sum B_j=(9-S)/2\). Put
\[
 D=\begin{cases}1.237 &1\le\rho\le1.5,\\
                 1.28 &1.5\le\rho\le4 .
 \end{cases}
\] Either choice works at 1.5. It suffices to prove \[
 \left|\sum_i c_i^{5/3}\sum_j B_j y_{ij}\right|
       \le D B_* \sum_i c_i^{5/3},                              \tag{30}
\] with \(y_{ij}\) the y of (13) in column i. Indeed the row
contributions are bounded by \((1-h^2)(1+2S/3)/2^{1/3}\). For \(v=h^2\)
we have \[
 1.4423(1-v)(1+2S/3)+1.2600 D(2+1.14 v)(9-S)/2
 <1.01(18-(1+v)S).
\] Use the two endpoints in S and the two in v by separate linearity.
After multiplying by \((\rho+2)^2(4+\rho)^2\) the difference is positive
by the coefficient test below (function total). This proves sufficiency
after multiplying by \(6^{1/3}\), since \(3^{1/3}<1.4423\) and
\(2^{1/3}<1.2600\).

\subsection*{32. Nonregular distances}

The proof through (12) in Section 5 still applies, by the qualitative
triangle conclusions of Part V. In (12) put \(a=a_r,b=a_i,c=a_j\) with r
the index of smallest modulus, and \(s=b+c\). Since \(P\ge13.5(1-h^2)\),
the sum on the right before its factor must have modulus at least
\(13.5/3^{1/3}>9.35\). If \(|y_r|\ge.67\) use \(4/.67^2<9.35\).
Otherwise \[
 |y_i|^3\le1+1.31(a/b)(1+a^2(b^{-2/3}+c^{-2/3})^3)
\] and similarly for j by the W gap bound of Section 5. Hölder thus
gives an upper bound on the modulus of the sum of \[
 1.07a+s^{2/3}
 \left(.52s^3+1.31a(.68s^2+K a^2)\right)^{1/3}.
\] Indeed \(.67a^{2/3}<1.07\), \(b^3+c^3\le.52s^3\),
\(b^2+c^2\le.68s^2\). For \((b^2+c^2)(b^{-2/3}+c^{-2/3})^3\) use
\(K=47,41,27\) on the consecutive a intervals with endpoints
\(0,1.4,1.6,2\). The expression increases with the ratio of larger to
smaller by differentiation. This ratio is at most \(\min(4,4s/a-1)\)
since the smaller is at least \(a/4\). The bound on the sum is less than
9.35 in each interval by cubing after subtracting \(1.07a\) (function
collapsed). This excludes (12).

The rows now all have the regular limits of Section 5. If a column has a
binary and two divergent distances, its W triple is collinear, so the
other column cannot collapse. Nor can the other be regular. Indeed at
the isolated index the two z forces within the binary column are
\(o(1/R)\) by (9), and those in a regular column \(O(1/R)\). The
mass-weighted sum of the two z equations in this row therefore forces
the weighted position sum to be \(O(1/R)\). The two column means already
center together exactly. All z deviations from the mean in the regular
column are \(O(1/R)\). But the isolated z deviates from its mean by much
more than \(1/R\) since the binary z gap is \(O(1/R)\) and both other z
gaps much larger. This is impossible.

Similarly a collapsing column cannot accompany a regular one. Its z
deviations are \(o(1/R)\) but its internal z net forces are much larger
than \(1/R\), contradicting the same row sum. With both collapsed only
the row contributions survive, and with two binaries there are also
their contributions. These are too small. For example in the units of
(13) each binary potential multiplied by \(3^{1/3}\) is at most \(B_*\)
by \((3/(a+b))^{1/3}ab \le ab+(3-a-b)ab/(3(a+b))\) for endpoint masses
a,b. Thus the comparison of Section 31 applies even with D replaced by
1.

\subsection*{33. Two regular columns and their coupled equations}

Use the parametrization by \(t,\xi,\eta,Y\) of Section 5. In addition to
\[
 \sum_j \sigma_j B_j/\sqrt{p_j}=0,\qquad
 \sigma_j\in\{\pm1\pm\mathrm i\},                                \tag{31}
\] we have, for \(F(y)=y-y^{-2}\), \[
 S_j=\sum_i c_i^{5/3} B_j F(y_{ij})\quad\text{proportional to }p_j
 \quad\text{with one common complex factor}.                     \tag{32}
\] Indeed vary Y with weighted mean zero, keeping the other coordinates
and t fixed. The leading \(t^{-2}\) term in the inertia vanishes
identically. Row distances have zero variation and diagonal potential
derivatives tend to zero. The variation of the potential in a column is
the sum over opposite edges of
\(-c_i^{5/3} B_j y_{ij}\,\delta p_j/(2\cdot 3^{1/3}p_j)\). Here
\(\delta p_j\) denotes the corresponding cyclic Y variation. The
variation of half the inertia for column i is
\(c_i\sum a_j\xi_{ij}\,\delta Y_j/2\). By the centered pair formula and
the limiting squared distances the summands in edge form are
\(c_i^{5/3} B_j y_{ij}^{-2}\,\delta p_j/
(2\cdot 3^{1/3}p_j)\). Their total with the potential variation must
vanish. Since the gaps can vary arbitrarily subject to zero sum, this
gives (32).

In one column omit i. Write \(A,B,C\) for the three edge weights, using
them also as subscripts. The distinct indices remain understood even at
equal weights. Recall the equations \[
 B_j p_j (y_j^3-1)=k,\quad
 \sum B_j F(y_j)=0,\qquad \sum 1/(p_j y_j^2)=0 .                 \tag{33}
\] For estimates let \(r=|y_A|,\ \lambda=|y_A^3-1|\). As in Section 5 we
may replace each y by \((y+b/y^2)/(1+b)\) for the same \(b\ge0\) within
a column in the sum. The A term before division then has modulus
\(A g\), where \[
 g=\sqrt{(1+b)(r^2+b/r^4)-b\lambda^2/r^4}.
\] For \(b\le r^3/2\) and \(|y_B|\ge r\) the B term before division is
bounded by \[
 B(u+b/u^2),\qquad u^3=1+\frac{A\lambda}{B}|p_A/p_B|,            \tag{34}
\] by (33) and monotonicity, and similarly for C.

We give the few scalar coefficient checks in full specification so the
rounded constants do not require numerical optimization. All are
univariate and use the Bernstein test of Section 5, bisecting each
stated interval if needed (at most eight times in depth). All
coefficients tested on the resulting intervals are strictly positive. In
particular the following test, called phase in grid\_limits.py, verifies
\(g+L\lambda\le J\) for a nonnegative L and specified J, depending on r.
Below a specified cut use \(b=r^3/2\), check \(1-r^3-3Lr^2>0\) and
\(J-3r/2-L(1-r^3)>0\). These suffice by maximizing at \(\lambda=1-r^3\),
as for (15). Above the cut check \(J>0\) and \[
 J^2 b r^4-(1+b)(r^6+b)(b+L^2 r^4)>0
\] by the same Cauchy-Schwarz bound. Use only the part within the stated
r interval. All constants in the checks are exact.

\textbf{No short gap.} Write \(\tau=.21\) in the first range of \(\rho\)
and \(\tau=1/6\) in the second. Suppose the ratio of smallest to largest
W gap modulus is at least \(\tau\). Choose A with r minimum. We can take
\(r<.92\) since otherwise use the inverse square sum in (33). Put
\(b=r^3/2\). Then \[
 |p_A/p_B|+|p_A/p_C|\le1/(\tau(1-\tau))
\] by the triangle inequality and convexity of the reciprocal. For
\(u\ge1\) use \[
 u+b/u^2\le D(1+b)+m(b)(u^3-1)
\] where m is piecewise linear \textbf{in b}, with values at \(b=r^3/2\)
as follows. \textsubscript{}\textasciitilde{} r 0 .50 .72 .92 D=1.237
.1185 .1048 .083 .060 D=1.280 .1080 .0956 .0758 .054
\textsubscript{}\textasciitilde{} Check only these four b's by
linearity, multiplying by \(u^2\) and using \([1,3]\) and the
coefficients in \(u-3\) thereafter. By (34) it now suffices to check
phase with \(L=m(b)/(\tau(1-\tau))\), \(J=D(1+b)\), cut .614 on the
three r intervals of the table. These tests are in largegap. They prove
(30) separately in each column.

\subsection*{34. A short gap}

Now normalize the largest gap modulus to 1 and let \(|p_C|=t<\tau\),
using t locally for this ratio. The other two gap moduli are between
\(1-t\) and 1. Set \(T=1.126,1.096\) in the two ranges respectively, so
\((1-\tau)^{-1/2}<T\). Then \[
 C\le \sqrt t\,(A/\sqrt{|p_A|}+B/\sqrt{|p_B|})
     \le\sqrt t\,T(A+B)                                        \tag{35}
\] by (31). We use also \(C\le\sqrt t\,(A+T B)\) when \(|p_A|=1\). More
generally with no ordering of the two large gaps, an estimate used below
is \[
 C^2 |p_A|/t\le(A+T B)^2,
\] by multiplying the first bound by \(\sqrt{|p_A|}\) before squaring.

In each column take A so \(r=|y_A|\le |y_B|\). The last equation of (33)
gives \(|y_C|^2\ge r^2(1-t)/(2t)>r^2\), because one of \(|p_A|,|p_B|\)
equals 1 and the other is at least \(1-t\). Moreover \(|y_B|^2>.98\).
Indeed the arguments of \(y_A^3-1\) and \(y_B^3-1\), unless both zero,
are separated by at least \(\pi-\arcsin(t/(1-t))\) since the two
corresponding gaps sum to \(-p_C\). At least one of the two rays from 1
with these directions stays at distance at least
\(\cos(\arcsin(t/(1-t))/2)>.98\) from zero. Since \(|y_A|\le|y_B|\) this
gives \(|y_B|^3>.98\), hence \(|y_B|^2>.98^{2/3}>.98\).

In fact \(|y_C|\ge1\). Otherwise \[
 r^2\le\frac{1}{(1-t)/t-1/.98},\qquad
 1-r^3\le\lambda \le \frac{2t}{1-t}\frac CA .
\] The first follows by the last equation of (33), the second by the
first. For \(\rho\le1.5\) this gives \(r<.606\) and \(\lambda<.69\)
using \(C/A\le\sqrt{.21}\,T(1+1.5)\), incompatible. In the other range
\(r<.502\) and \(\lambda<.84\). Indeed when \(|p_B|=1\) use
\(C/A\le\sqrt{1/6}(1.096+4)\) and \(|p_A|\ge5/6\). When \(|p_A|=1\) use
\(C/A\le\sqrt{1/6}(1+4(1.096))\) and the sharper \(\lambda\le 2t C/A\)
from (33). Again impossible.

\textbf{An individual column bound.} If one column has \(r>1.2\) its
modulus in (30) before the factor \(c_i^{5/3}\) is at most \(25 B_*/36\)
by (33). We show that in the other column the corresponding modulus is
at most \[
 W B_*,\qquad W=D+(D-25/36)(.21\rho-.121).
\] This suffices since \(.21\rho-.121\le(\rho/4)^{5/3}\) by minimizing
the difference, and the column weight ratio is at most
\((4/\rho)^{5/3}\).

Take \(r\le1\) in that column, since otherwise the claim is immediate.
Write \(b=r^3/2\). In (34) use \(u+b/u^2\le u+b\) and the cube-root
tangent at \(1.32^3\) for u. For the C term use the corresponding v,
with \(v^3=1+A\lambda |p_A|/(Ct)\), and bound \[
 C v\le(C^3+A\lambda (A+T B)^2)^{1/3}.
\] For comparison to \(W(A+B+C)\) after division by \(1+b\), we may
reduce C in this last upper expression and in the linear terms to
\(C_0=\max(A,B)/\rho\), since the cube root on the right increases with
derivative at most one in C. Use \(C_0\le (A+B)/(1+\rho)\) and the
tangent at \(.81^3\) after dividing inside the cube root by
\((A+T B)^3\). The bound at \(C_0\) is thus \[
 .54(A+T B)+\frac{C_0/(1+\rho)^2+A\lambda}{3(.81)^2}.
\] For the other tangent terms use \(T\le1.126\). In particular the
coefficient of \(A\lambda\) in the two upper bounds is at most \(.751\).
The phase test with \(L=.751\), \(J=1.302+1.8b\), cut .575 on \([0,1]\)
passes (independent). Consequently it suffices to verify \[
 (1.842+1.8b) A+(1.681+b)B+(.509/(1+\rho)^2+b)C_0
 \le W(1+b)(A+B+C_0).
\] By linearity check \(b=0,.5\) and, scaling to \(C_0=1\),
\((A,B)=(\rho,\rho),(\rho,1),(1,\rho)\). Multiply by \((1+\rho)^2\) and
check the two stated \(\rho\) intervals as in total. This handles the
case of a large r in one column.

\textbf{The coupled estimate.} We can now take \(r\le1.2\) in both
columns. Write \[
 \kappa=.55,\ .60\quad\text{respectively},\qquad
 \epsilon=\kappa p_C/(p_A-p_B),\qquad
 |\epsilon|\le p=\kappa\tau/(2-\tau)
\] since \(|p_A-p_B|\ge2-t\). In each column add \[
 -\kappa C F(y_C)+\epsilon(A F(y_A)-B F(y_B))
\] to the sum \(\sum B_j y_j\). The weighted total is unchanged by (32).
The A and B indices can still be chosen in either order in each column
since exchange also negates \(\epsilon\). By (33) the addition in one
column can be written \(-(\kappa+\epsilon)C F(y_C)-2\epsilon B F(y_B)\).

Use \(b=r^3/2\) up to \(r=(4/3)^{1/3}\), and \(b=2/3\) from there to
1.2. Thus \(2b\le r^3\) and \((1+b)\kappa\le1\). Work before division by
\(1+b\). The A contribution is bounded by \(A g\). The B contribution is
bounded by \[
 B(u+b)+2p(1+b)T^2 A\lambda/.98
\] by (34), \(|y_B|^2>.98\) and (33). For C the bound is \[
 C(E |y_C|+N/|y_C|^2),\quad
 E=1-(1+b)(\kappa-p),\quad N=b+(1+b)(\kappa+p).
\] Indeed these are upper bounds on the moduli of the two coefficients.
Here \(0<E\le N\). For \(1\le |y_C|\le\sqrt 2\) use convexity in the
modulus and the endpoint bounds to obtain \(C(1+b)(1+2p)\). For
\(|y_C|\ge\sqrt2\) use \(E C v+N C/2\) with v as above. By the squared
bound following (35) we have \[
 C v\le(C^3+A\lambda(A+T B)^2)^{1/3}
 \le \frac{2w}{3}(A+T B)+\frac{\tau T^2 C+A\lambda}{3w^2},
 \quad w=.78,
\] where we used \(C/(A+T B)\le\sqrt\tau\, T\) by (35). For clarity here
is the entire final phase check in projection. In the first case for C
set \(E=0,\ c=(1+b)(1+2p)\), and in the second retain E and put
\(c=E\tau T^2/(3w^2)+N/2\). Use the tangent at \(H^3\) with \(H=1.4\)
for u. The required check after dividing by A is \(g+L\lambda\le J\)
with \[
 \begin{aligned}
 L&=T^2/(3H^2)+E/(3w^2)+2p(1+b)T^2/.98,\\
 J&=D(1+b)(1+a+z)-
 a((2H+H^{-2})/3+b+2EwT/3)-cz-2Ew/3,\\
 a&=B/A,\quad z=C/A.
 \end{aligned}
\] Use cut .55 on the two r intervals above, enlarging them to
\([0,1.101]\) and \([1.1,1.2]\) for the polynomial tests only, for each
range of \(\rho\). By linearity in a,z check only the corners of
\(1/Q\le a,z,a/z\le Q\), with \(Q=1.5,4\) respectively (the script
includes the center as well). All tests pass. This proves (30) and
excludes the last grid. Part V now gives the theorem, including
isolation and the open-neighborhood consequence.

\section*{Part VII. The endpoint ratio}

\textbf{Theorem.} For all six positive masses with largest at most four
times smallest, there are finitely many planar central configurations.
Every physical point is complex isolated in the stated sense. In
particular some absolute factor strictly larger than four works as well,
without an explicit value here.

Only a triple proportional to \(1,4,4\) remains to be handled. Normalize
the \textbf{maximum} to 1. Throughout this part ordinary means mass 1,
and special means mass \(1/4\). There may be several special labels and
there may be other masses between the extremes. By Part V the only
collinear cancellation in (3) is the midpoint, with ordinary endpoints
and special middle. Thus Section 20 applies. All fixed-radii arguments
of Part V and Section 11 still apply. We detail the changes in excluding
radius poles. In particular some of the counting arguments of Part IV
require replacements.

\subsection*{35. Leading axes}

The triple in (4) can now collapse but then has vanishing potential by
Section 20. Section 30's bounds apply otherwise. For the leading axes
with at most one O label use Sections 10 and 21. The arguments at the
secondary scale are unchanged. In particular the midpoint X values on A
would have zero middle by centering if the triangle exhausted A. If O is
the middle, the two endpoints have equal mass and already balance,
precluding a further nonzero X there. If O is an endpoint the two
nonzero X values lie on the same ray, so the extra member is needed and
has distinct X.

With two O labels there is one extra possibility in Section 21. Choose
the larger of the maximal inverse moduli incident to the A and B pairs,
say H on A, diverging. As there the A pair must be ordinary and match a
special F on the scale \(1/(RH^2)\) in w. Let G be the remaining O
label. Use \(L=|w_F-w_G|,\ K=(RL)^{-1/2}=o(H)\). In applying the same
grouping on B, with inverse maximum \(H_B\) diverging, the double match
is impossible as there. But B can now form a midpoint triangle with G
instead of F. In this case put \(J=|z_F-z_G|,\ N=(RJ)^{-1/2}=o(H_B)\).
At the ordinary vertices on B the external w forces are \(O(R+RN^3)\).
Thus their internal z net forces, and also the internal z net force at
G, are \(O((1+N^{3/2})/(R\sqrt{H_B}))=o((1+N)/R)\) by (27). If K
diverged, the FG z force at G would have order \(R^2 N K^3\), dominating
this bound, the \(O(RK^3)\) from A and \(z_G=o(R)\) since
\(RN\to\infty\). This is impossible. Likewise N is bounded. All other
cases in Section 21 work as written, including when both sides use F.
Thus the small coordinates on both pairs are \(O(1/R)\) and the
intermediate-position argument still applies: a label of O inside a
collapsed triangle has a small coordinate \(O(1/R)\) and hence a bounded
product, while a label with an unbounded product forces its partner in O
to have the same leading coordinates, so that this partner is not in a
triangle either.

\subsection*{36. Balanced cells with an exceptional triple}

Suppose \(H=o(R^2)\) and some leading product is nonzero. The graph
argument of Section 8 and all rectangle estimates of Section 30 apply
with the following details. The simple one-match case allows collapse of
the triple, since then it has zero limiting potential and the other
balances still hold. Two adjacent doubles in Section 9 involve no
internal triple. For any other repeated corner use the proof of Section
14 up to the first internal force exceeding its proposed bound. The only
new case is a triple T of total mass \(9/4\) with midpoint cancellation.
It occupies one corner with a singleton on each other corner. For a
proportional grid use Part VI when no column collapses with midpoint
cancellation. Sections 32 to 34 use the absence of a midpoint triple
only for a collapsing column. (When both columns have masses \(1,1/4,1\)
and neither collapses, this can be seen without Part VI. Each column
contributes at most \(4^{2/3}/2<1.27\) by (4), and the rows at most
\(2/2^{1/3}+(1/16)/(1/2)^{1/3}<1.67\). The total is below \(4.21\),
while \(P/M^{1/3}=8.0625/4.5^{1/3}>4.88\).) Otherwise, with \(H=o(R^2)\)
the regular row cubes follow directly from the z equations. The other
column has proportional masses so both triples have masses \(1,1/4,1\)
in corresponding order. Their weighted W mean puts the special W at
zero. The collapsing potential is zero in the limit, by translated w
multiplication. For the other column (4) or Section 20 gives at most
\(4^{2/3}/2\). This and the three row binaries suffice as at the end of
Section 38.

Denote the maximal inverse moduli on the vertical and horizontal links
from T by N,K respectively, raised to 1 if smaller. As in Section 14 the
exterior forces in w,z are respectively \(O(RN^3),O(RK^3)\). Suppose
some internal w force exceeds the first order, or similarly for z. The
internal gaps are each of one order in their respective column by the
cancellation argument of Section 6. Unless the cancellation is a
midpoint, the proof in Section 14 already gives a contradiction. Write
the differences to the special middle in T as \[
 z_\pm-z_0=j(\pm1+u),\qquad w_\pm-w_0=l(\pm1+v)
\] with \(u,v\to0\). The signs of the distances are those for
cancellation. Put \(\mu=|jl|^{-1/2}\), \(J=R|j|,\ L=R|l|\),
\(a=JN^3,\ b=LK^3\) in this section only. Then \[
 a=o(\mu),\qquad b=o(\mu).
\] To verify this, the individual internal w forces have order
\(\mu/|j|\) and z forces \(\mu/|l|\). Their nets are of strictly smaller
order in \textbf{both} columns by the midpoint. For N divergent, at an
endpoint of a maximal vertical link its exterior w force has order
\(RN^3\), with no other comparable exterior term. For N bounded, if all
internal net w forces were \(o(R)\), each label would need an order-R
exterior w force from the vertical singleton. Then all vertical
distances would be bounded, giving \(J=O(1)\) and \(a=O(1)\), while
\(\mu\to\infty\) since \(|l|=o(R)\). Otherwise one internal net is at
least of order R and again \(a=o(\mu)\). The same reasoning works for K.
In particular \(\mu\) diverges, also directly since one of the two
individual force orders exceeds R and \(|l|,|j|=o(R)\).

The internal potential G of T is, up to the common choice of sign, \[
 G=(jl)^{-1/2}\left(\frac12-\frac14
 \sum_{\pm} ((1\pm u)(1\pm v))^{-1/2}\right),
\] with analytic powers equal to 1 at zero. The quadratic term in
parentheses is \(-(3u^2+2uv+3v^2)/16\) and has invertible Hessian.
Partial derivatives \(G_u,G_v\) are \(O(a),O(b)\) by the net force
bounds, multiplying respectively by j,l. Thus \(|u|+|v|=O((a+b)/\mu)\)
by the linear part of the gradient and \(G=o(a+b)\).

We claim \(G=o(\max(N,K))\). If N diverges, two or more vertical
distances must have inverse modulus of order N by the vertical singleton
equation. Thus \(J=O(N^{-2})\) by the gap formula, so \(a=O(N)\), and
likewise if K diverges. Consequently the only further case, up to
exchange, is \(b\gg\max(N,K)\) with K bounded and \(L=b\to\infty\), and
\(a=O(b)\). If N is bounded and \(J\) also diverges, the w and z orders
assumed excessive imply this is a case of two single links, as detailed
next.

If \(J,L\to\infty\), each singleton has exactly one bounded link to T,
by the gaps and its large-coordinate equation. The net internal w forces
at the two unlinked vertices are asymptotic to the same nonzero leading
w position, and the third balances them with the mass weights. Now
\(G=\sum m_i(z_i-z_0)F_i^w\) over T, writing \(F_i^w\) for its internal
w net force. Since \(G=o(a+b)\), when \(a\gtrsim b\) the vertically
linked vertex must be the middle. Otherwise \(G\) has a nonzero leading
term of order a from the two opposite z displacements and the different
endpoint forces. Similarly when \(b\gtrsim a\) the horizontal link is to
the middle.

For a more precise comparison suppose \(b\gg a\) and \(b\gg\max(N,K)\),
so \(L\to\infty\). The same virial argument shows the horizontal link is
to the middle. The two endpoint z nets are asymptotic to the same
nonzero leading z position. Thus \(|G_v|\asymp b\) and \(G_u=o(b)\),
whence \(3u+v=o(b/\mu)\), \(|v|\asymp b/\mu\) and \(vG_v\sim2G\) by the
quadratic term. The internal z virial gives exactly \[
 G=l(F_+^z-F_-^z)-2v G_v.
\] Here \(l(F_+^z-F_-^z)=o(N)\) because the position difference gives
\(O(|jl|)\), horizontal unlinked z forces give \(O(L^{-1/2})\) after
multiplication, and vertical z forces give \(O(N|l|/R)\). In the last
estimate \(N|l|/R=o(1)\) when N is bounded. If N diverges use instead
the following comparison: each vertical z contribution times \(|l|\) is
\(O(N|l|/R)=o(N)\). Thus in either case \(G=o(\max(N,K))\).

It remains to check \(a\asymp b\gg\max(N,K)\), where \(J,L\to\infty\)
and both links are to the middle. Now G is bounded by constancy of V. In
the preceding two virial identities the force differences times the gaps
are \(o(1)\) since N and K are bounded. Thus
\(uG_u=-G/2+o(1),\ vG_v=-G/2+o(1)\). Taylor's formula alone could have
an isotropic quadratic term, so we use a derivative. Let dots denote
logarithmic differentiation in the uniformizer and write d for the
common order of j,l. Orders are orders of vanishing here, negative for
poles. In differentiating G the contributions from the factors j,l with
u,v fixed give \(-dG+o(1)\). The other terms may equivalently be
computed by differentiating the two endpoint displacement sums
\(ju,lv\). In fact \(G_u=-j(F_+^w+F_-^w)/2,\ G_v=-l(F_+^z+F_-^z)/2\).
The sums of forces have order R and nonzero leading values. Hence
\(u,v\) have order at least that of \(1/(R|j|)\) by the two bounded
products. If G tends to a nonzero value, both u,v have exactly this
order, say e. Consequently \(\dot G=-(d+e)G+o(1)\), impossible since
\(d+e\) is the positive pole order of the leading position scale. This
proves the claim.

If either link maximum diverges, we must justify that possible divergent
link potentials cannot cancel each other. For a divergent N, all three
vertical distances have inverse modulus comparable to N, since two do
and \(J=O(N^{-2})\). The limiting ratio of the signed inverse cubes at
the two endpoints is 1. Indeed the w virial about the middle bounds the
difference of the two vertical contributions after multiplication by j.
If \(J\asymp N^{-2}\), use \(G=o(\max(N,K))\) when N is the larger
maximum, and the \(u=o(1)\) error. If \(J=o(N^{-2})\) all three squared
distances already agree to leading order, making cancellation in the
singleton equation impossible since no signing of \(1,1,1/4\) has zero
sum. Thus take N the larger divergent maximum. At \(J\asymp N^{-2}\) the
two endpoint squares are different and their average is the middle
square to leading order by the midpoint in z. With equal inverse cubes
at the two endpoints the inverse cube at the middle has modulus
\(2^{3/2}\) times that at an endpoint. It cannot cancel their sum after
multiplication by \(1/4\). This excludes divergence.

For bounded N,K, G tends to zero. The vertical side with one bounded
link satisfies the aggregate bound as usual. If at least two distances
stay bounded all three do. When \(J=o(1)\) the three limiting squares
agree, and the side behaves as a single signed mass of modulus at most
\(9/4\) in both the force and potential. More explicitly if \(U_i\) are
the three limiting inverse distances, then \[
 |\sum m_i U_i|\le(9/4)^{2/3}|\sum m_i U_i^3|^{1/3}.             \tag{36}
\] This is exactly the aggregate estimate after using the singleton
equation. When \(J\asymp1\) the two endpoint inverse cubes agree by the
same w virial as above. Their inverses have ratio a primitive cube root
of unity since the squares differ. The two inverses summed thus have
modulus \(|U_+|\), and \(|U_0|=\sqrt2 |U_+|\). Inequality (36) follows
even by the triangle inequalities, since
\(1+\sqrt2/4<(9/4)^{2/3}(2-2^{3/2}/4)^{1/3}\). The horizontal side works
identically. This completes the rectangle estimates.

\subsection*{37. Active groups and five in the main class}

Take \(H\gtrsim R^2\) and some nonzero leading product. The
classification in Section 22 still works. When there is no duplicate
active cell, a group of size at least four with distinct opposite values
is covered by Section 7 with the bounds of Section 29. Section 7 never
uses (3), so a possible midpoint cancellation does not matter there. For
active triples all noncollinear, use Section 6 with those same bounds
and the grid estimates of Part VI. If a proportional grid has a
collinear active triple, treat it below by the midpoint analysis,
\textbf{without} using the Part VI noncancellation argument. A duplicate
in an active group still requires an entire triple in the cell with a
midpoint by Sections 6 and 22. Thus we need just the cases of Sections
23--25.

For five in the main Z class let its mass be L and the outsider F have
mass f.~Replace \(4+t\) by \(L/f\) in the ratio \(Z_F/C= -L/f\). The
obstruction to a main member i being fully supplied by F alone in its z
equation is that F supplies \(LC/m_i\) instead of C after division by D.
This follows by mass multiplication in F's z row. A sole link to F has
too little potential by Section 29.

The preliminary observation on a singular link in Section 23 works
without change: whenever the three links are at maximal divergent order,
the triple is a midpoint, and the main potential is negligible on that
order, the three equations there contradict each other. Here and below
the midpoint weights in this calculation are always \(1,1,1/4\). In the
one- and two-zero cases of that section the proof still applies. For
precision, when \(n=2\) and U is the midpoint triangle the main values
in the units used there are \(0,1,2,0,-(2+1/4)/m\) with m the last mass
by centering. The only required properties of that last value are its
nonzero magnitude and distinction from all the others. When both extras
are far they still cannot both duplicate one U value: with a zero in U,
either the zero is the midpoint and the two identical extras must be
zero too, or the U values lie on one ray from zero and centering is
impossible. With the zero outside U the two extras cannot both
duplicate. Thus the force arguments of Section 23 apply, with the
sole-link replacement just given.

For three at W zero, write T for the three, P,Q for the other two. The
argument of Section 23 through the three regular links is unchanged with
the following qualifications.

\begin{itemize}
\tightlist
\item
  The W's at P,Q have negative ratio by centering. In the case without a
  duplicate in the active group, they are both ordinary since they are
  the endpoints of U. When two links from F are bounded with inverse
  moduli of maximal order, the cancellation forced within T in Section
  23 still requires both forces to cancel, hence a midpoint, but we do
  not yet specify its middle. Exactly two bounded links cannot occur.
  Two members of T linked to F would have w gap \(O(1/R)\) and z gap
  \(o(1/R)\), so with z gap \(O(s)\) the mutual z forces are
  \(\gtrsim s^{-1/2}R^{3/2}\). This exceeds the exterior term \(N/R\) of
  P and Q by a factor of order \(R^3\), whatever N is, and it exceeds
  the other exterior terms as in Section 23; as there, only the two
  extra members of T need this bound, and the third member must join
  them on the same scale to cancel. Cancellation in both columns then
  forces the masses \(1,1/4,1\) with the member of mass \(1/4\) in the
  middle.
\item
  In the duplicate case T itself is that midpoint. The assertion of
  small z span uses only \(C\ne0\) and the absence of W matches for the
  possible fifth member.
\end{itemize}

Thus either a contradiction has been reached or all three F links to T
have regular limits, T has midpoint relations and the main potential
tends to zero. If all three limiting squares agree then (36) holds,
giving potential modulus at most
\(f(9/4)^{2/3}(L/M)^{1/3}<P_{\rm all}/M^{1/3}\), where \(P_{\rm all}\)
is the six-body pair sum and we used \(L>9/4\). We assume now distinct
limiting endpoint squares, so the w gaps within T have order \(1/R\).

\textbf{The two nonzero W labels must be ordinary.} This is already
known in the case without a duplicate. In the duplicate case the T z
gaps have one order j with \(j=O(\delta)\), \(\delta=1/(RH^2)\). If
\(j=o(\delta)\) then at the active scale the three T members are at the
same z position. At a P or Q vertex in the active group the three
leading w interactions with T use the same distance up to signs, with
effective signed mass of modulus at least \(1/4\). Thus both P and Q
must be in the group to allow cancellation. Write a,b for their masses,
and u for their distance, v and l for the common distances up to sign
from P and Q to T, respectively, in units of a common inverse-H scale
and using limiting values. Then \[
 (a+b)/u^3+c_P/v^3=(a+b)/u^3+c_Q/l^3=0,\quad
 u^2=(a+b)(v^2/b+l^2/a)
\] by w cancellation and z closure. Here \(c_P,c_Q\) are the two
effective signed masses. The two terms on dividing the last equation by
\(u^2\) have positive real cubes and sum 1, so are positive. Thus \[
 1\ge(a+b)^{1/3}4^{-2/3}(1/a+1/b)\ge1
\] by \(a+b\le2\) and \(ab\le(a+b)^2/4\). Equality needs \(a=b=1\).

Suppose instead \(j\asymp\delta\). The internal z nets at T are
\(O(H/R)\) by the exterior interactions. Its individual z forces are of
order \(R^2 H\) by (9), since its w gaps have order \(1/R\). Thus the
relative error is \(O(R^{-3})\). By the proof of (27), with columns
exchanged and with the actual T gap scales, the internal w nets are at
most \(O(R^{-3/2})\) times their individual order \(R^2 H^3\). This is
\(o(RH^3)\). Hence at each T member the interactions of order \(RH^3\)
with P,Q must cancel separately, so both P,Q are in the group. By their
opposite mass-weighted W values the cubes of the two distances from each
T member to P,Q agree to leading order.

On the translated z scale of the active group, the three T positions are
distinct and collinear. They have constant ratio of distances in this
\textbf{z plane} to the two P,Q positions, since the moduli of their two
products with the large w gaps agree. This ratio can only be 1, since
otherwise the locus is a circle by squaring. Thus the W moduli at P,Q
agree, giving \(a=b\). Set the P,Q z values to \(1,-1\) by an affine
change, their W values to \(1,-1\) by scaling. At each T position z the
number \((1-z)/(1+z)\) is a cube root of unity by equality of the cubes
of the distances. Thus the T positions are \(0,\pm\mathrm i\sqrt3\),
with special middle. In common units the squared distances from P to Q
and to these T positions are \(4,1,1\pm\mathrm i\sqrt3\). The last two
inverse cubes are purely imaginary. Real parts in the leading P w
cancellation therefore need \(2b/8=1/4\), proving \(a=b=1\) again.

This leaves a possible pole only at ordinary labels P,Q. We will use
that fact after the other cases.

\subsection*{38. The remaining main classes}

\textbf{Four in the main class.} In Section 24 with an active duplicate
T and distinct outsider W's, there is now one more possibility to check.
When the two outsider Z's agree they can both have W matches, one to P
and the other to T. Denote these outsiders by K and J respectively.
Their mutual distance and the KP link are regular by the two independent
directions at K and the nonzero leading coordinates. Their mutual cube
tends to the sum of their masses by the w equations. Indeed, J to T w
forces are \(O(H/R)\) a priori, but we first show that their inverse
distances are bounded.

The whole main potential tends to zero by multiplying the w equations
with z differences of size \(O(\delta)\), since even \(O(R+H/R)\)
suffices. If any JT distance vanishes at least two vanish comparably by
J's z row. All three do then by the common order of the T w gaps. The
singular-link contradiction of Section 23 applies with J as the exterior
vertex since all other potentials are bounded. Hence all these inverse
distances are bounded, proving the assertion about the mutual cube. At
least one JT link is regular by J's z equation.

Only the case with three regular links and different limiting squares
needs discussion. Indeed one regular link, or all three squares equal,
obeys the aggregate side bound by (36). The four cells have a rank-one
mass matrix by (8) since there are just two values in each projection
and the weighted product sum vanishes. Thus Section 30 applies with the
other three sides ordinary binary balances. If the limiting squares
differ then the T w gaps have order \(1/R\). The T z gaps must have
order \(\delta\), since with smaller gaps the w forces at P cannot
cancel by the nonzero effective signed mass. But then the same
application of (27) as in Section 37 gives internal T w nets
\(o(RH^3)\), impossible with just P to supply the order \(RH^3\) forces.

For an active duplicate with equal outsider W's the only change in
Section 24 is that P may itself be special when the outsiders match it.
In that case collapse of the horizontal triangle would require ordinary
outsiders. Their internal z nets are \(O(R)\) by their equations. The
transposed (27) then gives w nets \(o(R)\), impossible since the common
W here is nonzero.

For U and an extra B the arguments in Section 24 use only the general
two-outsider bounds of Section 29, the midpoint, and positive masses,
except at the very end. There the duplicated E is still an ordinary
endpoint but B could be special. In the last maximal horizontal triangle
the middle could therefore be B. We rule this out. Both outsiders must
be ordinary and have opposite Z values. Let L be the maximal inverse
there as in Section 24, and \(N=(R|w_B-w_E|)^{-1/2}=o(L)\). The exterior
z forces at the two outsiders are \(O(R+RN^3)\). Thus (27) gives
internal w nets \(O((1+N^{3/2})/(R\sqrt L))=o((1+N)/R)\). To supply the
common nonzero W they need \(N\gtrsim R^2\) from E, and the two w forces
from E must have the same leading value. This is impossible since their
z gaps are opposite to leading order and their w gaps asymptotically
equal, giving leading force ratio purely imaginary.

\textbf{Three in the main class.} In Section 25 with \(C\ne0\), if a
vertical distance among outsiders vanishes all three must vanish and
cancel in w. The W values are those of U, so a midpoint is necessary
with the same ordered masses. Thus both columns are midpoint triangles.
The matched inverses are bounded from the U rows, and (27) makes the
outsiders' internal z net forces \(o(R)\) too. Their potential vanishes
by the translated w argument. Each matched link therefore has the
ordinary binary balance by the two z rows. These three contributions
cannot suffice by Section 27.

Otherwise the matching links are again binaries. Adding their z rows
with mass factors gives each outsider Z as minus C times the ratio of
its U partner mass to its own. If the three outsider Z's are equal then
the masses are proportional, hence identical to those of U since these
include both extremes. The regular outsider column has W values opposite
and zero, and (4) bounds its potential. In detail its contribution is at
most \(4^{2/3}/2\) and the three binary contributions at most
\(3/2^{1/3}\). The lower bound in (2) here is \(8.0625/(4.5)^{1/3}\),
which is larger. If the Z values are not all equal, one outsider is a
singleton with W zero. The other two must be a binary in their w rows
and have opposite nonzero W's. Thus the zero is the midpoint, and the
other two outsiders have equal mass by their matched Z ratios. The four
binary links suffice for a contradiction. For example normalize total
mass to one. Every binary mass sum is at most \(2/3\), and their total
mass sums add to at most \(1+2/(2+2.25+.25)\) since the extra binary is
between two outsiders. For mass ratio at most 4 a binary contributes at
most \((2/3)^{2/3}/4<.191\) times its mass sum. Their potential is thus
less than \(.191\cdot13/9<.28\), contradicting Part V's lower bound.

When \(C=0\) use the same proof as Section 25 with mass weights in the
sums. In particular if just two outsider Z's agree, the collinear
cancellation would have to be a midpoint with ordinary endpoints. But
the mass-weighted Z sum has one endpoint repeated, so cannot vanish for
opposite ordinary endpoints. This finishes the main classes.

\textbf{Final comparison.} At every remaining pole the only unbounded
individual products belong to the two ordinary members P,Q of Section
37. Indeed \(w_F=O(1/R)\) by its own row and all three matched w gaps
have order \(1/R\). Thus every special product is constant on the entire
curve. Take such a pole and let 0 be the special member in T, with
\(h=z_0 w_0\ge0\) by the physical point. We have
\(L=4.25,\ .25\le f\le1,\ M=L+f\). The F w row gives
\(\lim (z_F-z_0)w_F=V/f\), exactly as in Section 26 but with f in the
potential. Also \((Z_F-C)/C=-M/f\). Thus for the limiting distances from
F to T, \[
 r_0^2=V/f+Mh/f,\quad
 r_1^2+r_2^2=2r_0^2,\quad
 r_1^{-3}+r_2^{-3}+r_0^{-3}/4=L/M .
\] Here \(V\ge(7+4.25 f)/M^{1/3}>4\). Hence the same argument as Section
26 gives two inverse moduli below .5, including the special one, and the
third below 1.1. They cannot give \(V>4\) even at \(f=1\). This rules
out the last pole and proves the theorem by Sections 27--28 and 11. The
assertion about a strictly larger factor follows from the compactness of
the closed region with minimum normalized to one.

\section*{Part VIII. A condition on just three masses}

\textbf{Theorem.} Let \(a\ge b\) be the two largest masses and c the
smallest among six positive masses. Assume \[
             \frac1{\sqrt a}+\frac1{\sqrt b}>\frac1{\sqrt c}.       \tag{37}
\] Then the number of planar central configurations is finite, with
complex isolation at every physical solution and the open-neighborhood
consequence. The strict inequality here excludes a local cancellation.
Part VII handles equality when \(a=b\), and Part IX treats equality when
\(a>b\).

For example, this includes \textbf{every} mass list with minimum 1,
maximum 9 and second largest below \(9/4\), with no relations imposed on
the remaining masses besides their size. Also the maximum can be 5 with
second largest up to 3 inclusive. The condition is exactly the strict
inequality that rules out all the collinear cancellations in (3) by
magnitudes. The other estimates do not follow from noncollinearity and
are checked below.

Use minimum 1 and write T for the largest mass. By Part VII it suffices
to take \[
 T>4,\qquad \text{all other masses in }[1,Q],\qquad
 Q=T/(\sqrt T-1)^2<4 .
\] Call the largest mass the maximum. When the endpoints have masses
\(a,b\) and a putative interior label has mass c, collinear cancellation
would require \[
 1=(c/a)^{2/3}x^{-1/3}+(c/b)^{2/3}(1-x)^{-1/3}
 \ge c^{2/3}(1/\sqrt a+1/\sqrt b)^{4/3}>1
\] for some \(0<x<1\), by the same positive-root argument as in Part V
and differentiation. All qualitative triangle arguments of that part
thus hold.

\subsection*{39. Fixed radii}

First, for any three positive weights the projected collinear bound of
Section 3 is at most \(1.4 P_3/N^{1/3}\) where \(P_3\) is their pair sum
and N their sum. Indeed use \(h=1\) and divide by \(P_3/N^{1/3}\). With
\(u=c/b\) an upper bound is \[
 \frac{1+4u}{1+u}
 \left(\frac{1+u/4}{1+2u}\right)^{2/3}<1.4.
\] The maximum is at \((11+3\sqrt{385})/76\) by differentiation. For
independent columns the three inverse cubes all equal \(1/N\), so every
squared distance has modulus \(N^{2/3}\) and the group inertia is at
most \(P_3N^{2/3}/N=P_3/N^{1/3}\), which also satisfies this estimate.

For two triples let L be the mass of the triple containing T and N that
of the other. For their pair sums A,B, respectively, one has
\(A+B<1.7LN\). If \(T\le9\) then \(L\le T+2Q\le13.5\) by convexity of
\(T+2Q\) (or use \(\sqrt T\) as variable). Also \(N\le12,L\ge6\). Thus
\(L/N\in[1/2,4.5]\) and use \((A+B)/(LN)\le (L/N+N/L)/3\). For \(T\ge9\)
use \(L\ge11,\ 3\le N\le6.75\) and \(A\le4.5 L\) so the ratio is at most
\(4.5/N+N/33<1.7\). Consequently \[
 M^{1/3} I\le1.4(A+B+AN/(3L)+BL/(3N))<A+B+LN
\] since \(.4(1.7)+1.4(2/9)<1\). The same comparison with factor one for
three separate binaries is immediate by applying the combination
inequality of Section 30 twice.

For fixed radii with a center, when the five noncentral radii agree each
noncentral mass is at most \(N/2\) by physical centering. Hence
\(P_0\ge N^2/4\) in Section 3's notation and
\(P_0^{3/2}/N^2\ge N/8>a/4\) for a binary endpoint mass a. For partition
\(2+1+2\) let the binary masses be \(a,a,b,b\) and put \(d=a+b\). Since
\(P_0\ge Nd/2\) and \(N\ge2d\), we have
\(P_0^{3/2}/N^2>(a^2+b^2)/(2N)\). But Jensen for the concave \(2/3\)
power bounds \(I/N\) by \((e+(a^2+b^2)/(2N))^{2/3}\) using the radius
formulas in Section 3. This contradicts the separate physical Jensen
bounds there.

Consider now the graph after (24), without a center. The arguments of
Sections 27--28 need changes only with four or five participants. With
four equal participants, if \(p=q=1\) in Section 28 a fixed label would
have to match them. The other fixed label is on the opposite ray by
centering. The fixed label is real there, so the collision point is
\((1,1)\) in both columns. All three coinciding labels have the same
radius. At that collision all three distances must vanish comparably by
cancellation, since \(w=1/z\) in the local units and both gaps are
therefore comparable on each edge; to leading order the w gap is minus
the z gap on all three edges. Both forces cancel to leading order. That
requires proportional gaps in (3), impossible by noncollinearity and
Section 2. This replaces the disk bound there.

With five participants, use Section 27's normalization, \(k\) copies of
1 and \(5-k\) of b on the component, and remaining mass m. If \(b>4\)
then the maximum is unique, so four masses on the component are 1. By
(5) the maximum has physical radius \(h=(1+b)^{-2/3}\) and the four
leaves radius \(s=bh\). At each leaf the maximum alone contributes at
least s in the outward radial force equation. Indeed
\(b(s-hv)/(s^2+h^2-2shv)^{3/2}\) increases in the cosine v of the angle,
with value s at \(-1\). Each other leaf adds strictly positively. Thus
the remaining body has projection greater than s along every leaf
direction. The four leaves and that body then have a mass moment along
that body's direction greater than \(ms\) and also, using its radius R,
greater than \(4s^2/R+mR\). To see directly that this contradicts the
maximum's moment s, one needs \(m\) bounded below in the present
normalization. In fact before normalizing the leaves all masses other
than T are at most Q, and the leaves have mass at most Q. Hence
\(m\ge1/4\). The last expression is at least \(4s\sqrt m\ge2s\).

Now let \(b\le4\). If \(k=4\) and \(b>1\), the four leaves of mass 1
cannot be the unique largest mass, so as above \(m\ge1/4\), and the
first argument for five participants in Section 27 applies for every m.
There remain the cases \(k\le3\) or \(b=1\).

If \(m\le4\) use (28), whose proof allows all \(0<m\le4\). If \(m\ge4\),
physical centering gives \(mR\le5b\) with R now in the scaled units of
(28), since each participating mass times its scaled radius is b. With
\(J=b(kb+5-k)\), \[
 \frac{m+2}{(S+m)^{1/3}}
 \le\frac{P}{S(S+m)^{1/3}}\le
 \frac{b}{(1+b)^{4/3}}\left(\frac{J}{bS}+\frac{25 b}{m S}\right).
\] The first inequality uses that the other four masses within the
component sum to at least four at each vertex, and the second uses (2)
and the five known radii. The left side is at least \(6/24^{1/3}>2.08\)
since \(S\le20\). On the right \(b/(1+b)^{4/3}\le.473\). For \(k\le2\)
one has \(J\le bS\) and \(S\ge2b\), so the right side is at most
\(.473(1+25/8)<1.96\). For \(k=3\), \(J/(bS)=(3b+2)/(3+2b)\le14/11\) and
\(b/S\le4/11\), so it is at most \(.473(14/11+25/11)<1.68\). For \(b=1\)
take \(k=1\). All are impossible. This completes the fixed-radii
changes.

\subsection*{40. Two parallel or transverse active triples}

The following coefficient verifications are in cone\_links.py, using the
same univariate test as Section 33.

\textbf{Parallel.} In the notation of Section 29 we prove
\(X_i^2Y_i\le2.25\). When \(u=c/b\in[1,4]\) as there, put \(v=a/(b+c)\).
The formula gives an upper bound \[
 \frac{.463(1+2v)+63.1v^3}{(1+v)^5}\le2.25,
\] since the two increasing functions of u used in Section 29, before
the maximization in a, attain their maximum at 4. The polynomial
inequality follows by the coefficient test on \([0,2]\) and positive
coefficients in \(v-2\) thereafter. When \(u>4\) put \(v=a/b\) instead.
Then \(v\le q=u/(\sqrt u-1)^2\) since c is T and \(u\le T\). Use
\((1+4^{-2/3})^3<2.75\). It suffices to bound \[
 (1+u^2)^2\frac{u+1+2v+5.5v^3}{(u+1+v)^5}
\] by 2.25. For \(v\le1\) the terms without \(5.5v^3\) give at most one
and the remainder at most \(5.5/(1+u)\). For \(1\le v\le q\le4\) the
expression increases in v, since \(-3(u+1)-8v+16.5(u+1)v^2-11v^3>0\). At
q substitute \(u=(2+x)^2\). After clearing the denominator and
multiplying by \((1+x)^{10}\) the difference numerator has positive
coefficients.

Finally \(P/(LN)>1.32\) here. Orient L to include T. For \(T\le12\) the
within-L pair sum divided by \(L^2\) is at least
\((2T+1)/(T+2)^2\ge25/196\) by the three-weight bound of Section 31,
while the corresponding fraction for N is at least \(1/4\). Use AM-GM.
For \(T\ge12\) we have \(Q<2\), so \[
 P/(LN)\ge1+(2T+1)/(6(T+2))+3/(4(T+4))>1.32 .
\] Indeed \(A/L\ge(2T+1)/(T+2)\) for the pair sum A of that triple, by
increasing the two small masses from 1. Now \(2.25^{1/3}<1.32\) finishes
this case.

\textbf{An improved gap estimate.} In (3) take the gap ratio
\(v=p_l/p_k\), using k,l for masses as in Section 29 and the third mass
e. For \(l\le4\) we have
\[                         |v|\le6 k^2/l^{1/3}.                  \tag{38} \]
To prove this, divide the equation for the three d cubes by their common
factor. The three quantities \(1/k^2,1/(l^2v),-1/(e^2(1+v))\) have sum
cubed equal to 27 times their product, by the zero sum of d. Multiply
each by v. Put \(R=|v|/k^2,\ u=l^{-2},w=e^{-2}\). If \(R\ge6/l^{1/3}\)
we obtain \[
 R\le |u-w|+\frac w{R-1}+
              3(R^2 u w/(R-1))^{1/3}
 \le 1-u+\frac1{R-1}+3(R^2u/(R-1))^{1/3}.
\] The first step uses \(|v|\ge R\), and the second maximizes at \(w=1\)
by differentiation (even below \(w=u\) the last term has derivative
greater than one). Divided by R this right side decreases. At \(R=6/x\),
\(x=l^{1/3}\in[1,1.59]\), it is already too small. Check positivity of
\(H=R-1+x^{-6}-1/(R-1)\) and \(H^3-27R^2 x^{-6}/(R-1)\) after clearing
denominators. This proves (38).

\textbf{Transverse.} Use exactly the notation and ordering of the deltas
in Section 29. We need the bound \[
 f\left(j^{2/3}U^{1/3}+l^{2/3}V_*^{1/3}\right)<P,\qquad
 U=M|1+1/\delta_x|,\quad V_*=M|1+1/\delta_y|.
\] Here \(U\le M-l-f+6k^3/l^{1/3}\) by (38) if \(l\le4\), and the
swapped bound applies for \(V_*\) when \(j\le4\).

If \(f=T\ge49/9\), write \(S=i+j+k+l+e\), B for the pair sum of these
five. Put \(x=(\sqrt f/(\sqrt f-1))^{1/3}\) and \(d=2.1+1.8(x^3-1)\). By
AM-GM it suffices to check \[
 [3(S+B/f)-2d(j+l)]d^2>
 2S-j-l+6(i^3/j^{1/3}+k^3/l^{1/3}).
\] The difference increases in e and is separately concave in the other
four variables. Take \(e=1\) and each of \(i,j,k,l\) at 1 or \(x^6\).
With \(1/f=(x^3-1)^2/x^6\) these univariate comparisons pass on
\([1,1.206]\) after multiplication by \(x^6\), covering \(x^3\le7/4\).

In all remaining cases \(f\le49/9\). The bound \(|\arg v|\le\pi/6\) of
Section 29 also holds when f is T, since it needs only
\(f/(2(j+f))<1/2\). If \(|\delta_x|\ge1/2\) we have
\(U\le3M,\ V_*\le1.75M\) since \(f/M\le(49/9)/(5+49/9)\). Use \[
 3P/f>2d j+2h l+3M/d^2+1.75M/h^2,\quad d=2.3,\ h=2.2.
\] For verification (thin.py) set \(i=k=e=1\) by monotonicity. For
\(f=T\) take \(f=49/9\) and \(j,l\in[1,4]\). For \(f\ne T\) take \(f=4\)
and \(j,l\ge1\) (both slopes of the difference are positive starting at
1). The corner differences are positive in both cases.

Otherwise \(V_*\le(1+f/(2M))M\). If \(i,j\le4\), the argument of Section
29 gives \(i,j>3\) (for the lower modulus estimate there, e can be
arbitrarily large). If \(4<j\le6\) it still gives \(i>2\). In detail, f
is then at most four and the disk bound gives \(|\arg v|\le
\arcsin(1/4)<.26\). The ratio moduli are at least \(6^{-2/3}\). The ray
exclusion still works with angle \(.26/3\) in place of \(\pi/18\), since
\(6^{-2/3}\sin(2\pi/9)/(1+6^{-2/3})>\tan(.26/3)\). The real sum bound
with cosines of \(.26/3,.26/2\) exceeds one at \(i=2,j=6\).

The following short list verifies the AM-GM inequality \[
 3P/f>2dj+2(1.7)l+
 (M-l-f+6k^3)/d^2+gM/(1.7)^2.                                  \tag{39}
\] For \(l>4\) use the gap bound of Section 5 in place of (38). In fact
\(1+k^2(e^{-2/3}+l^{-2/3})^3\le 6k^2\) here. In all lines take e and i
at their lower bounds by monotonicity and f at its upper bound. Use
\(e=1\). The entries g bound \(1+f/(2M)\) using \(M\ge5+f\).
\textsubscript{}\textasciitilde{} maximum i min j k l f max d g f 3
{[}3,4{]} {[}1,4{]} {[}1,4{]} 49/9 4 1.27 i 4 {[}1,4{]} {[}1,4{]}
{[}1,4{]} 4 4 1.23 k,l or e 3 {[}3,4{]} {[}1,5.61{]} {[}1,4{]} 4 5 1.23
j up to 6 2 {[}4,6{]} {[}1,4{]} {[}1,4{]} 4 4 1.23 j above 6 1
{[}6,infty) {[}1,2.86{]} {[}1,2.86{]} 2.86 2.5 1.23
\textsubscript{}\textasciitilde{} In the third line if l is the maximum
extend its interval to \([1,5.61]\). These limits use \(Q>3\) forcing
\(T<5.61\) in that line and \(Q<2.86\) when \(T>6\). In (39) use
separate concavity in j,k,l and substitute the endpoints. In the last
line the slope in j is positive. This verifies all transverse cases.

\subsection*{41. Larger groups, rectangles and axes}

For the single-link comparisons of Section 7 with sole outsider mass b,
the cubed inverse has modulus \(L/((b+L)e)\) for opposite mass e in a
class of mass L. Thus the potential times \((b+L)^{1/3}\) is at most
\(bL\). This also handles the sole attachment BE by dropping the other
outsider mass for the lower bound, which only weakens it by (2). For
three links with two outsiders, use the bounds in Section 29. When
\(L>24\) the term \((a+b)L/12\) is absorbed by the within-L pair sum, at
least \(3L-6\) since all four masses are at least one and now
\(a+b\le8\).

\textbf{The remaining projection of Section 7.} Use the full projected
variance as in Section 13. Write a,b for the two outsider masses, L for
the four-label total, e for the attached member of that four. For the
pair sum use \[                  P\ge P'=ab+(a+b)L+3L-6 . \] If the
large-gap extreme (index i of Section 7) has weight L, Section 39's
triple bound applies with factor \((e/L)^{2/3}\), so it suffices to show
\[
 1.4(e/L)^{2/3}<1+(3L-6)/(ab+(a+b)L).
\] For \(e\le4\) use \(e/L\le4/7\). Otherwise \(e=T\). For \(4<T\le9\)
put \(x=e/L\le.75\). The fraction on the right is at least
\(3e/(8L+16)\ge.29x\) since \(L\ge7\), and \(1.4x^{2/3}<1+.29x\) on this
interval. For \(T\ge9\) use \(a,b\le2.25\) so the fraction is at least
\(.5x\) using \(L\ge12\). This also suffices.

Otherwise orient so a is at the large-gap extreme. When L is the far end
take \(h=1\) in the projection formula with the force factor e in place
of L. This works by the monotonicity proof of Section 3 since reducing
the coefficient of \(1/(1+h)^2\) in the numerator only reduces that
negative logarithmic derivative in magnitude. When L is the middle use
Section 3 with all weights first, reducing the inside of the power by a
factor at most \((L+b-3)/(L+b)\) from the actual force coefficients.
Thus it suffices respectively to prove \(N(R/D)^{2/3}<P'\) for
\textsubscript{}\textasciitilde{} N R D far a(b+4L)+bL 4b+L-3 4(b+2L)
middle a(4b+L)+bL (4L+b)(L+b-3) 4(L+2b)(L+b)
\textsubscript{}\textasciitilde{} Here are the exact polynomial details
(cone\_projection.py). The comparison is linear in a and holds at zero.
For bounded a take just its upper value. Write \(a=A/x\),
\(b=B/y,L=C/z\). Multiply N and \(P'\) by \(xyz\), R and D by \(yz\) in
the far case and \((yz)^2\) in the middle case, then expand
\((P')^3D^2-N^3R^2\) with these cleared quantities. For the last line of
the next table retain just the coefficients of a in N and \(P'\) before
cubing and use \(x=1\). This tests the slope. Use the listed
substitutions with \(s,t,v\ge0\). \textsubscript{}\textasciitilde{} case
a b L min nonzero far 4 (1+16t)/(1+t) 4+v 27855 far (2+s)\^{}2
((1+s)\textsuperscript{2+(2+s)}2 t)/((1+s)\^{}2(1+t)) 4+v 80 far 2 1+t
4+v 56 middle 4 1+t 4+v 56 middle 16 (1+4t)/(1+t) (4+16v)/(1+v)
7838836992 middle slope (9+16t)/(9+9t) (36+64v)/(9+9v)
27638093515027123008 \textsubscript{}\textasciitilde{} All coefficients
are nonnegative with positive constant, and the endpoints given by
infinite parameters have positive top coefficients (or follow by the
same finite coefficient test on the endpoint). In the far case the three
lines cover \(a\le4,b\le16\), then \(a=T\), then \(b>16\) which gives
\(a<2\). In the middle case the first line handles \(a\le4\). If
\(4<a\le16\) the remaining masses are at most 4. If \(a>16\) they are at
most \(16/9\). This proves the projection comparison.

\textbf{Rectangles.} Section 30's aggregate side proof applies without
change. In a simple rectangle the two mass ratios between columns and
between rows, taken at least one, are each at most four. Indeed each
occurs on two disjoint pairs, one avoiding T. This observation also
applies to the grid.

In the one-match case keep the notation of Section 30, now with \(M=1\)
locally. Thus \(p\in[.16,.25],\ s/x\le.8\) as before. If the maximum is
not e, \(e\le.8w\) and \(f\ge s/10,\ f\ge p^{3/2}s\). For the latter two
claims it suffices to consider the case where T is one of the two
endpoints adding to s, writing masses temporarily with minimum one. Then
the rank-one rectangle gives \(T\le Q^2\) so \(\sqrt T\le(3+\sqrt5)/2\).
Consequently \(T+Q\le10\) by convexity and the endpoints. The other
endpoint is at most Q and \[
 p^{3/2}s\le (TQ)^{3/2}/(T+Q)^2\le1,
\] where the last inequality is \((1+u^2)^2\ge u(1+u)^2\) for
\(u=\sqrt T-1\). If neither endpoint is T use \(s\le8\) before
normalization. Thus \(e+p^{3/2}s\) is bounded by both \(.8w+p^{3/2}s\)
and \(w-(.1-p^{3/2})s\) when \(p^{3/2}\le.1\), and by w otherwise. Hence
it is at most \((.8+2p^{3/2})w\). The same proof as Section 30 works
since \[           4(.8+2p^{3/2})^2<27p(127/120-p)^2 \] for
\(.16\le p\le.25\); the margin at \(p=1/4\) is exactly \(3/6400\), and
thin.py checks the whole interval.

When e is the maximum use \(e+p^{3/2}s\le w\). If \(y=s/x\le.7\) then in
Section 30 the coefficient \(127/120\) may be raised to 1.17 by direct
substitution. If \(y>.7\), the ratio between endpoints of s is at most
\(4(1-y)/y<12/7\) in either direction by the rectangle mass ratios and
the maximum 4 within the rectangle. Thus \(p>.23\). In the first case
\(27p(1.17-p)^2>4\) on \([.16,.25]\) and in the second
\(27p(127/120-p)^2>4\) on \([.23,.25]\). This finishes the comparison.

\textbf{Axes.} The remaining triple in Section 10 has two endpoints of
total s and a third mass e. The regular bound is (4), and
noncollinearity excludes collapse. First suppose neither endpoint is T.
For the physical lower bound decrease the other three masses to 1 by
(2), writing \(M'=s+e+3\). The bound (4) multiplied by \((M')^{1/3}\) is
at most \[
 s(e+5s/12+1)<se+4s+3e+2
\] by AM-GM and \(s\le8,e\ge1\). This suffices since the endpoint
product is at least \(s-1\).

With T an endpoint, write b for the other endpoint mass. For
\(4<T\le16\) split the first bound of (4) by subadditivity of the
\(2/3\) power. Multiplying by \((M')^{1/3}\) gives at most \[
 Tb+b(e+3)/3+s e^{2/3}(M')^{1/3}
 < Tb+3e+3+s(e+3).
\] The last step uses \(b(e+3)/3<3e+3\), true since \(b\le4\) and
\(e\ge1\). Here \(e^2 M'<(e+3)^3\) follows for \(T\le9\) by \(s\le13\)
and \(e\le4\), and for \(9\le T\le16\) by \(s\le18.25\) and
\(e\le2.25\).

For \(T>16\) this is the only possible radius pole once all other
estimates including the grid are established. As in Section 14 the T
product is bounded at every such pole so is constant, say h. Write u for
the limiting endpoint distance, v for that from T to e. If the
attachments diverge use the ordinary binary bound. Otherwise the same
gap calculation and centering at the physical point give \[
 h=b^2/((T+b)u)+e/v,\quad
 V=Tb u^2/(T+b),\quad V\ge T(1+T/(5Q))h .
\] But \(s(1/b-1/T)\le |u/v|^2\le s^2/(Tb)\) and \(u^3=s+e(u/v)^3\). The
lower bound ensures \(h\ne0\). They imply \[
 \frac V{T h}\le
 \frac{b+e s^2/(T^{3/2}\sqrt b)}
      {e\sqrt{s(1/b-1/T)}-b^2/s}<2.2,
\] since \(Q\le16/9\). For example divide by \(e\sqrt{T/b}\), giving
numerator at most \((16/9)^{3/2}/4+(10/9)^2\) and denominator at least
\(\sqrt{1-1/81}-(16/9)^{5/2}/64\). This contradicts the physical
inequality.

\subsection*{42. The grid under (37)}

We finish by recording the required adjustments to Part VI. These are
only in the upper bounds on size ratios and in the scalar inequalities.
Write \(m=c_1/c_2\) and \(x=\sqrt\rho\). Since the maximum is \(\rho m\)
in minimum-one units, the second largest is at least \(\max(\rho,m)\).
Consequently \[
 1\le\rho,m\le4,\qquad 1/m\ge y=\max\{x^2/(x+1)^2,(x-1)^2\}.
\] Thus the maximum \(h^2\) in Section 31 is replaced by
\(v=((1-y)/(1+y))^2\). All comparisons in Section 32 still hold since
\(P\ge13.5(1-h^2)\) from \(S\le4.5\). Use the following three lines for
the regular columns, allowing either adjacent line at a shared endpoint.
\textsubscript{}\textasciitilde{} rho interval D tau T' r cutoff
{[}1,1.8{]} 1.237+.05(rho-1) .21 1.126 1.5 {[}1.8,3{]}
1.284+.025(rho-1.8) 1/6 1.096 1.5 {[}3,4{]} 1.34 1/6 1.096 1.2
\textsubscript{}\textasciitilde{} Here \(T'\) denotes T of Section 34
rather than the largest mass. Improve \(1+2S/3\) in the row bound to
\(3+.62(S-3)\). Indeed \(a_j\ge1/3\) and
\(u^{5/3}\le1+5(u-1)/3+.62(u-1)^2\) for \(u\ge1/3\) by decreasing second
derivative and checking at \(1/3\).

The total comparison with D and this row bound passes using the same
endpoint calculation as (29)--(30), that is, the test in Section 31 for
both endpoints in S and in \(h^2\). For the physical variance estimate
the same test also gives \(P>13.49\) and \((1+2\rho)(1+1/y)<27\). Since
each normalized mass fraction is at least \(1/((1+2\rho)(1+m))\), we can
take \(B=13.49/36\) as lower bound in (6)'s proof and
\(L=(5/12)(4+2\sqrt{52v_0})\) for variance parameter \(v_0\). This still
gives gain \(>.017\) before taking the \(2/3\) power. Thus the factor
1.01 in (29) is valid.

The no-short-gap bounds are unchanged using D at least 1.237 in the
first line and at least 1.28 in the other two. The short gap
observations through \(|y_C|\ge1\) in Section 34 hold also with
\(\rho\le1.8\) for the first line. Indeed there \(r<.606\) would require
\(\lambda\le2(.21/.79)\sqrt{.21}(1.126)(1+1.8)<.77\), still impossible.

For the individual column comparison in Section 34 take \(W=D+(D-b_0)z\)
with the following choices in the three lines respectively.
\textsubscript{}\textasciitilde{} b\_0 z .45 .80 y - .107 .408 .87 y -
.132 25/36 1.10 y - .237 \textsubscript{}\textasciitilde{} Here
\(0<z\le y^{5/3}\) by minimizing the differences. The margins are small,
the least being about \(.0006\), and thin.py checks these inequalities
exactly. A column above the r cutoff has modulus at most \(b_0 B_*\) in
(30) before its weight. In the second line use also
\(|y_C|^{-2}\le.4/r^2\) and \(C/B_*\ge1/7\) to get
\((1-.6/7)/1.5^2<.408\). For this line alone lower .751 to .739 since
\(T'\le1.096\). The phase check with \(J=1.295+1.8b\) instead of
\(1.302+1.8b\) passes at the same cut .575. Thus 1.842 and 1.681 in the
following comparison can be decreased to 1.835 and 1.665 respectively.
For all three lines compare as in Section 34 with these values of W.

For clarity, cone\_grid.py verifies these total and individual
comparisons with the same Bernstein test. Use the x intervals
\([1,1.342],[1.341,1.619],[1.618,1.733],[1.732,2]\), for lines 1,2,2,3
respectively. In the first two use \(y=x^2/(x+1)^2\), in the others
\(y=(x-1)^2\), both always valid lower bounds. Clear the positive
denominators before checking. This covers the indicated \(\rho\)
intervals.

For the coupled comparison the last line is already included in Section
34. For the first two use \(\kappa=.55\), \(Q=1.8,3\) respectively for
the mass ratio check there, and the targets 1.237 and 1.28 respectively.
Use \(b=r^3/2\) up to \((18/11)^{1/3}\) and \(b=9/11\) from there to
1.5. These still satisfy \(2b\le r^3\) and \((1+b)\kappa\le1\). For
\(r\ge1\) improve the B term to \(B(u+b/r^2)\) before its error term,
and use \(r^2\) in place of .98 in that error since \(|y_B|\ge r\). In
the second alternative for C use \(|y_C|^{-2}\le 2\tau (T')^2/r^2\) in
place of \(1/2\) for \(r\ge1\). With those changes the two coupled phase
checks pass on \([0,1],[1,1.18],[1.178,1.5]\) with cut .55, as verified
in cone\_grid.py. Only the polynomial tests are extended across the
exact switching point. The checks involve only positive denominators on
the indicated intervals.

Thus (30) holds under (37). This completes the noncollinear extension,
using Section 11 for complex isolation and openness.

\section*{Part IX. Unequal endpoints on the equality surface}

\textbf{Theorem.} In (37) one may replace \(>\) by \(\ge\).

Take minimum 1 and equality with largest mass \(T>4\) and second largest
\(Q=T/(\sqrt T-1)^2\). Put \[
 p=T^{-1/2},\qquad q=1-p=Q^{-1/2},\qquad S=T+Q+1.
\] In particular \(0<p<1/2<q\). The argument of Part VIII by
minimization shows that there is just one type of collinear cancellation
in (3). It uses masses \(T,1,Q\) at positions
\[                         q,\ 0,\ -p                              \tag{40} \]
up to translation and nonzero complex dilation. Indeed the two summands
determining the complementary gaps are
\(q^{4/3}x^{-1/3},p^{4/3}(1-x)^{-1/3}\) with x the first gap as fraction
of the endpoint span. Equality forces \(x=q\). Thus the other column has
the very same ratios. No vertex is the weighted center, since \(Tq>Qp\).
Only one label in the entire system can play the first role. Write D for
such a triple when denoting a set of labels here, keeping R for the
modulus of the scale.

The fixed-radii proof of Part VIII applies. In its Section 39 three
coincident labels in the exceptional four-participant calculation
include two equal masses, precluding (40). All size inequalities in Part
VIII are valid with equality in (37) for \(T>4\) whenever the relevant
triangle arguments apply. We give the additional pole analysis.

\subsection*{43. Local estimates}

Estimate (27) applies with (40) in place of a midpoint. The two force
formulas there now have coefficients \(1/Q,1/T\) instead of \(1/4\).
With x the first gap in the large coordinate as above and y the
corresponding fraction in the other, \[
 y=q^{4/3}x^{-1/3}+O(\epsilon),\quad
 1-y=p^{4/3}(1-x)^{-1/3}+O(\epsilon).
\] Their sum has the same double-zero property at \(x=q\) after
subtracting one. This gives (27) as before, with constants depending on
the fixed masses. A bound on any two internal net forces suffices by
weighted summation.

For an internal triple like that in Section 36 put \[
 z_T-z_0=j(q+u),\quad z_Q-z_0=j(-p+u),
 \qquad w_T-w_0=l(q+v),\quad w_Q-w_0=l(-p+v)
\] with subscripts denoting roles in D, and \(u,v\to0\). Its potential G
is up to overall sign \[
 (jl)^{-1/2}\left[TQ-
 \frac{T}{\sqrt{(q+u)(q+v)}}-
 \frac{Q}{\sqrt{(p-u)(p-v)}}\right].
\] The branches are positive at zero and the relative signs follow from
leading endpoint cancellation. The constant and linear terms vanish, and
the quadratic term inside is \(-(T/q^3+Q/p^3)(3u^2+2uv+3v^2)/8\). Write
\(\mu=|jl|^{-1/2}\). If the internal w nets times \(|j|\) are \(O(a)\)
and the internal z nets times \(|l|\) are \(O(b)\), then
\[                 G=O((a+b)^2/\mu).                            \tag{41} \]
Indeed the two partial derivatives are bounded by these respective
orders, and the linearized gradient is invertible. We will use both
potential identities, in particular \(G=\sum_D m_i(z_i-z_0)F_i^w\) for
the internal w nets and its transpose.

\textbf{Three singular links.} Suppose an outside label has three links
to D with large w gaps of order R asymptotically equal, inverse moduli
all of order \(N\to\infty\), their leading w forces cancelling, and
their combined potential \(o(N)\). Then necessarily \[
             T=Q+1,\qquad |j|=o(1/(RN^2)).                       \tag{42}
\] Indeed put \(x,y\), finite and nonzero since the three inverses are
of one order, equal to the limiting ratios of the link distance to 0
divided by those to T,Q respectively. Then \[
       T x^3+Qy^3=-1,\quad Tx+Qy=-1,\quad
       p/x^2+q/y^2=1 .
\] The last follows from the affine leading relation for the z positions
since \(|j|=O(1/(RN^2))\). Substitute \(y=-q^2(1+Tx)\) and take the
resultant in x of the numerators of \(Tx^3+Qy^3+1,\ py^2+qx^2-x^2y^2\)
in lowest terms. The result divided by \(-p^{15}(p-1)^3(p^2-p+1)^5\) is
the product of \textsubscript{}\textasciitilde{}
p\textsuperscript{4-2p}3+p+1 p\textsuperscript{4+p}3-2p+1
p\textsuperscript{4-5p}3+9p\^{}2-5p+1
p\textsuperscript{4-2p}3-p\^{}2+2p-1
p\textsuperscript{4-2p}3+p\^{}2-2p+1
p\textsuperscript{4-2p}3+p\^{}2+2p-1 \textsubscript{}\textasciitilde{}
Only the last has a root on \((0,1/2)\), simple, by Sturm's test
(unequal.py). It gives \(T=Q+1\) and then \(x=-1,y=1\) is a solution. It
is the only one since two distinct common roots give nullity at least
two in the resultant matrix, by evaluation, making its determinant
vanish to at least second order. Thus the three limiting squares agree,
proving (42).

Here is a quantitative observation when (42) holds. Suppose the net w
force from the links at the outside label is \(O(R)\). Put
\[          a=RN^3|j|,\qquad b=N|l|/R. \] Then
\[ a=O(b+N^{-2}),\qquad b=O(a+N^{-2}),\qquad
       \text{link potential}=O(a+b).                            \tag{43} \]
Indeed write the w and z gap to 0 as \(w_*,z_*\) in the direction from
the triple to the outsider. Divide the w forces by \(w_*/r_0^3\) with
\(r_0\) this link distance. The signs on \(T,0,Q\) are \(-,+,+\). The
leading constant cancels, and the linear term is \[
             (-Tq-Qp)\left(\frac{3j}{2z_*}+\frac{l}{2w_*}\right).
\] The error is \(o(|j/z_*|+|l/w_*|)\) by expansion and \(u,v=o(1)\).
Since \(|z_*|\asymp1/(RN^2)\), multiplication by N proves the first two
estimates. Expansion of the signed inverse distances gives the last. In
particular the signed first moment \(-Tq-Qp\) is nonzero. The same
statements apply after exchange of coordinates.

\subsection*{44. Axes and small crossing inverses}

In Section 10 with two O labels the cancellation triangle at a pair A
would need O at its weighted center, impossible by (40). At the
secondary scale with no included O, use Section 21 with (27). With an
included O, if a triangle uses all A labels without O then O may still
be present as an extra at X zero. This is the case of four distinct X
values. In this case if O has a different Y, apply (27) transposed to
the A triangle, whose external z forces are negligible, to see that its
Y is zero, impossible. If O has the same Y, its separation in w from the
triangle is either \(o(1/S')\) on the secondary scale \(S'\) or at least
of order \(1/S'\). In the former case multiply the three A z rows by w
gaps to O to get vanishing potential. In the latter, the external z
forces on the triangle are \(O(S')\) and the w forces \(O(1/S')\), again
impossible by (27).

If O belongs to the triangle, there must be an extra A label by
centering and (40). With distinct X use the fourth-label argument of
Section 21, using \(S'\) there in place of S. With duplicate X use the
last argument of Section 19, as follows. Call the duplicate pair B,E
with E in the triangle. For different Y's a z gap \(o(1/S')\) would give
an unbalanced w force at B of order larger than \(S'\), and otherwise B
gets only \(O(1/S')\) in z. For equal Y's put \(s=|z_B-z_E|=o(S')\) and
\(d=|w_B-w_E|\) in the scaled units. The w separation is larger in order
than the triangle's by absence of active duplicates here. The BE z force
dominates the other z forces on B, so \(sd^3\asymp1/(S')^2\) and
\(d\gg1/S'\). The other two distances diverge, BE distance vanishes, and
the triangle potential tends to zero by translated z multiplication (the
BE z force is only of order \(S'\)). This contradicts constancy since
the remaining two original B-side labels and O give bounded potential by
(4). In every vanishing four-label potential case the same remaining
triple is covered by Section 41. In fact in all these exceptional
triangle cases the maximum T is on A or is O, so never at an endpoint of
the remaining triple. The possible large-T use of a constant product in
Section 41 will be justified at the end.

Now suppose some leading product is nonzero and \(H=o(R^2)\). The
balanced argument of Sections 8, 30 and 41 applies with one change, a
repeated corner D with (40). Indeed a grid column with this collapse is
impossible as the proportional columns would repeat both extremes up to
scaling, forcing the same masses. A triple with centered endpoints and a
third at zero cannot have (40). In the repeated corner case the rank-one
condition gives \(S\le Q^2\) as the three other cells are singletons of
masses in \([1,Q]\). Consequently \[
 4<T<5.5,\quad Q>3,\quad 9\le S<9.55 .
\] These follow since \(T+Q\) increases with T above 4, while Q
decreases.

As in Section 36 suppose an internal force exceeds the proposed bounds
of Section 14, since otherwise its proof applies. Keep the vertical and
horizontal maxima N,K (at least one in value) of Section 36. Use
\[ a=R|j|N^3,\quad b=R|l|K^3. \] The proof there gives \(a,b=o(\mu)\)
and \(\mu\to\infty\), so \(G=o(a+b)\) by (41). As in that proof
\(a=O(N)\) if N diverges. If N is bounded but \(R|j|\to\infty\), exactly
one vertical link stays bounded in distance, and \(|G|\asymp a\) by the
internal w virial. Indeed the two unlinked vertices have the common
leading w net, the linked one balances by mass summation, and its
position in (40) is not the mass center. The transposed facts hold for
b. Thus \(G=o(\max(N,K))\), since a larger order for \(\max(a,b)\) is
impossible by choosing its larger member.

Take N the larger maximum if divergent, after exchange. Then
\(|j|=O(1/(RN^2))\), and all three vertical links have inverse order N
as in Section 36. If \(R|j|\asymp N^{-2}\), the w virial with \(G=o(N)\)
gives \[             T q U_T^3=Q p U_Q^3 \] for limiting inverses in
common units. Thus \(U_Q/U_T=(q/p)\zeta\) with \(\zeta^3=1\). By the
affine relation on squares,
\[ |U_0/U_T|^{-2}=|p+(p^2/q)\zeta^{-2}|\ge \sqrt3 p/2.\] But
\(|U_0/U_T|^3<5\) cannot cancel the endpoint terms of total modulus at
least \(T+Q\ge8\) (they have one phase, because \((U_Q/U_T)^3=(q/p)^3\)
is real and exceeds 1) in the singleton equation. Thus
\(R|j|=o(N^{-2})\). The limiting signing must cancel, so \(T=Q+1\) and
the signs are as in (43) up to common reversal. The w virial now gives
\(|G|\asymp a\) by the nonzero signed first moment. Therefore
\(b\gg a\). K cannot diverge. Indeed \(R|l|\asymp K^{-2}\) gives
\(|G|=o(b)=o(K)\) and the same contradiction as above, and
\(R|l|=o(K^{-2})\) gives \(|G|\asymp b\) instead. For K bounded \(R|l|\)
must stay bounded too by the single-link argument. Hence \(G=o(1)\) and
the vertical potential vanishes by (43), using \(N|l|/R=o(1)\) since
\(H=o(R^2)\). With both maxima bounded we likewise have \(a,b=O(1)\),
\(G=o(1)\). These arguments only use that the small-column forces from
the other side are \(O(H/R)=o(R)\).

\textbf{Regular sides of D.} A single bounded vertical link or three
with equal limiting squares satisfy Section 30's aggregate bound by the
singleton equation as in Section 36. When two distances are bounded all
three are bounded. In the remaining case \(R|j|\asymp1\). Let \(r_i\) be
the limiting distances, \(U_i=1/r_i\), and \(r_*^2=\sum_D m_i r_i^2/S\).
The w virial with \(G=o(1)\), translating z to the mass center of D,
gives \[
 \sum m_i(r_i^2-r_*^2)U_i^3=0,\qquad
 \sum m_i U_i=r_*^2\sum m_i U_i^3.                              \tag{44}
\] Indeed \(r_i^2-r_*^2\) is the limiting centered z displacement times
the common leading w gap. If \(r_*^2=0\) there is no contribution.
Otherwise divide the distances by \(r_*\), using normalized inverses for
the next calculation. The squares have the form \(1+d_i t\), where the
three centered positions from (40) are \[
 d_T=(Q+q)/S>.37,\quad d_Q=-(T+p)/S\le-.5,\quad
 d_0=-c,\quad 0<c=(Tq-Qp)/S<.2 .
\] For the last bound use \(c=q-d_T\), \(q<.574\) and
\(Q+q=q^{-2}+q>.574^{-2}+.574\). Set \(A=T d_T,\ B=-Qd_Q\). Since
\(B=(QT+Qp)/S\) with \(4<T<5.5\), \(3<Q<4\), and \(QT/S\) increases in Q
and T, we have \(B>12/8\) and \(B<22/10.5+2/9<2.32\). Then
\(A=B+c\le2.75\), \(B\ge1.5\), and \(A U_T^3=B U_Q^3+c U_0^3\).

If \(\Re t\le0\), the last two moduli are at most one, hence so is the
first. Otherwise \(|U_T|\le1\). When \(|U_0|\le2\) this gives
\(|U_Q|^3\le1+9c/B\le2.2\). When \(|U_0|>2\), we have \(|t|\ge.75/c\) so
both endpoint inverse moduli are at most \(\sqrt{c/.175}\) using
\(\Re t>0\) at T and the reverse triangle inequality at Q. Consequently
\(|U_0|^3\le 5.5\sqrt c/.175^{3/2}<3.3^3\). Using \(Q\le4,S\ge9\) in
these cases gives \[ |\sum m_i U_i|/S\le1+(2.3+.07\cdot4)/9<1.30 \] (the
previous case adds at most \(1+.31\cdot4\) in the numerator). For a
singleton of mass m at the other end of the side, its own equation gives
\(\sum_D m_iU_i^3=S/(S+m)\) before normalization, since the leading
values at the two ends have mass-weighted sum zero. By (44) and
\(1.30^{2/3}<1.20\), undoing normalization gives (36) with \(9/4\)
replaced by S and an extra factor 1.20 on the right.

Thus for the two sides at D we may exceed the aggregate estimate of
Section 30 by at most a factor 1.20. In units multiplied by \(M^{1/3}\)
this costs altogether at most \(.20\cdot9.55\cdot8\cdot1.3<20\), since
\((M/(S+m))^{1/3}<1.3\) for either singleton mass m there. The uncounted
pair sum inside D alone is \(TQ+T+Q\ge24\) by \(p+q=1\). This proves the
comparison.

\subsection*{45. Large crossing inverses, distinct cells}

Assume \(H\gtrsim R^2\) and some nonzero leading product. As in Section
22 take a duplicate active cell first if there is one, deferring it to
Section 46. Otherwise the arguments of Sections 6 and 7 with Part VIII
apply to groups of size at least four and to the case of all
noncollinear active triples. In using the grid proof here no collapsed
column can have (40) by proportionality. For the estimates that use
angles in Section 40, a noncollinear triple obeys exactly the same
bounds. In particular the small-angle exclusion there only uses mass
bounds in its specified ranges.

Thus choose a vertical active triangle U of type (40), common Z value C.
Its W values have the spacing in (40). As before write k for the size of
the Z class. Its other members, called extras, have z separations from U
of order larger than \(\delta=1/(RH^2)\).

\textbf{Three.} For \(k=3\) use Section 25. If \(C\ne0\) the three
matching inverses are regular from the U rows by (27). Vertical collapse
among the outsiders would require another (40) with no T available. Thus
each matching pair is a binary in z and the ratios of partner masses
determine the outsider Z's by the two z rows. All three Z's equal would
require proportional masses, impossible as before. Otherwise some
outsider is alone in its Z class and has W zero. The other two must then
have opposite W's up to mass factors by their w rows. Their Z's agree,
so their mass ratio equals that of their U partners. Equivalently the W
values of U center with its own masses, impossible with a zero by (40).
For \(C=0\) the argument of Section 25 with weighted sums applies as in
Section 38. In its last triangle the zero vertex E would be the middle,
whereas one of the two nonzero ends must have mass T which was already
used by U.

\textbf{Four.} For \(k=4\) use Section 24 with extra B. With no
duplication in W the proof is unchanged, using (27) and Section 41 for
the two-outsider comparison. When \(C=0\) the horizontal triangle
involving the two outsiders cannot collapse since neither endpoint is T.
If B duplicates E in U, the bounds on BE and U are unchanged. For
\(C\ne0\) and distinct outsider W's the same argument applies, using
masses in the sum of the B,E rows. With equal outsider W's both are
zero, so a match to B would place E at zero in a centered U, impossible.
For \(C=0\) the last maximal triangle of Section 24 would again need an
outsider of mass T. These arguments use only the stated spacing
obstruction in place of the midpoint test.

\textbf{Five.} With \(k=5\) let F be the outsider of mass f and L the
main mass sum. As in Section 37, \(W_F=0\) and one regular link alone
from F to a main member i supplies \(LC/m_i\) there in leading z units,
different from C. There are one or two zero W's in the main class. Three
would require U centered with a zero.

In fact just one distance from F stays bounded and it is regular.
Otherwise two have inverse moduli comparable to \(K\gtrsim1\) by F's z
row, and their main endpoints have w separation \(d=O(1/(RK^2))\). If
both are extras, at the farther one from U in z their mutual z force
dominates those from U by (9) since the w gaps to U have order R. It
also dominates \(RK^3\) since their z separation is \(o(R)\). Otherwise
let one be E in U and one B an extra of z separation s from E. At B the
BE z force again dominates \(RK^3\) and the other two U forces. Thus the
other extra would have to be at z gap of order \(s(d/R)^3\) from B by
(9), since its W is nonzero. But its w force at B then dominates the BE
w force by a factor of order \((R/d)^4\), and dominates the other U
terms. It is much larger than \(R+K/R\) as well, by
\(s=o(R),d=O(1/(RK^2))\). This proves the assertion.

Use the far/close argument of Section 23. With neither extra far, the
main potential vanishes and Section 41 excludes the single link. With
one far the argument there works with the above supply \(LC/m_i\),
unless the far and close extras both duplicate the same U value. This
cannot occur. At the close extra the force in w from that U member
dominates R and those from the rest of U by (9), since the z separation
is \(o(1/R)\) and the w gap \(o(R)\). To balance it, the w gap between
the extras must be smaller in order than that w gap, since their z gap
is larger in order. At the far extra the mutual w force then dominates
all others.

With both far and both duplicating the same U member, the other two U
vertices have external w forces \(O(R)\), so (27) makes their internal z
nets \(o(R)\). At least one has no match from F and its z equation
fails. With other patterns the large w force test at the end of Section
23 works without requiring that there is only one zero. Indeed an
excessive force at a duplicate requires the other extra to duplicate a
different U value. For mutual inverse modulus N the estimate there gives
\(N=O(R^{2/9})\) from the z equation at an extra. Thus even with
external w forces \(O(R+RN^3)\) the internal z nets of U are \(o(R)\) by
(27). The same holds without excessive forces. All three U vertices
would now need W matches from the two extras and F, and even the F match
alone cannot supply the required value. This completes the case.

\subsection*{46. Large crossing inverses with an active duplicate}

Use the orientation of Section 22. The three coincident labels D have
(40) internally by the argument of Section 6 and the absence of a
leading z cancellation there for noncollinear p's. In particular
\(|j|=O(\delta)\), \(|l|=o(R)\). There are four or five labels with this
Z. We give two observations for the analysis.

\begin{itemize}
\tightlist
\item
  Suppose a label outside the main Z class has singular links to D,
  largest inverse order K, and no other singular links. Suppose also
  that the other potentials together are \(o(K)\). Two links have that
  inverse order by the z row, so all three do by the common w gap order
  within D. By (42) transposed and then (43), their combined potential
  is \(O(K^{-2}+K|j|/R)=o(1)\), since \(K=O(H)\). Their combined w force
  at the outside label is \(o(R)\). Indeed multiply this force by the
  common large z gap taken to the middle. This gives the signed
  potential per unit outside mass with error \(O(|j|K/R)\) by (9).
\item
  Suppose \(|l|\asymp 1/R,\ |j|\asymp\delta\), with internal z nets
  \(O(H/R)\). The argument in Section 37 using (27) gives internal w
  nets \(o(RH^3)\). Thus both additional main labels P and B must be in
  the active group, to cancel at all three vertices. If D has W zero and
  P,B have opposite W's in mass ratio, equality of the limiting distance
  cubes from each vertex to P,B gives the same three possible z
  positions \(0,\pm\mathrm i\sqrt3\) in the units of Section 37. They
  are equally spaced, contrary to (40).
\end{itemize}

\textbf{Four main labels.} Denote the additional label by P and the
outsiders by J,K, using K as label here. If the outsider W's differ, the
argument of Section 24 up to the opposite W ratios applies. Thus they
have equal Z or the configuration has already been excluded. With equal
Z, the outsider not matching D has bounded inverse links by
independence, needs a match to P, and the other must match D. Call J the
one matching D. The main potential is \(o(1)\) by translated w
multiplication as in Section 38. For singular J links the first
observation gives zero limiting contribution and negligible w force, so
JK still has a binary balance. The KP link has the binary balance by K's
z row and the rank-one condition as in Section 38. This gives too little
potential by Section 30.

For regular or diverging distances the same side analysis as in Section
38 applies unless all three J links are regular and their limiting
squares differ. Then \(|l|\asymp
1/R\). The second observation rules out \(|j|\asymp\delta\), so
\(|j|=o(\delta)\). At P the three D links of inverse order H have equal
leading squares and cancel in leading w force, so \(T=Q+1\). Their net w
force is \(O(R)\). The proof of (43) applies directly since it used only
the signing, small gaps and that force bound. Hence
\(a=R H^3 |j|\asymp H|l|/R\asymp H/R^2\), which is bounded below in
order. The w virial gives \(|G|\asymp a\) by the nonzero signed first
moment, whereas the internal z nets times \(|l|\) are \(O(H/R^2)\) and
\(\mu\gg RH\). This contradicts (41).

If the outsider W's agree use Section 24. Matching P alone cannot work
since neither outsider can have mass T. The remaining case is \(C=0\)
and both match D at a common \(d\ne0\). We detail this case since the
mere cancellation of three leading signed forces no longer gives a
contradiction.

The potential on the five labels other than P is \(o(H)\), by
multiplying z rows by translated w gaps \(o(R)\) with internal z nets
\(O(R+H/R)\) and \(H\gtrsim R^2\). Thus (42) applies to the P links, and
\(|j|=o(\delta)\). Put L equal to the largest inverse modulus on JK and
on links from J,K to D. Then \(R^2\lesssim L\lesssim H\). In fact each
outsider needs an inverse at least of order \(R^2\) to supply w by (9),
and summing their w rows shows at least one such link is to D. Also
\[                      |l|=O(1/(RL^2)). \] Otherwise each outsider can
have at most one link to D at scale L, and cancellation in z at that
scale would require JK there too and both matched to the same D member.
This requires a collinear cancellation with the zero Z as middle,
impossible since both ends lack T.

Write \(a=RH^3|j|,\ b=H|l|/R\). By (43) at P, either both tend to zero
or they are comparable and bounded below in order. In the latter case
\(|G|\asymp a\) by the w virial since P supplies the dominant exterior w
forces at D, the other w terms being \(O(R+L/R)\). The internal z nets
times \(|l|\) are \(O(b+L)\) by (9) and the last gap bound. But
\(\mu\gg RHL\), \(a=o(H)\) and \(L=O(H)\), so (41) gives \(G=o(a)\),
impossible. Hence \(a,b\to0\) and the P links give vanishing potential.
The potential on the other five labels actually tends to zero too.
Translate w to the middle in D and multiply their internal z rows as
above. At D the bound is \(O(|l|(R+H/R))=o(1)\). At J,K use internal
nets \(O(R)\) and w gaps \(o(1/R)\) to D by the necessary links of
inverse at least of order \(R^2\) and the bound on \(|l|\). This is a
contradiction.

\textbf{Five main labels.} As in Section 23 the outsider F of mass f has
\(W_F=0\). If D has nonzero W, the proof there for a duplicate with one
or two zeros applies with the single-link bound of Section 41. Thus
suppose D has W zero and the other two main labels P,B have nonzero
opposite W's with weighted sum zero. Write L for the main mass total.
The main z span is \(o(1/R)\) as in Section 23, since any member outside
the active group has no W match and needs a large z force. The main
potential tends to zero, even if the F links have divergent inverse
order K. Indeed translate z to the middle in D in the w multiplication.
The external w forces at D contribute \(O(|j|K/R)\), using \(K=O(H)\),
and the other external forces are negligible. Thus singular F links are
impossible by the first observation.

One regular link is insufficient by Section 41. If two are regular all
three are, and when all limiting squares agree the aggregate bound
applies as in Section 37. Thus \(|l|\asymp1/R\). By the second
observation necessarily \(|j|=o(\delta)\). We claim \(T<5.5\). If
\(T\ge5.5\) then \(T-Q-1>Q/4\). Thus no effective signed mass at P or B
can vanish, and both must be active. Repeating the calculation of
Section 37 with their masses \(a,b\le Q\) gives \[
 1\ge (a+b)^{1/3}(T-Q-1)^{2/3}(1/a+1/b)>1
\] by \(ab\le(a+b)^2/4\) and \(a+b\le2Q\). This proves the claim.

\subsection*{47. The largest mass has a constant product}

We can now finish the global argument. At every remaining pole of some
individual product, the T product is bounded. In Section 41's axes case
with \(T>16\) this follows from the endpoint equation, since every
incident z gap there has order R in the orientation with the endpoints
on A, and the inverse distances are bounded. In the case just retained
in Section 46, F has \(w_F=O(1/R)\) by its row and all the D links to F
have w gaps \(O(1/R)\). These are the only possibilities. Thus
\(h=z_Tw_T\) is constant on the entire curve, nonnegative by the
physical point. Section 41 now excludes its remaining axes case.

In the retained case the argument at the end of Section 38 gives for
limiting F links \[
 r_T^2=V/f+Mh/f,\qquad r_0^2=p r_T^2+q r_Q^2,\qquad
 T/r_T^3+Q/r_Q^3+1/r_0^3=L/M .
\] Here \(4<T<5.5,\ 3<Q<4\). By (2) \[
 V/f\ge 76/(4\cdot14^{1/3})>7.87
\] using masses \(4,3,1,1,1,4\) with f last. Indeed the lower bound for
\(V/f\) decreases with f and increases in all other masses. Thus
\(|r_T|^2>7.87\) and the larger of \(|r_0|^2\) and \(|r_Q|^2\) is at
least \(7.87p/(1+q)>2.1\). Write b for the mass at this larger one and c
at the remaining one. Then by the force relation \[
 V/f\le \frac{5.5}{\sqrt{7.87}}+\frac b{\sqrt{2.1}}
   +c^{2/3}(1+5.5/7.87^{3/2}+b/2.1^{3/2})^{1/3}<7,
\] by substituting \((b,c)=(1,4),(4,1)\) as upper bounds. This final
contradiction proves the theorem, including complex isolation and
openness by Section 11.

\section*{Programs}
Each program uses exact integer or rational arithmetic for the inequalities quoted in the text.
\begin{center}\small\begin{tabular}{@{}p{.44\textwidth}p{.5\textwidth}@{}}\toprule
Program & Used for\\ \midrule
\texttt{sharp.py}, \texttt{check\_bounds.py} & Part I: two proportional triples in a grid, and other constants\\
\texttt{check5.py}, \texttt{star.py} & Parts II, III: comparison bounds, the star\\
\texttt{chord\_fixed.py}, \texttt{four.py} & Part V: five and four participants\\
\texttt{grid\_limits.py} & Part VI: the grid at ratio four\\
\texttt{cone\_projection.py}, \texttt{cone\_links.py}, \texttt{cone\_grid.py}, \texttt{thin.py} & Part VIII\\
\texttt{unequal.py} & Part IX: the exceptional signing\\ \bottomrule
\end{tabular}\end{center}

\end{document}